\documentclass[12pt,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[paperwidth=7.8in,paperheight=11in,inner=.9in,outer=.9in,top=.91in,bottom=.91in,headheight=15pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{xcolor,microtype,enumitem,booktabs,array,fancyhdr}
\definecolor{ink}{RGB}{24,46,66}
\definecolor{sea}{RGB}{0,93,93}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle,bookmarksnumbered]{hyperref}
\setlist{itemsep=3pt,topsep=6pt,leftmargin=*}
\allowdisplaybreaks[2]
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\thepage}}
\makeatletter
\def\@makechapterhead#1{\vspace*{7pt}{\parindent\z@\raggedright\normalfont
\ifnum\c@secnumdepth>\m@ne\if@mainmatter
{\sffamily\bfseries\color{sea}\large\@chapapp\ \thechapter\par}\vskip 10pt\fi\fi
{\color{ink}\huge\bfseries #1\par}\nobreak\vskip 22pt}}
\def\@makeschapterhead#1{{\parindent\z@\raggedright\color{ink}\huge\bfseries #1\par}\nobreak\vskip 22pt}
\makeatother
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{chapter}
\newcommand{\Qsub}{\mathrm{Q}}
\newcommand{\Bsub}{\underline{\mathrm{Q}}}
\newcommand{\Asub}{\widetilde{\mathrm{Q}}}

\newcommand{\diagT}[1]{\langle #1\rangle}

\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\diag}{diag}
\newcommand{\FF}{\mathbb F}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\,#1}}

\hypersetup{pdftitle={The complexity of tensor subrank and border subrank},pdfauthor={David Ganz},pdfsubject={Computational complexity and multilinear algebra},pdfkeywords={tensor restriction, polynomial feasibility, border subrank, matching, degeneration}}
\pdftrailerid{}
\begin{document}
\frontmatter
\hypersetup{pageanchor=false}\begin{titlepage}
\setlength{\parindent}{0pt}
{\sffamily\bfseries\color{sea} COMPUTATIONAL COMPLEXITY \quad / \quad TENSORS}\par
\vspace{16pt}{\color{sea}\hrule height 1.1pt}\vspace{19pt}
{\fontsize{24}{29}\selectfont\bfseries\color{ink}
The complexity of tensor subrank\\[2pt]
and border subrank\par}
\vspace{18pt}
{\large David Ganz}\hfill{\small 15 December 2026}\par
\vspace{3pt}{\small\color{sea}Contributor}\par
\vspace{19pt}{\sffamily\bfseries\color{sea}Abstract}\par\medskip
Over every fixed field, deciding the subrank threshold for binary three-way tensors is polynomial-time equivalent to feasibility of polynomial equations with integer coefficients over that field. The hard instances have symmetric slices of rank at most two with at most eight ones each. A restriction to size $n-1$ and a degeneration to the full size $n$ are supplied. The decision at full size is unchanged in every positive grouped power.

\medskip
Full geometric border subrank is NP-hard to decide for concise binary three-way tensors in every characteristic. The positive instances admit integral restrictions. On negative instances every complex image stays an inverse polynomial distance from the target. We prove that a full degeneration with symmetric slices forces a rank-one matrix in their span. For rational input, deciding full real Euclidean border subrank is hard for the existential theory of the reals.

\medskip
For every fixed order at least four we obtain a constant relative gap between exact success and failure even in the closure, over every field. In order three we obtain a constant gap for border subrank in characteristic two. Both gap constructions have full asymptotic subrank on both sides. The proofs give formulas in terms of matchings and common independent sets. We also prove counting hardness for projective rank-one directions in a slice space even when a full restriction is supplied.
\vfill
{\color{sea}\hrule height .5pt}\medskip
{\small\textbf{MSC 2020}\quad 68Q17, 15A69, 14M12, 05C15, 05B40\par
\par}
\end{titlepage}\hypersetup{pageanchor=true}
\tableofcontents
\mainmatter

\chapter[Extracting a diagonal]{Extracting a diagonal}
\label{bo:start}
\section{Which way do the maps go?}

Suppose we are given a list of bilinear forms in the entries of two vectors. We may substitute linear forms in new variables on each side, and we may take arbitrary linear combinations of the answers. How many independent products $x_1y_1,\ldots,x_ry_r$ can be obtained simultaneously? The largest such $r$ is the subrank of the coefficient tensor. With a single nonzero form, however high its matrix rank, the answer is one. With several forms, finding each product separately may be easy while finding one pair of substitutions that works for all of them is hard.

For example, take the forms
\[
 x_1y_1,\qquad x_1y_2+x_2y_1 .
\]
These span a pencil with determinant $-b^2$ at coefficients $(a,b)$. Two independent products would require two distinct rank-one directions in that pencil, as the two input substitutions would have to be invertible. There is just one. Even allowing a limit will fail here. On the other hand, adding a third form $x_2y_2$ immediately produces both products. This small example points to the role of the entire space of forms the output map can select.

More generally let $T\in V_1\otimes\cdots\otimes V_d$ over a field $F$, with finite dimensional factors and $d\ge 2$. Write
\[
 \diagT r=\sum_{i=1}^r e_i^{\otimes d},\qquad
 T\longrightarrow S
 \quad\text{if}\quad
 S=(A_1\otimes\cdots\otimes A_d)T
\]
for linear maps into the respective output factors. The order of $\diagT r$ is understood from context. The subrank $\Qsub_F(T)$ is the greatest $r$ with $T\longrightarrow\diagT r$, allowing zero. Tensor rank asks for the least $r$ with $\diagT r\longrightarrow T$. The latter problem permits one to choose the summands making up the input. Here all choices are local maps acting on a fixed input. A reduction for one direction needs a separate argument to work for the other.

Wigderson and Zuiddam \cite[Example 2.20, pp.~27--28]{bo:wz} discuss the complexity question for subrank. Our main exact result classifies it by the existential theory of the field on a common discrete input model. The constructions also separate this problem from three related tasks. The first allows the output to be a limit. The second uses many copies of the input. The third allows a fixed relative error in the requested diagonal size.

\section{Definitions and immediate bounds}

For geometric border subrank $\Bsub(T)$ extend coefficients to an algebraic closure and ask for $\diagT r$ in the Zariski closure of the images under the maps to $r$ coordinates per mode. A flattening is the matrix obtained by singling out one mode against the product of the others. Its rank cannot increase under restriction or in the closure, since the appropriate minors vanish. Call a tensor concise when each such rank equals its mode dimension. With $N=\min_j\dim V_j$ we have
\[
 0\le\Qsub_F(T)\le\Bsub(T)\le N .
\]
The middle inequality can be strict even when $F$ is algebraically closed. In the sparse arithmetic construction one can simply encode the equation $0=1$.

For $r\le N$ the geometric test is equivalent to asking for the padded diagonal in the orbit closure for the product of general linear groups. Inclusion of the smaller factors makes each restriction a tuple of endomorphisms. Invertible tuples are dense among these over the algebraic closure, so the padded image belongs to the orbit closure. Conversely projection onto the first $r$ coordinates is a morphism and takes the padded diagonal to the requested tensor. For a continuous map $f$ the inclusion $f(\overline A)\subseteq\overline{f(A)}$ suffices. There is no assumption that a polynomial image is closed.

Over $\CC$ the Euclidean closure agrees with the geometric closure here. By constructibility the image contains a Zariski open dense subset of its irreducible closure, and such an open subset is dense in the complex topology. Over $\RR$ we will specify when maps and limits must be real. In a Laurent degeneration over $F$ the entries of the maps lie in $F((t))$, the output entries are power series, and their constant terms give the specified target. Poles in the individual maps are allowed. Substitution into a polynomial identity on the image over the algebraic closure and reduction modulo $t$ prove that every Laurent degeneration is geometric. For this implication one uses the polynomial identity in the map entries, even when the original field is finite.

For tensors of the same order, $T\boxtimes S$ groups corresponding factors in the tensor product. On coordinates the two indices of each resulting mode form a pair. Restricting separately on the two inputs proves
\[
 \Qsub_F(T\boxtimes S)\ge\Qsub_F(T)\Qsub_F(S).
\]
For $T\ne0$ every power has subrank at least one. By superadditivity of the logarithms, the asymptotic subrank exists and satisfies
\[
 \Asub_F(T)=\lim_{h\to\infty}\Qsub_F(T^{\boxtimes h})^{1/h}
 =\sup_{h\ge1}\Qsub_F(T^{\boxtimes h})^{1/h}\le N .
\]
Indeed, for fixed $b$ write $h=qb+j$ with $0\le j<b$ and use $q$ blocks of size $b$ plus the residual block. Taking lower limits first and then a supremum gives the equality. Set $\Asub_F(0)=0$.

The rate only sees exponential growth. A sequence of subranks strictly smaller than $N^h$ for all $h$ can have $h$th roots tending to $N$. Theorem~\ref{ex:main} encodes arbitrary polynomial feasibility exactly in this difference between equality and convergence.

\section{Results and dependencies}

All complexity statements count bit operations and use deterministic many-one reductions unless otherwise specified. Binary describes the entries, even in characteristic zero. Field elements in witnesses are unrestricted. For a promise problem, a reduction must send positive instances into the designated positive set and negative instances into the designated negative set. We make no demand on a decision procedure outside the promise.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}p{.235\linewidth}p{.213\linewidth}p{.215\linewidth}p{.263\linewidth}@{}}
\toprule
Construction & Positive case & Negative case & Common feature\\
\midrule
Arithmetic gates \newline Thm.~\ref{ex:main}
& $\Qsub_F=n$ & $\Qsub_F=n-1$ & $\Bsub=\Asub_F=n$\\[5pt]
Three colors \newline Thm.~\ref{bo:hard}
& Integral maps & $\Bsub<n$ & All characteristics\\[5pt]
Quadratic forms \newline Thm.~\ref{bo:local}
& Exact over $k$ & No Laurent limit over $k$ & Rational entries, $k=\QQ,\RR$\\[5pt]
Edge labels \newline Thm.~\ref{gap:main}
& $\Qsub_F=N$ & $\Bsub\le(1-\delta)N$ & $d\ge4$, $\Asub_F=N$\\[5pt]
Five triples \newline Thm.~\ref{gap:main}
& $\Bsub=N$ & $\Bsub\le(1-\delta)N$ & $d=3$, characteristic two, $\Asub_F=N$\\
\bottomrule
\end{tabular}
\caption{Decisions encoded in the different constructions. The constant $\delta>0$ is independent of the field and order. The first three rows concern three-way tensors of first two dimensions $n,n$.}
\label{bo:routes}
\end{table}

\paragraph{Exact arithmetic.}
Theorem~\ref{ex:main} treats a system of polynomial equations as the description of the missing square direction in a symmetric space. Every variable occurrence gets its own coordinates so that insisting on a sparse binary basis does not restrict the arithmetic. The scheme calculation in Theorem~\ref{ex:smooth} records information lost by just deciding existence. An open set of the full restriction scheme is the product of the input scheme with smooth parameters admitting a section. Thus singularities of the input can be present even among restrictions with invertible outside maps.

The proof of the power assertion has wider scope. For any tensor of format $n\times n\times m$ and any tensor of format $a\times a\times b$, attaining $na$ in their grouped product is equivalent to attaining $n$ and $a$ in the factors. The argument uses simultaneous independence of two lists, which is also the reason that one must be careful with smaller thresholds.

\paragraph{Limiting maps.}
Theorem~\ref{bo:obstruction} finds a surviving rank-one direction by reducing a pencil over a valuation ring. Chapter~\ref{bo:graph} then constructs a square locus that spans on positive inputs and is empty on negative ones. With the wrong choice of coordinates an inactive copy might create spurious projective solutions, or a single coloring might fail to span. The two selectors address both issues. Chapter~\ref{bo:metric} gives an effective version over $\CC$ and $\RR$, and Chapter~\ref{bo:fields} uses the field of definition of the detected point.

\paragraph{Approximation in diagonal size.}
Theorem~\ref{gap:main} starts from a different obstruction. A determinant expansion forces simultaneous independence in a prescribed expression, including after arbitrary degeneration. A separate label mode makes this bound exact. In three modes the absence of a spare mode requires a replacement and a characteristic hypothesis. A fractional perfect matching supplies maximum asymptotic growth without ensuring an integral perfect matching.

Chapter~\ref{bo:last} returns to the graph construction. It recovers the full distribution of monochromatic edge counts from a single count of square directions for a bipartite graph with a supplied restriction.

Each of these three arguments can be read from the beginning of its construction. The shared definitions above are sufficient to enter Chapter~\ref{bo:chapter} or Chapter~\ref{gap:alternating} directly.

\section{Prior results and points of comparison}

\subsection{Individual tensors and generic tensors}

The geometric study of the possible values is extensive. Derksen, Makam and Zuiddam \cite{bo:dmz} study subrank as an optimal reduction of independent scalar multiplications to a generic tensor. Pielasa, \v{S}afr\'anek and Shatsila \cite{bo:pss} obtain exact generic values. For the border version Biaggi, Chang, Draisma and Rupniewski \cite{bo:bcdr} develop a generalized Hilbert--Mumford criterion and bounds for generic tensors. Our inputs occupy highly special loci. A formula holding on a dense open subset need give no information on the instances of a reduction.

Kopparty, Moshkovitz and Zuiddam \cite{bo:kmz} bound border subrank by geometric rank. Such an upper bound can prove failure at a specified threshold when the bound itself is small. Our pencil argument uses symmetry and the full threshold to produce a particular square in the actual span of slices, with control of its field of definition. The polynomial obstruction used later evaluates directly on a list of pure summands.

Symmetric subrank is a separate invariant studied for tensors by Christandl, Fawzi, Ta and Zuiddam \cite{bo:cftz} and for forms, including a border analogue, by Biaggi, Draisma, de Nooij and van Santen \cite{bo:bdns}. Our symmetric slice spaces have symmetry only in two modes. The third map is independent throughout. In particular the input need not be a cubic form, and a theorem about applying one substitution to all three legs would require additional work.

\subsection{Complexity and the position of the unit tensor}

The minrank and slice rank results of Bl\"aser, Ikenmeyer, Lysikov, Pandey and Schreyer \cite{bo:bilps} give hardness of variety membership and orbit closure problems. A general orbit closure instance permits choices unavailable when the target is prescribed to be a diagonal of full size. The rank-one question for a matrix space is closely related to our obstruction. Finding one such matrix suffices only after a separate construction that guarantees spanning on the positive side.

In the border rank problem studied by Ganz \cite{bo:ganz}, the orbit of a unit tensor is the source. In the present border problem it is the target. An output approaching the diagonal need never have a rank-one slice among the specified output slices before taking the limit. This is why pulling back the diagonal projectors directly would leave a gap. The normalization in Chapter~\ref{bo:chapter} resolves this issue even when both outside maps diverge.

\subsection{Powers, entropy and a one-copy gap}

Strassen's work on degeneration and asymptotic spectra \cite{gap:strassen} and the entropy methods of Christandl, Vrana and Zuiddam \cite{gap:cvz} supply the framework for comparing many copies with one. A polynomial overhead can disappear under regularization. Interpolation of approximate maps is one way such an overhead arises, as in Christandl, Jensen and Zuiddam \cite{bo:cjz}. In the exact reduction the field can be finite, which makes the availability of interpolation points a real issue. In the matching reductions we can instead use combinatorial restrictions on words.

The final comparison is between common independence in two lists and in three. Two lists admit an augmenting path argument. Three lists already encode tripartite matching. Barvinok's determinant expansion \cite{gap:bar} is particularly useful here because a polynomial vanishing on all images vanishes also on their closure. Tightness then permits an independent calculation of the rate. The coexistence of the two calculations gives a hard one-copy problem on a family whose asymptotic value is known exactly.

\chapter{Exact restrictions over a field}\label{ex:ch1}

Can a tensor hide an arbitrary polynomial equation in the last unit of
its subrank? Consider a space of symmetric matrices containing all but one
of the coordinate projectors. One can extract a diagonal tensor by using
the available projectors. To gain one more coordinate one is free to
replace \emph{all} those choices by new ones. We show that the freedom to
replace them buys exactly one point of an affine algebraic set. We then
construct a basis of the matrix space with at most eight nonzero entries
in each matrix.

\section{The field and the encoding}

Fix a field $F$. Write $H_F$ for solvability in $F$ of finite systems of
polynomial equations with integer coefficients, interpreted under the
canonical map $\ZZ\to F$. We allow sparse lists of monomials with binary
exponents and signed binary coefficients. The list of variables is explicit. Equivalently, the polynomials
can be given by division-free arithmetic circuits. For this equivalence
one may introduce new variables. An expanded monomial list for the output
of a circuit can be very large.

We count bit operations on discrete input. There is no field oracle.
In particular a field of positive transcendence degree does not
contribute named transcendental constants to the problem. The tensor
decision problem takes a list of all entries, each zero or one, and an
integer $r\ge 1$. Its question is whether $\Qsub_F(T)\ge r$. We call
the threshold $n$ \emph{full} in format $n\times n\times m$ with
$m\ge n$. All decision reductions in this chapter are deterministic
polynomial-time many-one reductions.

\begin{theorem}[Exact classification]\label{ex:main}
Over every fixed field $F$ the tensor decision problem is equivalent to
$H_F$. From a system with affine solution scheme $X$ over $\ZZ$ one can
construct a single binary tensor $T$ of format $n\times n\times m$,
$m\ge n$, with
\begin{equation}\label{ex:two}
  \Qsub_F(T)=
  \begin{cases}
     n   & \text{if }X(F)\ne\varnothing,\\
     n-1 & \text{if }X(F)=\varnothing
  \end{cases}
\end{equation}
simultaneously for all fields. It has the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item It is concise over every field. Its third slices are symmetric, of
matrix rank at most two, with at most eight ones each. At most $n$ slices
have matrix rank greater than one.
\item A coordinate restriction to $\diagT{n-1}$ and a one-parameter
degeneration to $\diagT{n}$ are explicit. The geometric border subrank
and the asymptotic subrank over $F$ are both $n$.
\item The positive case admits a restriction with the first two maps
equal. From any full restriction, with arbitrary maps, one can recover
an $F$-point of $X$ by a polynomial number of field operations and
zero tests.
\item For every $k\ge 1$, full restriction of $T^{\boxtimes k}$ to
$\diagT{n^k}$ is equivalent to $X(F)\ne\varnothing$.
\end{enumerate}
For a system already given by binary arithmetic gates with constants
reduced to $0$ and $1$, $n$ is at most linear in the number of wires,
gates and tests, up to an additive constant. We have $m\le n(n+1)/2$.
\end{theorem}

The implication from full restriction to solvability passes through an
affine chart of the rank-one matrices. Chapter~\ref{ex:ch2} compares
that chart with the space of restriction maps. Chapter~\ref{ex:ch3}
proves the power assertion in a more general form and establishes
the two limiting subrank statements. Chapter~\ref{ex:ch4} treats the
arithmetic costs of exact witnesses.

\paragraph{Comparison with rank.}
Buss, Frandsen and Shallit~\cite{ex:bfs} study the extremal ranks obtained
by assignments to matrix entries. The use of constrained matrices to
encode polynomial systems has a close precedent in the tensor rank
reductions of Schaefer and \v Stefan\-ko\-vi\v c~\cite{ex:ss} and the
work of Shitov~\cite{ex:shitov}. In particular, field dependence of the
rank problem and universality phenomena for spaces of solutions already
occur in that literature. Rank at most $r$ asks for a transformation
\emph{from} $\diagT r$. A full restriction here must produce
$\diagT n$ as output. A decomposition of the input into many simple
summands does not explain how to produce even one more independent
diagonal output. Our use of minimum matrix rank is local. A single
additional rank-one direction in a specified chart will complete two
bases at once.

\section{Reading the last direction}

For a tensor $T$ write $T_s$ for its $s$th third slice and
$W_T=\Span_F\{T_s\}$ for their span. Superscript $\mathsf t$ denotes
transpose. Number the rows and columns of an $n$ by $n$ matrix from
$0$ through $n-1$. Put $E_{ij}=e_i e_j^{\mathsf t}$.

\begin{lemma}[Two bases]\label{ex:bases}
For $T$ of format $n\times n\times m$, full restriction is possible
if and only if there exist bases $(u_i)_{0\le i<n}$ and
$(v_i)_{0\le i<n}$ of $F^n$ with
\[
                         u_i v_i^{\mathsf t}\in W_T
                         \qquad(0\le i<n).
\]
For fixed ordered bases, the first two maps are the inverses of the
respective basis matrices. The third map is unique if the slices are
independent.
\end{lemma}

\begin{proof}
The slice equalities for a restriction $(A,B,C)$ read
\[
    A\left(\sum_{s=1}^m C_{is} T_s\right)B^{\mathsf t}=E_{ii}.
\]
Summation gives the identity matrix. Thus $A$ and $B$ are invertible,
and the matrix in parentheses is
$(A^{-1}e_i)(B^{-1}e_i)^{\mathsf t}$. Conversely, take $A$ and $B$ as
stated and let row $i$ of $C$ be any expression of $u_i v_i^{\mathsf t}$
in the slices. The slice equalities follow, as does uniqueness in the
independent case.
\end{proof}

\begin{lemma}[One affine point]\label{ex:chart}
Suppose $W_T$ consists of symmetric matrices and contains $E_{ii}$
for every $i>0$. Then full restriction is equivalent to
\begin{equation}\label{ex:pivot}
              x_0=1,\qquad xx^{\mathsf t}\in W_T
              \quad\text{for some }x\in F^n .
\end{equation}
The first two maps can then both be taken to be
$I-(x-e_0)e_0^{\mathsf t}$.
\end{lemma}

\begin{proof}
For a pair of nonzero vectors $u,v$, symmetry of $uv^{\mathsf t}$ gives
$u_jv_i=u_iv_j$ for all $i,j$. Choose $j$ with $u_j\ne 0$.
Then $v=(v_j/u_j)u$ and $v_j\ne 0$. Some column $u$ of the first
basis in Lemma~\ref{ex:bases} has $u_0\ne 0$. Dividing the corresponding
matrix by $u_0v_0$ gives \eqref{ex:pivot} with $x=u/u_0$. The two
normalizations use no square roots, including in characteristic two.

In reverse take both bases to be $x,e_1,\ldots,e_{n-1}$. The matrix
$(x-e_0)e_0^{\mathsf t}$ has square zero. The displayed map therefore
inverts the basis matrix, and the required combinations are the one in
\eqref{ex:pivot} and the available diagonal projectors.
\end{proof}

\begin{example}[A line of arithmetic tests]\label{ex:small}
Consider the following symmetric space, temporarily allowing arbitrary
field coefficients. Here $D\in F$ is fixed and $a,b,d,e$ vary.
\[
     W_D=\left\{\begin{pmatrix}
          a&b&b\\ b&d&Da\\ b&Da&e
          \end{pmatrix}\right\}.
\]
Its normalized vectors in \eqref{ex:pivot} are exactly $(1,z,z)^{\mathsf t}$
with $z^2=D$. If $T$ is the tensor of the four coefficient matrices in
the order $a,b,d,e$, a restriction in the positive case is
\[
 A=B=\begin{pmatrix}1&0&0\\-z&1&0\\-z&0&1\end{pmatrix},
 \qquad
 C=\begin{pmatrix}1&z&D&D\\0&0&1&0\\0&0&0&1\end{pmatrix}.
\]
For $D=2$ this gives subrank two over $\QQ$ and three over $\RR$.
For $D=-1$ it gives two over $\RR$ and three over $\CC$. The example
also locates a difficulty with arbitrary coefficient spaces. The
coefficient of $a$ has rank three when $D\ne 0$, and its entries depend
on $D$. We next separate the equations from the individual slices.
\end{example}

\section{Arithmetic with private pairs}

A wire is an input or an auxiliary variable. Additions and multiplications
use two arguments and one output. Any of their three positions may use
an existing wire or the literal $1$. Write a zero condition on $u$ as
$u+1=1$. Implement negation by adding a new wire to its argument and
requiring the sum to be zero. The zero wire itself can be defined by
$z+1=1$. Signed binary constants use doubling, addition and negation.
Binary powers use repeated squaring. Gates producing new wires are
evaluated in order, with separate equations for required tests. Requiring
two previously computed expressions to agree is a multiplication by $1$
with prescribed output.

Over any commutative ring each introduced value is uniquely determined
by the inputs. Elimination of the new wires therefore preserves the
coordinate ring of the original system. Always append the harmless
gate $1\cdot 1=1$. This supplies literal occurrences even for the empty
system. Retain each input variable that does not occur in the equations.

Replace each gate by an equality among products, as follows.
\begin{equation}\label{ex:gates}
\begin{array}{c@{\qquad}c@{\qquad}c}
\text{gate}&\text{products in order}&\text{allowed entries}\\ \midrule
 uv=w &(uv,\ w\cdot 1)&(s,s)\\
 u+v=w &(u\cdot1,\ v\cdot1,\ w\cdot1)&(s,t,s+t)
\end{array}
\end{equation}
The letters $s,t$ in this table represent independent parameters, fresh
for each gate. At this stage the products are instructions for
choosing coordinates. Their numerical values are enforced by rank one.

\paragraph{Factor positions.}
Give every factor of every displayed product its own positive coordinate.
Call these the gate coordinates. A square gets two different coordinates.
Multipliers $1$ also receive private coordinates, including the last $1$
in the multiplication row of \eqref{ex:gates}. Call the two coordinates
of each product a designated pair. No two such pairs intersect.

\paragraph{Copies of a wire.}
For a wire with $d>0$ factor positions, create $d$ copies, one for each
position, in any fixed order. For an unused variable create one copy.
Do the same for the literal $1$, using all its factor positions, and mark
its first copy as fixed. Give each copy other than this fixed one an
additional positive coordinate, its reference coordinate. In particular
the later copies of the literal have references. We shall use one
first-row parameter for each free copy, and use $M_{00}$ for the fixed
one. The reference and gate coordinates of a free copy carry its common
parameter in the first row of $M$.

\paragraph{Equality of successive copies.}
Introduce one further positive coordinate $c$. Put $M_{0c}=M_{00}$.
For each edge of each chain of successive copies introduce two fresh
positive coordinates $h,h'$, respectively belonging to the two end
copies. Their first-row entries are tied to their respective copy
parameters. Add the two designated pairs
\[
                   \{c,h\},\qquad\{c,h'\}
\]
and prescribe $(M_{ch},M_{ch'})=(s,s)$ with a new independent parameter
$s$. We refer to $h,h'$ as link coordinates. Only the link pairs reuse
the multiplier $c$. The gate coordinates do not use it. The fixed
literal copy has no reference coordinate, and its gate and link entries
in row zero both equal $M_{00}$.

\paragraph{The matrix space.}
Include index $0$ and all positive coordinates just listed. Take
symmetric matrices $M$ with independent $M_{00}$ and free copy
parameters, the indicated first-row entries and the designated entries
in \eqref{ex:gates} and on the links. Allow every remaining positive
entry freely, subject only to symmetry. In particular no positive
diagonal entry is constrained. Denote this module over $\ZZ$ by $W$,
and use $W_R$ for the same rules over a commutative ring $R$.

\begin{proposition}[Evaluation]\label{ex:eval}
Over each $R$ the normalized vectors in \eqref{ex:pivot}, with $W_R$
as matrix space, are in natural bijection with $X(R)$. Both directions
are given by integer polynomials.
\end{proposition}

\begin{proof}
On $xx^{\mathsf t}$ with $x_0=1$, entry $(0,i)$ equals $x_i$. Hence
$x_c=1$, and every coordinate tied to a copy has that copy's value.
The fixed literal copy is one. Equality of the two link entries forces
the two corresponding values to agree because the common multiplier is
$x_c=1$. Induction along each chain gives a unique value for each wire
and fixes all literal positions to one. The designated gate entries are
now precisely the indicated products. Their membership in the indicated
linear spaces imposes exactly the original gate equations. Reading the
input references gives a point of $X$.

Conversely, evaluate the circuit, assign all copies their wire values and
fill every coordinate as prescribed. All first-row and pair rules follow.
The only choices made were the original input values. The two procedures
are polynomial substitutions inverse to one another on the equations.
\end{proof}

\section{An integral basis of sparse slices}

Write $g$ for the number of gates, $p$ for the total number of gate
products, $b$ for the number of links and $l$ for the number of free
copies, including unused variables. The format is determined by
\begin{align}
 n&=2+l+2p+2b,\label{ex:size1}\\
 m&=1+l+\bigl(p-g\bigr)+b+
         \binom{n-1}{2}-(p+2b)+(n-1).\label{ex:size2}
\end{align}
Indeed there are $1+l$ first-row parameters, $p-g$ gate parameters and
$b$ link parameters. The remaining terms count the free positive pairs
and diagonals. The number $p$ lies between $2g$ and $3g$ and $b\le 2p$.
This gives the asserted linear bound for $n$ including the cost of naming
input variables. In particular the dense array has $O(n^4)$ entries.

For $i\ne j$ positive put
\[
            P_{ij}=(e_i+e_j)(e_i+e_j)^{\mathsf t}.
\]
The following list defines the actual third slices of $T$. The required
coefficient of each designated pair is read in a single off-diagonal
position.
\begin{enumerate}
\item For each first-row parameter take its indicator in row and column
zero, with all positive entries zero. Entry $(0,0)$, when present, is
included once.
\item For each gate parameter take $P_{ij}+P_{kl}$, where the two pairs
are precisely those in which it occurs. For the addition gate, the two
different parameter slices both use the output pair.
\item For each link take the matrix
\[
          e_c(e_h+e_{h'})^{\mathsf t}+(e_h+e_{h'})e_c^{\mathsf t}.
\]
\item For each undesignated positive pair take $P_{ij}$ and for each
positive index take $E_{ii}$.
\end{enumerate}

\begin{lemma}[Size and independence]\label{ex:sparse}
These are binary matrices with the rank and support bounds in
Theorem~\ref{ex:main}. Over every commutative ring the list is a basis
for $W_R$, with coefficient extraction given by integral linear forms
on the ambient matrix entries. Over every field the resulting tensor
is concise.
\end{lemma}

\begin{proof}
Every first-row slice has image in the span of $e_0$ and a single vector
supported on the positive indices. A free copy uses at most its reference,
one gate coordinate and two link coordinates. Its slice has at most eight
ones. The fixed copy is a chain endpoint. Its slice has at most
$1+2(1+1+1)=7$ ones from the pivot, $c$, its gate coordinate and a link
coordinate. Each gate parameter uses two disjoint pairs and therefore
gives eight ones and rank two over every field. A link gives four ones
and rank two. The last group consists of rank-one matrices. Thus there
are at most $1+l+p-g+b\le n$ exceptions to rank one.

To recover coefficients, read $M_{00}$ and the first-row reference
entries. For a gate read the first pair for multiplication and the first
two pairs for addition. For each link read one of its entries. Read
all undesignated positive off-diagonal entries. Subtract the resulting
linear combination and read the remaining positive diagonal entries.
Each step is forced and the unused entries match by the defining rules.
The order matters on the diagonal since $P_{ij}$ contributes there too.
The extraction uses no division and extends linearly to all matrices.
This proves the basis assertion, in particular full third flattening rank.

The $n-1$ positive diagonal slices supply all positive coordinate
directions among their columns. Column zero of the pivot slice has
zeroth entry one. This supplies the remaining direction. Symmetry gives
the same statement for rows. These are the other two flattening tests.
There are at least $n$ slices, and independence in the symmetric space
gives $m\le n(n+1)/2$.
\end{proof}

For a check on the sizes, consider the single test $z^2=1$ and the
appended constant gate. There are $p=4$ products. The variable $z$ has
two positions and the literal has six. There are $b=1+5=6$ links and
$l=2+5=7$ free copies. Equations~\eqref{ex:size1} and \eqref{ex:size2}
give $n=29$ and $m=406$. The two copies of $z$ give the same value by
one link. The first gate therefore gives $z^2=1$ even in characteristic
two. The redundancy in the size will be useful when examining local
equations at full restrictions.

\begin{remark}[Where rank two enters]\label{ex:sharp}
For symmetric slices of rank at most one, full first flattening rank is
already sufficient for a full restriction. Choose $n$ column directions
from nonzero slices forming a basis. Each slice has row direction
proportional to its column direction, so Lemma~\ref{ex:bases} applies
to the selected list. Full first flattening rank is necessary in every
case by monotonicity. Thus on this symmetric class the change from a
bound of one to a bound of two on slice rank changes what a single
flattening test can decide.
\end{remark}

\section{The two decision reductions}

Suppose a threshold $r$ in the unrestricted binary input problem exceeds
a mode dimension. Send it to the equation $1=0$. Otherwise let the
dimensions be $d_1,d_2,d_3$ and use three matrices of variables with
$r$ rows and $d_1,d_2,d_3$ columns respectively. The equations are
\[
  \sum_{i,j,k}T_{ijk}A_{pi}B_{qj}C_{sk}=
     \begin{cases}1&p=q=s,\\0&\text{otherwise},\end{cases}
       \qquad 1\le p,q,s\le r .
\]
These $r^3$ equations have polynomial total size because the input
lists the whole tensor. Restriction to a larger unit implies restriction
to this one by projection. Consequently the displayed system decides
the threshold. For a version requiring $A=B$ in matching dimensions,
one simply identifies their variables.

For the reverse direction Lemmas~\ref{ex:chart} and~\ref{ex:sparse}
and Proposition~\ref{ex:eval} give full restriction precisely when the
system has a point. Keeping only the positive diagonal labels and
dropping index zero in the first two modes gives $\diagT{n-1}$ in all
cases. This proves \eqref{ex:two}. Recovery consists of inverting $A$,
finding a column with nonzero zeroth entry, dividing by that entry and
reading the original variables. All operations have polynomial arithmetic
cost. The extraction need not enumerate rank-one elements of the slice
space.

The decision reductions process integer descriptions only. Recovery
from a given restriction operates on field elements. A single recovered
value can have far more bits than the original tensor.

\chapter{The scheme of full restrictions}\label{ex:ch2}

Two questions about the reduction have different answers. Does a
normalized rank-one matrix retain the equations of the input, including
multiplicities? Yes, by direct substitution. Does an \emph{arbitrary}
full restriction give the same scheme as the input? One already sees
extra freedom in rescaling the two bases. We shall find an open part of
the space of maps where all this extra freedom is smooth and explicitly
parametrized. The open part has points over every input point, even over
the smallest fields.

\section{What the minors retain}

Work over $\ZZ$, with arbitrary base change understood. An affine scheme
here can be read concretely as polynomial equations evaluated in every
commutative ring with identity. A condition that an element be a unit
specifies a principal open set. An isomorphism given by substitutions
in this description keeps the full ideals, including nilpotents.

Take $W$ and $T$ from Chapter~\ref{ex:ch1}. Let $\mathcal L$ be the
subscheme of $W$ defined by $M_{00}=1$ and all minors of order two.
Let $Y$ be the affine cone
\begin{equation}\label{ex:Y}
                Y=\{u\in\mathbb A^n: uu^{\mathsf t}\in W\}.
\end{equation}
Its equations are homogeneous quadrics in $u$. Over rings, a column
of an invertible matrix is \emph{unimodular}, meaning its entries
generate the unit ideal. The cone also includes vectors that fail
this condition.

\begin{proposition}\label{ex:minors}
There are isomorphisms over $\ZZ$
\[
        \mathcal L\simeq Y\cap\{u_0=1\}\simeq X,\qquad
        Y\cap\{u_0\text{ invertible}\}\simeq \mathbb G_m\times X.
\]
Here $\mathbb G_m$ is the multiplicative group of units.
\end{proposition}

\begin{proof}
The minors using row and column zero give
$M_{ij}=M_{i0}M_{0j}$ modulo $M_{00}-1$. After these substitutions,
symmetry gives $M=uu^{\mathsf t}$ with $u$ the first column. Every
remaining minor becomes identically zero. This is an elimination by
monic linear relations in the entries away from row and column zero.
It can be performed first in the ambient symmetric matrix and then on
the linear equations defining $W$. Proposition~\ref{ex:eval} identifies
the resulting scheme. For the last isomorphism record $u_0$ and
$u/u_0$, with inverse given by multiplication.
\end{proof}

The normalization matters. For example, at $u_0=0$ the first-row
relations all become vacuous. Several independent vectors there can
have no interpretation as evaluations of even a small portion of the
input circuit. This surplus of vectors will allow us to complete a
basis while keeping precise control of the local equations.

\section{Equations for all three maps}

Let $\mathcal R_T$ denote the affine scheme of triples $(A,B,C)$ solving
the full restriction equations of Chapter~\ref{ex:ch1}, with sizes
$n\times n$, $n\times n$ and $n\times m$. Let $\mathcal R_T^{=}$ denote
its closed subscheme defined by $A=B$. Write
\[
 \mathcal B(Y)=
   \{(u_0,\ldots,u_{n-1})\in Y^n:
          \det[\,u_0\ \cdots\ u_{n-1}\,]\text{ invertible}\},
\]
where the $u_i$ in this display denote entire columns. We write $(u_i)_j$
for their coordinates.

\begin{lemma}[Ordered columns]\label{ex:columns}
There are isomorphisms
\[
       \mathcal R_T\simeq \mathcal B(Y)\times \mathbb G_m^n,
       \qquad \mathcal R_T^{=}\simeq\mathcal B(Y).
\]
\end{lemma}

\begin{proof}
The sum of the slice equations still equals the identity over a
commutative ring. Taking determinants shows that $\det A$ and $\det B$
are units, since a factor of a unit is a unit. Let $U=A^{-1}$ and
$V=B^{-1}$ with columns $u_i,v_i$. The equations say that
$u_iv_i^{\mathsf t}$ is expressed by row $i$ of $C$. Since the slices
form a basis with linear coefficient extraction, $C$ is recovered
uniquely and regularly once all these products belong to $W$.

Fix $i$. Let $\lambda$ be row $i$ of $U^{-1}$, so $\lambda u_i=1$.
Multiplying the symmetry equation
$u_iv_i^{\mathsf t}=v_iu_i^{\mathsf t}$ on the left by $\lambda$ yields
$v_i=d_i u_i$ with $d_i=\lambda v_i$. The element $d_i$ is a unit
because $v_i$ is unimodular. Membership now says exactly that $u_i$
belongs to $Y$. Conversely any such $U$ and units $d_i$ give
$V=U\diag(d_i)$ and the unique $C$ already described. These formulas
are mutually inverse on the given schemes. Equality of $A$ and $B$
amounts to $d_i=1$ for all $i$.
\end{proof}

On the open set where $(u_0)_0$ is invertible we can project to $X$
by normalizing the first column. This projection admits a section given
by the two identical bases in Lemma~\ref{ex:chart}. A section alone
would say little about nearby restrictions. For example, in the
intersection of two lines, projection to either line admits a section
and can introduce a singularity at their intersection. We need the
remaining columns to vary freely in smooth charts. The coordinate
vectors used to prove the decision equivalence can be singular points
of $Y$, so we will change the completion.

\section{Choosing a smooth completion}

Keep the notation $g,p,b,l$ of \eqref{ex:size1}. The appended constant
gate guarantees at least four positions of the literal, hence at least
three links in its chain. Name the link coordinate of the fixed copy
$h$ and its partner $h'$. Name the coordinates of the next link $j,j'$.
All four are distinct. In this section $y$ denotes one vector in $Y$.

At $y_0=0$, the equations on positive coordinates have a simple form.
Each gate contributes a single equation
\begin{equation}\label{ex:block}
     y_1 y_2-y_3 y_4=0
     \quad\text{or}\quad
     y_1 y_2+y_3 y_4-y_5 y_6=0
\end{equation}
in local numbering within its own disjoint block. Each link
$(a,a')$ contributes $y_c(y_a-y_{a'})=0$. No reference coordinate
appears in these equations. On an open set where any chosen entry of
a gate block is a unit, its partner is found uniquely from that equation.
Such a block is an open subset of affine space in the remaining
coordinates.

\begin{lemma}[Charts at infinity]\label{ex:infty}
The cone $Y$ has opens of the following two kinds, obtained in each
case by also choosing one invertible coordinate per gate block.
\begin{enumerate}
\item Require $y_h-y_0$ and a specified link difference $y_a-y_{a'}$
to be units. On this open, $y_0=y_c=0$. It is isomorphic to an open
in affine space of dimension $n-2-g$ over $\ZZ$.
\item Require $y_c-y_0$ and $y_c$ to be units. On this open, $y_0=0$
and the coordinates in each link agree. It is isomorphic to an open
in affine space of dimension $n-1-b-g$ over $\ZZ$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first-row conditions include
$y_0(y_h-y_0)=0$ and $y_0(y_c-y_0)=0$. In either open one equation
forces $y_0=0$, after which every other first-row equation vanishes.
In the first open one link equation forces $y_c=0$, killing all the
others. In the second, all $b$ link equations eliminate distinct partner
coordinates. In each case eliminate one further variable per gate
using \eqref{ex:block}. These substitutions give the claimed open
coordinates and dimensions. In particular no passage to reduced
schemes occurred.
\end{proof}

\begin{lemma}[Integral basis]\label{ex:intbasis}
In the coordinate hyperplane $y_0=0$ there is a basis over $\ZZ$
consisting of $n-2$ vectors in charts of the first kind and one vector
in a chart of the second kind. All unit tests used for these vectors
have value $1$ or $-1$.
\end{lemma}

\begin{proof}
In every gate block choose the first coordinate in \eqref{ex:block}.
Form a vector $w$ with ones in these chosen coordinates and in $h,j$,
and zeros elsewhere. This vector has $w_c=0$ and both selected link
differences equal to one. Every gate product is zero.

We construct a basis of the subspace $y_0=y_c=0$. Start with $w$.
For each coordinate $i$ other than $0,c,h$ we want to add the vector
$w+e_i$. This works unless $i$ is a chosen gate coordinate or the partner of that
coordinate. Indeed the link coordinates are separate from the gate
blocks, and at least one of the two selected link differences remains
one after a single increment. The value at $h$ stays one. In a gate
block, incrementing the chosen coordinate itself changes it to two.
To keep a unit test valid over $\ZZ$, we handle this case separately
as well.

Specifically, within any block let $r$ be its chosen coordinate, $s$
its partner and $t$ a coordinate of a different pair. Keep the vector
$w+e_t$ already supplied. For the indices $r$ and $s$ use respectively
\[
                   w-e_r+e_t,\qquad w-e_r+e_t+e_s .
\]
Both have a unit at $t$, and both kill each product in that block.
All other blocks are unchanged. Thus every vector constructed belongs
to a first-kind chart with admissible unit tests.

To see the basis assertion, subtract $w$ from the other vectors.
We now have $e_i$ for all regular increments, including each $e_t$.
The two modified vectors give $-e_r+e_t$ and $-e_r+e_t+e_s$ after
subtraction. They yield $e_r$ and $e_s$ integrally. Finally $w$ supplies
$e_h$. This generates the indicated free module with exactly its rank
in vectors. For the remaining vector set $y_c=1$, all links zero,
and put a single one in the chosen position of every gate block, with
everything else zero. It belongs to the second kind of chart and
completes the basis integrally.
\end{proof}

\section{An open product with the input scheme}

\begin{theorem}[Local equations of restrictions]\label{ex:smooth}
For the tensor of Theorem~\ref{ex:main} there is an open subscheme of
$\mathcal R_T^{=}$ isomorphic over $\ZZ$ to $X\times U$, where $U$ is
an open in $\mathbb A^D_{\ZZ}$ with an integral point and
\[
                D=1+(n-2)(n-2-g)+(n-1-b-g).
\]
An open subscheme of $\mathcal R_T$ is isomorphic to
$X\times U\times\mathbb G_m^n$. In particular these opens project
smoothly to $X$ with sections. The conclusion holds after every
base change.
\end{theorem}

\begin{proof}
Use Lemma~\ref{ex:columns}. In the first column require a unit in the
zeroth coordinate, so Proposition~\ref{ex:minors} gives the factor
$\mathbb G_m\times X$. Assign to each of the remaining columns one of
the opens of Lemma~\ref{ex:infty} containing the corresponding integral
basis vector of Lemma~\ref{ex:intbasis}. These columns have zeroth
coordinate zero identically. Consequently the determinant of the
column matrix is the first pivot times the determinant of the remaining
positive square block. The invertibility condition is independent of
$X$. Imposing it on the product of the indicated opens, including the
first pivot, gives $U$ of the stated dimension. Taking pivot one and
the fixed integral basis gives the required integral point of $U$.
The free units $d_i$ account for the last factor when the maps can
differ.
\end{proof}

\begin{corollary}[Local singularities]\label{ex:sing}
Let $x$ be a point of any scheme of finite type over $\ZZ$. Up to
adding smooth coordinates, its local singularity occurs in a scheme
of full restrictions of a tensor as in Theorem~\ref{ex:main}. At an
$F$-rational point $x$ of a fiber of $X$, the corresponding completed
local ring in the fiber of $\mathcal R_T^{=}$ is
\[
                 \widehat{\mathcal O}_{X_F,x}[[t_1,\ldots,t_D]] .
\]
For $\mathcal R_T$ there are $D+n$ formal variables.
\end{corollary}

\begin{proof}
Choose an affine neighborhood of the point and present its coordinate
ring by finitely many generators and integer polynomial relations. This
is possible because $\ZZ$ is Noetherian. Apply Theorem~\ref{ex:smooth}
with this neighborhood as $X$, and take the point supplied by the
section. In the fiber, translating the auxiliary coordinates by their
values gives the asserted power series ring upon completion, since
localizing at functions nonzero at the point does not change that local
ring.
\end{proof}

This is the sense of singularity type used in universality statements
such as Lee and Vakil's theorem on incidence schemes~\cite{ex:lv}.
Here the proof exhibits the actual open product. It does not assert
that every restriction has this local description, or that the entire
space of maps is irreducible whenever $X$ is irreducible.

\begin{example}[A doubled root]
For the previous test $z^2=1$ the normalized matrix scheme has coordinate
ring $\ZZ[z]/(z^2-1)$. Over a field of characteristic different from two
the two points are separate. Over $\FF_2$ the ring is
$\FF_2[\epsilon]/(\epsilon^2)$ with $\epsilon=z-1$. In the ring
$\FF_2[\eta]/(\eta^2)$ the choices $z=1$ and $z=1+\eta$ agree modulo
$\eta$ but give different normalized matrices. At the section of
Theorem~\ref{ex:smooth} these choices survive among actual restrictions
with identical first two maps. Thus even when the normalized point
is unique over the field, its infinitesimal freedom can remain visible
in the space of transformations.
\end{example}

\section{Counting with a fixed completion}

There is also a useful closed normalization, simpler than the open one
above. Impose $A=B$ and require that the inverse column matrix
$A^{-1}$ have positive columns $e_1,\ldots,e_{n-1}$ and zeroth column
with zeroth entry one. These are polynomial conditions on the restriction
scheme because $A^{-1}$ is regular there. Equivalently, require $Ae_i=e_i$
for $i>0$ and $A_{00}=1$, which forces
$A^{-1}=I-(A-I)$. We call these restrictions normalized in this section.

\begin{proposition}\label{ex:count}
The scheme of normalized restrictions is isomorphic to $X$. For every
fixed finite field $F$, counting normalized full restrictions is
$\#\mathrm P$-complete under parsimonious reductions, even with the
promises on the input tensors in Theorem~\ref{ex:main}.
\end{proposition}

\begin{proof}
The columns other than the zeroth are fixed points of $Y$. The
determinant of the chosen column matrix is one. By
Lemma~\ref{ex:columns} and Proposition~\ref{ex:minors} the only
remaining choice is a point of $X$, including the unique coefficients
of the third map.

For membership, guess each matrix entry in a fixed unique binary
encoding, rejecting unused bit strings. Test the slice equations and
normalization by field arithmetic. For hardness start from a polynomial
time verifier with a specified polynomial number of binary witness
bits. Its computation on a fixed problem input and the varying witness
bits can be unrolled into a polynomial size Boolean circuit, using one
layer per time step on the polynomially many tape cells. Use
$w^2=w$ for each witness bit, multiplication for conjunction and
$w+w'=1$ for negation. Prescribe the accepting output to be one.
A field has exactly the two idempotents zero and one. Every accepted
witness has a unique assignment to all gates, and the later reduction
steps also extend assignments uniquely. Thus the number of normalized
restrictions equals the number of accepted witnesses, as required by
the verifier definition of $\#\mathrm P$.
\end{proof}

The qualification on the count is essential to this proof. For instance,
over $\FF_q$ the count of all unrestricted full triples for these inputs
is divisible by $(q-1)^n$ by Lemma~\ref{ex:columns}. Even after removing
that factor there can be many ways of completing a column, and several
columns can have nonzero zeroth entry.

\chapter{Products, powers and exact attainment}\label{ex:ch3}

Given a tensor for which full restriction is impossible, can one
recover the missing direction by combining many copies and changing
bases on all copies at once? For the arithmetic construction the answer
comes from the symmetry of a single contracted slice. A stronger result
holds for arbitrary three-tensors with two prescribed modes of equal
dimension. We give both proofs. The first extracts the arithmetic
witness directly, while the second explains why two simultaneous bases
descend under a grouped product.

\section{A degeneration and a restriction in every degree}

Return first to the sparse tensor $T$. Select in the third mode the
pivot slice, labeled $0$, and the $n-1$ positive diagonal slices,
labeled by their respective indices. Let $J$ be the set of positive
coordinates carrying $M_{00}$ in the first row. The selected tensor is
\begin{equation}\label{ex:sel}
       T'=\diagT n+R,\qquad
       R=\sum_{j\in J}(e_0\otimes e_j+e_j\otimes e_0)\otimes e_0 .
\end{equation}
It has all diagonal entries one. Every other nonzero entry goes from
the third label $0$ to exactly one positive index in the first two
positions.

\begin{proposition}\label{ex:asym}
For every field $F$, the geometric border subrank of $T$ is $n$ and
$\Asub_F(T)=n$. More precisely, for each $k\ge 1$ there are coordinate
restrictions proving
\[
  \Qsub_F(T^{\boxtimes k})
       \ \ge\ \max_{0\le h\le k}\binom{k}{h}(n-1)^{k-h}
       \ \ge\ \frac{n^k}{k+1}.
\]
All maps for the first inequality use only coefficients zero and one.
\end{proposition}

\begin{proof}
Scale the positive coordinates of $T'$ by $t$ in the first two modes
and by $t^{-2}$ in the third, keeping coordinate zero fixed. These operations
over $F(t)$ give $\diagT n+tR$, regular at zero, with the required
specialization. After extension to the algebraic closure, the value at
zero lies in the Zariski closure of the images at nonzero parameters.
Equivalently one may clear the pole by multiplying the entire third
map by $t^2$ and taking the leading coefficient. No use is made of
infinitely many distinct elements of $F$. First flattening rank at most
$n$ is a closed determinantal condition, which gives the matching upper
bound.

For a word $w$ of length $k$ over $\{0,\ldots,n-1\}$, let $Z(w)$
be its number of zero letters. In any supported triple $(u,v,w)$ of
$(T')^{\boxtimes k}$, both $Z(u)$ and $Z(v)$ are at most $Z(w)$.
Every position using a term of $R$ contributes one to
$2Z(w)-Z(u)-Z(v)$, and every diagonal position contributes zero.
Project in all three modes onto the words having $Z=h$. The difference
vanishes, so the only surviving triples are $(w,w,w)$, each with
coefficient one. This gives exactly the displayed binomial size.

The sizes sum to $n^k$ by the binomial theorem over the integers.
They count coordinates, even if the characteristic divides a binomial
coefficient. Taking $k$th roots between the lower bound and the
dimension upper bound $n^k$ proves the asymptotic claim.
\end{proof}

One can sharpen the polynomial factor without changing the maps. Choose
a word uniformly. The count $Z$ has mean $k/n$ and variance
$\sigma^2=k(n-1)/n^2$. By Chebyshev's inequality at least three
quarters of the words have $|Z-k/n|\le 2\sigma$. An interval of length
$4\sigma$ contains at most $4\sigma+1$ integers, so one obtains
\begin{equation}\label{ex:conc}
           \Qsub_F(T^{\boxtimes k})
                \ge \frac{3n^k}{4(4\sqrt{k(n-1)}/n+1)} .
\end{equation}
For fixed $n$, the loss in this demonstration is of order at most
$\sqrt{k}$ as a multiplicative factor. Neither binomial extraction nor
concentration settles equality with $n^k$ at a single degree.

\section{Extracting a point from an auxiliary product}

Let $S$ have format $a\times a\times d$. We group first modes together,
second modes together and third modes together. Under this convention
the slice space of $T\boxtimes S$ is $W_T\otimes W_S$ inside the
matrices on $F^n\otimes F^a$. Indeed the individual slices are
Kronecker products of individual slices of the factors.

\begin{lemma}[Direct extraction]\label{ex:direct}
Suppose $W_T$ is symmetric and contains all $E_{ii}$ for $i>0$. From
any restriction of $T\boxtimes S$ to $\diagT{na}$ one can obtain a
normalized vector of \eqref{ex:pivot} using only the first basis of
Lemma~\ref{ex:bases}.
\end{lemma}

\begin{proof}
In the first basis choose a column $u$ with $u_{0,\alpha}\ne 0$
for some $\alpha$. Its matching right column $v$ is nonzero, so for
some $\beta$ the vector $(v_{j,\beta})_j$ is nonzero. Contract
$uv^{\mathsf t}\in W_T\otimes W_S$ on auxiliary row $\alpha$ and
auxiliary column $\beta$. The result
\[
                   (u_{i,\alpha})_i(v_{j,\beta})_j^{\mathsf t}
\]
belongs to $W_T$, since each simple matrix in the product space
contracts to a scalar times a matrix of $W_T$. It is nonzero and
symmetric. As in Lemma~\ref{ex:chart}, the vector
$x_i=u_{i,\alpha}/u_{0,\alpha}$ satisfies \eqref{ex:pivot}. Existence
of $\beta$ proves correctness without needing to compute $v$.
\end{proof}

Taking $S=T^{\boxtimes(k-1)}$ for $k\ge2$ shows that a full restriction
of any positive power yields a point of $X(F)$. In the other direction
tensor the three maps of a full restriction $k$ times and identify
the word basis with the standard basis of size $n^k$. This completes
the proof of Theorem~\ref{ex:main}.

The same proof excludes any auxiliary tensor with matching first two
dimensions when $X(F)$ is empty and the requested output is
$\diagT{na}$. It would be a different question to ask whether
$T\boxtimes S$ can produce $\diagT n\boxtimes S$ with an unchanged
auxiliary tensor of smaller subrank. In that question the output need
not supply the bases used in the proof.

\section{A simultaneous independence lemma}

To descend a restriction without symmetry we must choose several
contracted rank-one matrices, and the desired left and right bases must
use the same choices. The requisite min--max statement is Edmonds'
matroid intersection theorem~\cite{ex:edmonds,ex:edmonds2}. We give the
linear version to specify how a basis can be obtained over any field.

\begin{lemma}[Linear matroid intersection]\label{ex:mi}
Let $(p_e,q_e)$ for $e\in E$ be a finite list of pairs of vectors in
two finite-dimensional spaces over $F$. Write $\rho_p(D)$ for the
dimension of the span of the $p_e$ with $e\in D$, and define
$\rho_q(D)$ similarly. The maximum size of an index set independent
in both lists is
\begin{equation}\label{ex:minmax}
             \min_{D\subseteq E}
                    \bigl(\rho_p(D)+\rho_q(E\setminus D)\bigr).
\end{equation}
A maximizing set is obtainable by polynomially many linear independence
tests and elementary graph operations.
\end{lemma}

\begin{proof}
For a common independent set $I$, split $I$ into its intersections
with $D$ and $E\setminus D$. Bounding the two parts separately gives
the upper bound. To prove equality start with $I=\varnothing$ and use
the following procedure at any common independent set $I$.

On the vertex set $E$, mark an outside index $x\in E\setminus I$ as
a source when $p_x$ can be added independently to $p_I$, and as a sink
when $q_x$ can be added independently to $q_I$. For $y\in I$ and
$x\notin I$, draw the following arcs.
\begin{itemize}
\item Draw $y\to x$ if $I-y+x$ is independent in the $p$ list.
\item Draw $x\to y$ if $I-y+x$ is independent in the $q$ list.
\end{itemize}
Here $I-y+x$ means delete $y$ and insert $x$. For a vector in the span
of the current independent list the allowed deletions are exactly the
indices of its nonzero coefficients, by uniqueness of expansion.

Suppose there is a shortest path from any source to any sink,
\[
           x_0,y_1,x_1,\ldots,y_s,x_s .
\]
The case $s=0$ permits an immediate addition. In general delete all
the $y_i$ and insert all the $x_i$. For the $p$ list, each $x_i$ with
$i>0$ lies in the span of $p_I$, as otherwise it is a later source.
The coefficient of $p_{y_i}$ is nonzero by the incoming arc. The
coefficients of $p_{y_j}$ for $j<i$ are zero since an arc
$y_j\to x_i$ would shorten the path. Thus modulo the retained vectors
the $s$ inserted vectors with $i>0$ have a triangular coefficient matrix
with nonzero diagonal. The remaining vector $p_{x_0}$ is outside the
original span. This proves independence. For the $q$ list the argument
runs in reverse. Each $q_{x_{i-1}}$ for $1\le i\le s$ has nonzero
coefficient at $q_{y_i}$ and zero coefficients at $q_{y_j}$ for
$j>i$. The last vector $q_{x_s}$ lies outside the original span.
The new set is common independent and has one more element.

If there is no path, let $L$ be all indices reachable from the sources,
including the sources. For $x$ outside $I$ and outside $L$, the vector
$p_x$ is in the span of $p_I$ and has zero coefficients at every index
in $I\cap L$, since an arc from one of them would reach $x$. Thus
$\rho_p(E\setminus L)=|I\setminus L|$. For $x$ outside $I$ in $L$,
it is not a sink, and all nonzero coefficients of $q_x$ in $q_I$
lead to reachable vertices. Hence $\rho_q(L)=|I\cap L|$.
Taking $D=E\setminus L$ attains the upper bound. Each successful step
increases $|I|$ and each graph requires only quadratically many
independence tests. Breadth-first search supplies the shortest path
or the required set $L$.
\end{proof}

\section{Full restriction descends to both factors}

For a matrix space $W$ on $F^n$ define $\nu_F(W)$ to be the largest
number of pairs $(p_i,q_i)$ with $p_iq_i^{\mathsf t}\in W$ such that
each of the two lists is independent. It ranges from zero to $n$.
Only the test $\nu_F(W_T)=n$ has so far been identified with a
subrank test. The distinction at smaller thresholds matters.

\begin{theorem}[Product criterion]\label{ex:product}
Let $T$ have format $n\times n\times m$ and $S$ have format
$a\times a\times d$, over an arbitrary field. Then
\begin{align}
   \nu_F(W_T)\nu_F(W_S)&\le \nu_F(W_T\otimes W_S)
       \le \min\{a\nu_F(W_T),n\nu_F(W_S)\},\label{ex:nubounds}\\
 \Qsub_F(T\boxtimes S)=na
       &\quad\Longleftrightarrow\quad
        \Qsub_F(T)=n\ \text{ and }\ \Qsub_F(S)=a.\label{ex:fullprod}
\end{align}
Given full restriction maps for the product, full maps for both factors
can be obtained with a polynomial number of field operations and zero
tests in the explicit input and witness sizes.
\end{theorem}

\begin{proof}
The lower bound is obtained by pairing all simple products of the two
independent lists on each side. For the upper bound let
$u_iv_i^{\mathsf t}\in W_T\otimes W_S$ for $1\le i\le r$ with both lists
independent. Form the list indexed by triples $(i,\alpha,\beta)$,
$1\le\alpha,\beta\le a$, with
\[
   p_{i,\alpha,\beta}=(u_{i;j,\alpha})_{0\le j<n},\qquad
   q_{i,\alpha,\beta}=(v_{i;j,\beta})_{0\le j<n}.
\]
Here $j,\alpha$ are the two component indices of a grouped coordinate.
Every product $p_{i,\alpha,\beta}q_{i,\alpha,\beta}^{\mathsf t}$
belongs to $W_T$ by contraction. Include zero vectors as well. Doing
so allows the entire Cartesian product of the coordinate choices.

Consider any partition of this list into $D$ and its complement.
Let $P$ be the span of its left entries on $D$, and $Q$ the span of
its right entries off $D$. For each $i$ one of the following holds:
\begin{equation}\label{ex:or}
           u_i\in P\otimes F^a
           \qquad\text{or}\qquad
           v_i\in Q\otimes F^a .
\end{equation}
Indeed if the first fails, some $\alpha$ gives a column outside $P$.
All triples with that $i,\alpha$ must be off $D$, so every
$\beta$ gives a column in $Q$. Independence of the original lists
bounds the number of indices satisfying the first alternative by
$a\dim P$, and the second by $a\dim Q$. Their union covers all
indices, so
\[
                  r\le a(\dim P+\dim Q).
\]
Apply Lemma~\ref{ex:mi} to obtain at least $\lceil r/a\rceil$ pairs
independent on both sides in the contracted list. This proves
$r\le a\nu_F(W_T)$. Exchanging the factors gives the other bound.

Using Lemma~\ref{ex:bases} at each full threshold proves
\eqref{ex:fullprod}. To recover maps, invert the first two product maps
and use their columns as the lists above. The intersection algorithm
gives $n$ pairs for $T$ and, after switching factors, $a$ pairs for $S$.
Invert each resulting basis matrix and solve the linear combination
equations for the third maps by elimination. All lists used have
polynomial length and the argument works without any generic choices.
\end{proof}

It is crucial that $\alpha$ and $\beta$ vary independently. Taking only
the same auxiliary index on the left and right would not justify
\eqref{ex:or}, even if one knew that the product possessed symmetric
slices in some other presentation.

\begin{corollary}\label{ex:allpowers}
For any $T$ of format $n\times n\times m$, the following statements
are equivalent over $F$.
\begin{enumerate}
\item $\Qsub_F(T)=n$.
\item Some positive grouped power has subrank $n^k$ in its degree $k$.
\item Every positive grouped power has subrank $n^k$ in its degree $k$.
\end{enumerate}
For a grouped product of finitely many such tensors, full restriction
holds exactly when it holds in every factor.
\end{corollary}

\begin{proof}
One full restriction tensors to full restrictions at all degrees.
For the converse split off the first copy in any degree at least two
and apply Theorem~\ref{ex:product}. The same induction deals with
distinct factors.
\end{proof}

Thus even a question with an unbounded existential quantifier over
positive powers reduces to the single-copy decision in this format.
For fixed $k$ one may instead write down the entire $k$th power in
polynomial time. If $k$ is provided in binary, the reduction in
Corollary~\ref{ex:allpowers} still decides the threshold from $T$ and
$k$ without expanding the power. It supplies no comparable compression
for a request to print maps of size $n^k$.

\section{Why smaller thresholds behave differently}

We give two examples to delimit the product proof. The first separates
the invariant in \eqref{ex:nubounds} from ordinary subrank. The second
locates the loss between its two bounds.

\begin{example}[Compression creates rank one]
Let $T$ have first two dimensions $n\ge 2$ and sole slice $I_n$.
There is no nonzero rank-one matrix in $W_T$, so $\nu_F(W_T)=0$.
Projection in the first two modes onto their first coordinates
gives $\diagT 1$, and third dimension one shows $\Qsub_F(T)=1$.
More generally $\nu_F(W_T)\le\Qsub_F(T)$ since one can complete
independent lists to bases, choose dual maps on the independent
vectors, and use their given slice combinations. There is no converse
at a general intermediate threshold. In proving Lemma~\ref{ex:bases}
we needed inverses in both modes precisely to prevent a rank drop
arising from compression.
\end{example}

\begin{example}[Strict growth of the independent lists]\label{ex:stars}
For $n\ge 4$ let $W$ be spanned by $E_{0j}$ and $E_{i0}$ with
$i,j>0$. Any rank-one matrix in $W$ has left direction $e_0$ or
right direction $e_0$. Otherwise its positive square block would
contain a nonzero product. Thus $\nu_F(W)=2$, achieved by
$E_{01},E_{10}$. In $W\otimes W$ there are $2(n-1)$ simultaneously
independent coordinate pairs coming from
\[
             E_{0j}\otimes E_{j0},\qquad
             E_{j0}\otimes E_{0j},\qquad 1\le j<n .
\]
Two more are supplied by $E_{01}\otimes E_{01}$ and
$E_{10}\otimes E_{10}$. Indeed their left indices are $(0,0)$
and $(1,1)$ and their right indices are interchanged, all disjoint
from the previous labels. This reaches the upper bound $2n$ in
\eqref{ex:nubounds} and exceeds the lower product $4$.
\end{example}

For the sparse tensor of an infeasible arithmetic input, the positive
diagonals show $\nu_F(W_T)=n-1$. Repeated application of
\eqref{ex:nubounds} gives
$\nu_F(W_{T^{\boxtimes k}})\le(n-1)n^{k-1}$. Replacing $\nu_F$ by
$\Qsub_F$ in this last upper bound would require a separate theorem.
What follows for subrank from the argument here is strict inequality
with $n^k$, compatible with the limiting growth in
Proposition~\ref{ex:asym}.

\chapter{Arithmetic of exact witnesses}\label{ex:ch4}

The same binary array can give very different answers over different
fields. Even when the answer is positive, the maps can require entries
of high algebraic degree, or rational numbers with long binary
expansions. Here we work out the consequences of the field-uniform
construction, paying attention to three distinctions. The field is
fixed for each decision problem, the polynomial equations are encoded
over the integers, and arithmetic cost for recovering a solution is
measured separately from the length of a displayed solution.

\section{Logical normal forms}

An existential field sentence consists of a block of existentially
quantified variables and a Boolean formula of equalities of polynomial
terms in the language of rings. For the ordered field of real numbers
one can also use order predicates. Define $\exists F$ in the ring
language to consist of the decision problems reducible in polynomial
time to truth of these sentences over $F$, using the discrete encoding
of Chapter~\ref{ex:ch1}. Allowing integer coefficients in binary does
not require a new symbol for every integer. Repeated doubling with
named intermediate variables suffices.

\begin{proposition}\label{ex:normal}
The problem $H_F$ is complete for $\exists F$. Over $\RR$ the same
problem is complete for the usual ordered version $\exists\RR$.
Consequently the subrank problem in Theorem~\ref{ex:main} has these
same classifications.
\end{proposition}

\begin{proof}
Subtract the two sides of each atomic comparison. Push negations
through the Boolean formula to its leaves, complementing the comparison
at a negated atom. A disequality $f\ne0$ is equivalent to
$\exists y\ (fy=1)$. For the real numbers use
\[
    f\ge 0\ \Longleftrightarrow\ \exists y\ (f=y^2),
    \qquad
    f>0\ \Longleftrightarrow\ \exists y\ (fy^2=1).
\]
The forward implications use real square roots, in the strict case
of $1/f$. The reverse implications use positivity of nonzero squares.
Apply the same rules to $-f$ for the other order comparisons.

Use separate new variables at different leaves. A conjunction joins
the two systems. To form a disjunction of systems $P_i=0$ and $Q_j=0$
use a fresh $b$ and the equations
\begin{equation}\label{ex:selector}
            b^2=b,\qquad bP_i=0\ \ (\text{all }i),\qquad
                          (1-b)Q_j=0\ \ (\text{all }j).
\end{equation}
If $b=1$ only the left system is imposed, and if $b=0$ only the right.
Any variables peculiar to the inactive branch can be set arbitrarily.
The field axiom excluding nontrivial idempotents gives the converse.
The total number of selector multiplications is at most quadratic in
the formula size, by charging each multiplication to an equation and
an ancestor of its defining node. Products can be retained as circuits.
Any evaluation gates introduced later in an inactive branch have
well-defined values for arbitrary inputs because all operations are
division-free. This proves the reduction to $H_F$. A conjunction of
polynomial equations is already an existential formula after
quantifying its variables, which proves membership.
\end{proof}

One can also start with a Boolean circuit with shared subexpressions.
For clarity, assign a bit $a$ to the truth value of each equality
$f=0$ and impose
\[
                a^2=a,\qquad af=0,\qquad fy=1-a .
\]
This forces $a=1$ exactly on equality, including when $f$ is identically
zero. For order predicates guard the equations for the predicate by
$a$ and those for its complement by $1-a$. Use the ordinary polynomial
rules for the Boolean gates on these bits. This avoids expansion into
a formula tree. Atoms with $f=0$ in the displayed construction leave
$y$ free. For the counting assertion in Proposition~\ref{ex:count}
we used a deterministic Boolean circuit with given input bits and
unique gate values, avoiding this freedom.

\section{Consequences for the customary fields}

\begin{corollary}\label{ex:fields}
With explicit binary tensors as input the following conclusions hold,
including hardness on the promised family of Theorem~\ref{ex:main}.
\begin{enumerate}
\item Over every field the problem is NP-hard. Over each fixed finite
field it is NP-complete.
\item Over $\RR$ it is $\exists\RR$-complete. Over $\CC$ it is
polynomial-time equivalent to complex polynomial feasibility, often
called the Hilbert Nullstellensatz decision problem.
\item Over $\QQ$ it is polynomial-time equivalent to deciding whether
one integer polynomial has a rational zero.
\end{enumerate}
These equivalences persist for the full threshold in every fixed
positive grouped power of the constructed input.
\end{corollary}

\begin{proof}
For NP-hardness use the verifier encoding from
Proposition~\ref{ex:count}. Existence of an accepting bit string works
over any field, since all Boolean gates preserve the set
$\{0,1\}$ and the input equations force membership in this set. For
a fixed finite field, each matrix entry can be written using a constant
number of bits and the field operations have fixed finite tables.
The polynomially many equations in the map entries are therefore
checked in polynomial time. For a threshold exceeding a mode dimension
the verifier rejects immediately.

The real assertion follows from Proposition~\ref{ex:normal}. The
complex problem uses exactly the equations defining $H_{\CC}$.
Here the convention for the positive answer is existence of a common
zero. For the rationals, first pass to a polynomial system of arithmetic
gates. If its equations are $f_i=0$, then the single equation
$\sum_i f_i^2=0$ is equivalent over $\QQ$, and the expansion is
polynomial in the number of gates since each equation has bounded
size. Conversely a single polynomial is already allowed. The last
assertion follows from Corollary~\ref{ex:allpowers}.
\end{proof}

For the real class see Schaefer, Cardinal and Miltzow~\cite{ex:etr}.
For the complex problem see Koiran~\cite{ex:koiran}. The reduction
requires no analytic number theory hypothesis. In particular any
qualification on a separate upper bound for complex feasibility must
be carried along when transferring that bound. Over $\QQ$ the relation
to Hilbert's tenth problem is an equivalence regardless of the status
of undecidability arguments. The negative answer claimed in
\cite{ex:rational} and used in the bounded-variable work of
Sun~\cite{ex:sun} would give undecidability here directly. No part of
our proof uses those arguments. A bound on the number of variables in
a single polynomial would not by itself give fixed binary tensor
dimensions. The number of gates for that polynomial can grow, and
there are only finitely many binary tensors of any fixed format.

\paragraph{What about coefficients from the field?}
The forward equations for a nonbinary input use the given entries of
the tensor as coefficients. Thus if entries are rationals, denominators
can be cleared and this changes neither the real nor the complex nor
the rational classification. More explicitly, multiply every equation
by the product of all input denominators. Its bit length is at most
the sum of their bit lengths plus one. In positive characteristic
clearing denominators requires that they be invertible there. For
a field presented with extra named constants there is a different
issue. The equivalence to integer systems in this paper makes no
assumption that an arbitrary named element can be defined by a
polynomial equation with integer coefficients.

\section{Witnesses of high degree and large height}

We give two families that separate existence from the cost of
displaying maps. Degree means field degree over $\QQ$. For a rational
number $u/v$ in reduced form with $v>0$ use the length
\[
        \lambda(u/v)=\left\lceil
                    \log_2(1+\max\{|u|,v\})\right\rceil .
\]
This measures explicit numerators and denominators, up to a constant
factor in the standard binary representation.

\begin{theorem}[Witness cost]\label{ex:cost}
There are two families of binary tensors of the form in
Theorem~\ref{ex:main}, indexed by $d\ge1$, with $n=O(d)$ and
$m=O(d^2)$, with the following properties.
\begin{enumerate}
\item In the first family full restriction is possible over a number
field of degree $2^d$. In every characteristic-zero full restriction,
the field generated by the entries of the first map alone contains a
number field of degree $2^d$.
\item In the second family there is a full restriction over $\QQ$.
For every rational full restriction, the maximum length $L$ of any
entry of the first map satisfies
\begin{equation}\label{ex:height}
                  2^d \le n^2 L+\log_2(n!).
\end{equation}
In particular $L$ grows at least exponentially in $d$ for large $d$.
\end{enumerate}
The conclusions also hold with the second map in place of the first.
\end{theorem}

\begin{proof}
For the first family use an input $z$, square it $d$ times and require
the final wire to equal $1+1$. The defining polynomial
\[
                         Z^{2^d}-2
\]
is irreducible over $\QQ$ by Eisenstein's criterion at $2$. Let $\theta$
be a root. The assignments are defined over $\QQ(\theta)$ and the
construction of the maps uses only that field. Conversely the first
map $A$ supplies a column of $A^{-1}$ from which one reads $z$ as a
ratio of entries with nonzero denominator. The field generated by
$A$ therefore contains $\QQ(z)$ of degree $2^d$. This statement still
applies when the entries of $A$ are themselves transcendental.

For the second family start at $1+1$ and perform $d$ squarings, retaining
the final value as a wire. All values are fixed rational integers, and
the final one is
\[
                             N=2^{2^d}.
\]
Use one variable per wire in the polynomial system and include the
equations defining these values. This makes the final wire an explicit
input reference in the construction, even though it is uniquely
determined. Any full restriction thus recovers $N$ as
$(A^{-1})_{ij}/(A^{-1})_{0j}$ for some column $j$.

Clear denominators row by row in $A$ by multiplying row $i$ by the
product of its $n$ denominators. With $D$ the diagonal clearing matrix,
$B=DA$ has integer entries of absolute value at most $2^{nL}$.
Indeed an entry of the new row uses one numerator and the other $n-1$
denominators. We have $A^{-1}=B^{-1}D$, so ratios within a column
are unchanged. Each such ratio with nonzero denominator is a ratio
of integral cofactors of $B$. By determinant expansion these have
absolute value at most
\[
                       (n-1)!\,2^{n(n-1)L}.
\]
A nonzero denominator has absolute value at least one. Applying this to
$N$ and taking logarithms gives \eqref{ex:height}, even with $n-1$
in two of the factors. The bound on $n$ follows from
\eqref{ex:size1} in both constructions. Symmetry in the first two modes
proves the statements for the other map.
\end{proof}

The first conclusion is a statement about a field generated by a
collection of entries. It does not require that any one entry have
that degree. The second conclusion really does locate a long individual
entry. Even there one must specify the representation. The integer $N$
has an arithmetic circuit of size $O(d)$. Indeed, given any circuit
computing a satisfying assignment, the explicit normalized maps are
obtained by adjoining the gate evaluations, negations, products for
$xx^{\mathsf t}$ and the coefficient extraction in
Lemma~\ref{ex:sparse}. These operations add polynomial circuit size.
Consequently the height lower bound for displayed rationals cannot be
read as a lower bound for circuit certificates.

\begin{corollary}[After grouping]\label{ex:heightpower}
In the first family, a full restriction of a positive grouped power in
characteristic zero still requires a field containing a degree-$2^d$
number field. For a fixed $k\ge 1$, every explicit rational first map
for a full restriction of the $k$th grouped power in the second family
has an entry of length exponential in $d$, for all sufficiently large
$d$ depending on $k$.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{ex:direct} to the first factor. The extraction again
uses a ratio within a column of the inverse map, now of size $n^k$.
For $k=1$ use Lemma~\ref{ex:chart} directly. In the rational case the
bound becomes
\[
                  2^d\le n^{2k}L+\log_2((n^k)!).
\]
For fixed $k$, $n^{2k}$ and $\log_2((n^k)!)$ are polynomially bounded
in $d$, proving the assertion.
\end{proof}

\section{Thresholds over finite extensions}

High witness degree also occurs in positive characteristic. We can
specify exactly which extensions of a fixed finite field support the
full restriction and how this changes under grouped products. The
construction uses the elementary arithmetic of roots of unity.

\begin{lemma}\label{ex:valuation}
Fix a prime power $q$ and an odd prime $\ell$ not dividing $q$. Put
$r=\operatorname{ord}_{\ell}(q)$, the multiplicative order of $q$
modulo $\ell$, and $c=v_{\ell}(q^r-1)$, where $v_{\ell}$ counts
factors of $\ell$. For $d\ge 1$ and $s\ge1$,
\[
                 \ell^d\mid q^s-1
            \quad\Longleftrightarrow\quad
                 r\ell^{\max\{0,d-c\}}\mid s .
\]
\end{lemma}

\begin{proof}
If $\ell\mid q^s-1$, then $r\mid s$ by the order definition.
For $s=ru$ write $q^r=1+\ell^c a$ with $\ell\nmid a$. Raising
$1+\ell^c a$ to a positive exponent prime to $\ell$ preserves the
valuation $c$ of its difference from one. The first binomial term
has valuation $c$ and all later terms have valuation at least $2c$.
Raising it to the exponent $\ell$ increases that valuation by one.
The first term has valuation $c+1$, the intermediate terms have
valuation at least $2c+1$, and the last term has valuation $\ell c$
which is at least $c+2$ since $\ell$ is odd. Applying these two
observations to the prime-to-$\ell$ part of $u$ and then to each of
its factors $\ell$ gives $v_{\ell}(q^s-1)=c+v_{\ell}(u)$. This proves
the equivalence.
\end{proof}

\begin{theorem}[Extension degrees]\label{ex:extensions}
For each fixed $q,\ell$ as in Lemma~\ref{ex:valuation} and every
$d\ge1$, there is a binary tensor $T_d$ satisfying all promises in
Theorem~\ref{ex:main} with $n_d=O(d)$, for which
\begin{equation}\label{ex:Fq}
       \Qsub_{\FF_{q^s}}(T_d^{\boxtimes k})=n_d^k
       \quad\Longleftrightarrow\quad
       r\ell^{\max\{0,d-c\}}\mid s
       \qquad (s,k\ge1).
\end{equation}
In particular the smallest degree of a supporting extension of
$\FF_q$ can be exponential in $d$, independently of the power $k$.
\end{theorem}

\begin{proof}
Request an element of multiplicative order exactly $\ell^d$ by the
system
\[
              z^{\ell^d}=1,\qquad
              (z^{\ell^{d-1}}-1)y=1 .
\]
Compute the consecutive $\ell$th powers with a fixed number of
multiplications per step. The circuit size is linear in $d$ since
$\ell$ is fixed. The first equation places the order among the divisors
of $\ell^d$. The second excludes every proper divisor.

For completeness the multiplicative group of $\FF_{q^s}$ is cyclic.
Let $N=q^s-1$ and let $e$ be the least common multiple of the orders
of its elements. Each order divides $N$, and all $N$ elements are
roots of $Z^e-1$. The degree bound gives $N\le e$, hence $e=N$.
For each prime dividing $e$, choose an element attaining the largest
power of that prime in the order and take a suitable power of the
element to retain just that prime-power order. Multiplying the resulting
elements of coprime orders in this abelian group gives an element of
order $e$. There is therefore an element of order $\ell^d$ exactly
when $\ell^d\mid N$. Now use Lemma~\ref{ex:valuation}, apply the
uniform reduction and use Corollary~\ref{ex:allpowers}.
\end{proof}

\begin{example}
Take $q=2$ and $\ell=3$. Then $r=2$ and $c=1$. For $d=3$ the
system is $z^{27}=1$, $(z^9-1)y=1$. The necessary and sufficient
condition is $18\mid s$. Extension degrees $6$ and $9$ both fail
even though the field cardinalities are large enough to contain
$27$ different elements. Degree $18$ succeeds at once in every
grouped power. For $q=3$ and $\ell=5$ one has $r=4$ and $c=1$
since $3^4-1=80$. The first supporting degree for $d=3$ is $100$.
\end{example}

More generally, for any three-tensor in the balanced format over
$\FF_q$ let
\[
              \mathcal D_q(T)=
                  \{s\ge1:\Qsub_{\FF_{q^s}}(T)=n\}.
\]
This set is closed under passage to multiples because the field maps
extend along $\FF_{q^s}\subseteq\FF_{q^{us}}$. The product criterion
shows
\[
    \mathcal D_q(T\boxtimes S)=
       \mathcal D_q(T)\cap\mathcal D_q(S),\qquad
    \mathcal D_q(T^{\boxtimes k})=\mathcal D_q(T).
\]
Thus when the two sets each consist of multiples of a single integer,
the first supporting degree of the product is the least common multiple.
An arithmetic disjunction of two input systems, followed by the
construction, instead realizes the union of the two sets. Here one
needs only the field-point property of \eqref{ex:selector}.

\begin{proposition}\label{ex:unions}
For fixed $q$, every finite union of sets of positive multiples of
prescribed positive integers occurs as $\mathcal D_q(T)$ for a binary
tensor in the promised class. The construction from the integers in
unary takes polynomial time. The empty union occurs as well.
\end{proposition}

\begin{proof}
For a positive integer $h$, request a root of $Z^{q^h}-Z$ which is
not a root of $Z^{q^{h/p}}-Z$ for any prime divisor $p$ of $h$.
Write each exclusion by an inverse. In an algebraic closure of
$\FF_q$, the first polynomial has $q^h$ distinct roots since its
derivative is $-1$. They form the field $\FF_{q^h}$ by the Frobenius
identities. For any root, its orbit under $z\mapsto z^q$ has length
dividing $h$. The exclusions state that this length is exactly $h$,
since each proper divisor divides some $h/p$. Such an element exists,
for example a generator of $\FF_{q^h}^{\times}$, whose order is too
large for any proper subfield of the indicated sizes. A point of exact
orbit length $h$ belongs to $\FF_{q^s}$ exactly if $h\mid s$.

Repeated $q$th powering takes $O(h)$ gates and supplies all the tested
powers. Trial division finds the prime divisors in time polynomial in
$h$. Combine the systems by disjunction and apply
Theorem~\ref{ex:main}. The equation $1=0$ treats the empty union.
\end{proof}

For instance the union of multiples of two and multiples of three is
realizable. A least positive supporting degree therefore need not divide
every supporting degree, unlike the case of \eqref{ex:Fq}. The example
illustrates why a single extension degree can be a poor summary of
the arithmetic data retained by a restriction problem.

\section{Approximation with bounded maps}

Suppose an attempted restriction over $\RR$ or $\CC$ has a small
residual. The degeneration in \eqref{ex:sel} shows that a small residual
alone says nothing about feasibility. The sizes of the maps provide
additional information. We derive an explicit estimate in the maximum
entry norm $|\,\cdot\,|_{\max}$. For a wire assignment, its \emph{gate
error} is the maximum absolute residual in the addition and
multiplication equations of \eqref{ex:gates}, using the literal one
exactly. The output of one gate used by several others is always
represented by one wire value. This convention distinguishes the
error from allowing a fresh value for each occurrence.

\begin{lemma}[From maps to an approximate square]\label{ex:approx}
Let the three maps $A,B,C$ of the prescribed full sizes have entries
of absolute value at most $M\ge1$. Write
\[
            \delta=\left|(A\otimes B\otimes C)T-\diagT n\right|_{\max},
            \qquad K=2 n^2 m M^2,\qquad H=nMK.
\]
If $n^2H^2\delta\le 1/4$, there are a vector $x$ and a matrix $D\in W_F$
over the same field with
\begin{equation}\label{ex:xxerr}
     x_0=1,\quad |x|_{\max}\le H,\quad
     |xx^{\mathsf t}-D|_{\max}\le 6 n^2 H^4\delta.
\end{equation}
Here $F=\RR$ or $\CC$, and transpose is used even in the complex case.
\end{lemma}

\begin{proof}
Put $L_i=\sum_s C_{is}T_s$, so $AL_iB^{\mathsf t}=E_{ii}+R_i$ with
$|R_i|_{\max}\le\delta$. Summing gives
\[
       A L B^{\mathsf t}=I+R,\qquad
       L=\sum_i L_i,\qquad R=\sum_i R_i .
\]
The maximum absolute row sum of $R$ is at most $n^2\delta\le1/4$.
The inverse of $I+R$ has maximum absolute row sum at most two by
the geometric series, and the same is true for the transpose.
Both $A$ and $B$ are therefore invertible. Write $P=A^{-1}$ and
$Q=B^{-1}$. Since $|L|_{\max}\le nmM$, the formula
$P=LB^{\mathsf t}(I+R)^{-1}$ and the bound on column sums of the
inverse yield $|P|_{\max}\le K$. Transposing the summed equation
gives $|Q|_{\max}\le K$ as well.

From $PA=I$ some $|P_{0i}|\ge 1/(nM)$. For that same $i$, $BQ=I$
supplies $|Q_{ji}|\ge1/(nM)$ for some $j$. Choose $j$ maximizing
this absolute value in column $i$. Set
\[
       x=\frac{Pe_i}{P_{0i}},\qquad
       y=\frac{Qe_i}{Q_{ji}},\qquad
       L'=\frac{L_i}{P_{0i}Q_{ji}} .
\]
These choices give $x_0=y_j=1$, $|x|_{\max}\le H$ and
$|y|_{\max}=1$. Multiplying the slice equation by the inverse maps
and dividing by both pivots gives
\[
         |L'-xy^{\mathsf t}|_{\max}
                  \le n^2 K^2(nM)^2\delta=n^2 H^2\delta=:e .
\]
The matrix $L'$ is symmetric. Comparing entries $(0,k)$ and $(k,0)$
gives $|y_k-y_0x_k|\le 2e$. In particular
$|y_0|H\ge1-2e\ge1/2$. Take $D=L'/y_0$ to obtain
\[
        |D-xx^{\mathsf t}|_{\max}\le 2H(e+2He)
                              \le 6H^2 e ,
\]
as claimed.
\end{proof}

\begin{proposition}[Reading an approximate assignment]\label{ex:approxgates}
With the notation of Lemma~\ref{ex:approx}, let
$\eta=6n^2 H^4\delta$. If $\eta\le1/4$, there is a wire assignment
of absolute values at most $H$ and gate error at most
\begin{equation}\label{ex:gatecost}
                      3\bigl(1+2H(8b+2)\bigr)\eta ,
\end{equation}
where $b$ is the number of links. Conversely, any wire assignment of
gate error $\epsilon$ gives three maps with output residual at most
$\epsilon$ and identical first two maps.
\end{proposition}

\begin{proof}
The hypothesis implies the one in Lemma~\ref{ex:approx}. In the
vector $x$ of that lemma, two coordinates tied to the same first-row
parameter differ by at most $2\eta$. The fixed literal coordinates and
$c$ differ from one by at most $2\eta$, by comparison with $D_{00}$.
In particular $|x_c|\ge1/2$. The entries of each link give
\[
            |x_c(x_h-x_{h'})|\le 2\eta,\qquad
            |x_h-x_{h'}|\le4\eta.
\]
Use the reference value for the first copy of each wire and the value
one for the fixed copy of the literal. Two successive copy references
differ by at most $2\eta+4\eta+2\eta$, including an initial comparison
with the literal. Every gate coordinate is therefore within
$(8b+2)\eta$ of its assigned wire value. A product of two coordinates
changes by at most $2H(8b+2)\eta$ on making this replacement, by
changing one factor at a time. Each designated product was already
within $\eta$ of the corresponding entry of $D$. The gate relations
on $D$ are exact and involve at most three entries, giving
\eqref{ex:gatecost}.

For the converse assign coordinates consistently with the wire values
as in Proposition~\ref{ex:eval}, regardless of the gate errors. In
$xx^{\mathsf t}$ change just the output pair and its transpose in each
gate block to make the gate rule exact. These corrections have absolute
value at most $\epsilon$ and disjoint supports. The corrected matrix
belongs to $W_F$, and the correction $E$ has zero row and column at
index zero. Choose the corrected matrix as the first slice combination,
the positive projectors as the others and use
$A=B=I-(x-e_0)e_0^{\mathsf t}$. Since $AEA^{\mathsf t}=E$, the
correction is transferred unchanged to the first output slice. All
other output slices are exact.
\end{proof}

\paragraph{A necessary divergence rate.}
Use as input the inconsistent gate $1+1=1$ together with the usual
appended gate. Its gate error is always at least one. Write
$H_0=2n^3m$ so that $H=H_0 M^3$. The preceding result gives, for all
maps with maximum entries bounded by $M\ge1$,
\[
                 \delta\ge
    \frac{M^{-15}}{24 n^2 H_0^4\bigl(1+2H_0(8b+2)\bigr)} .
\]
Indeed if $\eta>1/4$ this follows just from the definition of $\eta$.
Otherwise insert the lower bound one in \eqref{ex:gatecost} and use
$1+2H(8b+2)\le M^3(1+2H_0(8b+2))$. On the other hand, for
$0<t\le1$ the explicit maps in Proposition~\ref{ex:asym} have residual
$t$ and maximum entries at most $t^{-2}$. Multiplying the first
two maps by $t^{-2/3}$ and the third by $t^{4/3}$ leaves the image
unchanged and bounds all entries by $t^{-2/3}$. We make no claim that
either exponent is sharp.

\paragraph{A different source of small errors.}
Take the unsatisfiable system $uv=1$, $u+1=1$. With $u=t$, $v=1/t$
the gate error is $t$ for $0<t\le1$. In this case arbitrarily small
errors occur already in the arithmetic equations. The converse part
of Proposition~\ref{ex:approxgates} translates these to restrictions
with small residuals in the fixed completion, even before any use of
the degeneration. This explains why an error bound for the gates does
not by itself force an exact point. A uniform bound on the maps and a
sequence of residuals tending to zero would force one by compactness in
the real or complex finite-dimensional space of maps. The calculations
above make explicit how the loss of that bound can enter the recovery
of a point.

\chapter[Full degeneration and rank one]{A rank-one obstruction to full degeneration}
\label{bo:chapter}

The exact construction leaves many rank-one matrices in its slice space even on a negative input. We now change the geometry of the negative inputs. All rank-one matrices will disappear. To see why this matters, we have to control changes of basis that can become arbitrarily singular while the output stays bounded.

\section{What a limiting diagonal detects}

Fix a tensor $T$ of format $n\times n\times M$ over $k$, with symmetry in its first two factors. A rank-one symmetric matrix is $cxx^{\mathsf T}$ with $c\ne0$ and $x\ne0$. For membership in a linear space $W$ we can remove $c$ without extracting any square roots. Set
\[
 \mathcal V(W)=\{[x]\in\mathbb P^{n-1}:xx^{\mathsf T}\in W\}.
\]
Its equations commute with field extension. Its points may change.

An exact full restriction requires enough points to span the whole projective space. We show that a limiting full restriction still forces a point. The third slices may undergo completely independent linear combinations and the two outside maps need have no relation to one another.

Let $W\subseteq\operatorname{Sym}_n(k)$ be the span of the matrix slices of $T$ obtained by contraction on the third leg. Write $E_i=e_i e_i^{\mathsf{T}}$. Exact subrank $n$ holds if $W$ contains the outer squares of a basis of $k^n$. Indeed select those slices by the third map, then use the inverse basis matrix on both remaining modes. Conversely, if $A M_i B^{\mathsf{T}}=E_i$ with $M_i\in W$, then $A,B$ are invertible by summing over $i$. Each $M_i$ is rank one. Symmetry makes it a nonzero scalar times the square of its first factor, and those factors form a basis.

\begin{theorem}[Detection of one direction]\label{bo:obstruction} Over an algebraically closed field, $\Bsub(T)=n$ implies that $W$ contains a nonzero rank-one matrix. The same implication holds over an infinite field for degeneration by Laurent series with coefficients in that field, with the rank-one matrix defined over the field itself.

\end{theorem}
\begin{proof} First obtain a valuation ring $R$ with fraction field $F$, maximal ideal $\mathfrak m$ and residue field $L$ containing $k$, together with matrices
\[
S_i=A M_i B^{\mathsf{T}}\equiv E_i\pmod{\mathfrak m},
\qquad S_i\in R^{n\times n},\quad M_i\in W_F .
\]

In the algebraically closed case use independent indeterminates for $A,B$ and the coefficients of the $M_i$ in a basis of $W$. The closure of the resulting image is irreducible and its coordinate ring embeds in the rational function field of the indeterminates. Its local ring at the target therefore embeds in an algebraic closure $F$ of that function field. By \cite[Lemma 10.50.2]{bo:stacks}, take a valuation ring of $F$ dominating this local ring. The displayed congruences hold by domination. In the Laurent case take $R=k[[t]]$, $F=k((t))$, $L=k$ using the approximating matrices themselves.

\par\medskip\noindent\emph{A pencil with separate eigenvalues.}
Write $S=\sum_i S_i$ and $M=\sum_i M_i$. As $S$ reduces to the identity, $S$ is invertible over $R$ and $A,B,M$ are invertible over $F$. Set
\[
N_i=S_i S^{-1}=A M_i M^{-1} A^{-1},\qquad N=\sum_i d_i N_i
\]
with distinct $d_i\in k$. The reduction of $N$ is diagonal with entries $d_i$. Its eigenvalues $\lambda_i$ lie in $R$ and can be numbered to reduce to $d_i$. In the algebraically closed fraction field this follows by integrality of the roots and reduction of the factored characteristic polynomial. In the Laurent case each simple root lifts by successively correcting one coefficient, since its derivative is a unit. An eigenbasis matrix $U$ congruent to the identity is obtained by applying the projectors
\[
\prod_{j\ne i}\frac{N-\lambda_j I}{\lambda_i-\lambda_j}
\]
to $e_i$ for each column $i$. The denominators are units.

\par\medskip\noindent\emph{The two bounds from symmetry.}
Put $X=A^{-1}U$ and $H=X^{-1}M X^{-{\mathsf{T}}}$, using inverse transpose. Both $H$ and $\operatorname{diag}(\lambda_i)H=X^{-1}(\sum_i d_i M_i)X^{-{\mathsf{T}}}$ are symmetric. Distinctness forces $H=\operatorname{diag}(c_1,\ldots,c_n)$ with all $c_j\ne0$. The matrices
\[
K_i=X^{-1}M_i X^{-{\mathsf{T}}}=(U^{-1}N_iU)H
\]
are symmetric. An off-diagonal entry $(K_i)_{j\ell}$ lies in both $c_\ell\mathfrak m$ and $c_j\mathfrak m$, while $(K_i)_{jj}/c_j\equiv [i=j]$ modulo $\mathfrak m$. Here symmetry controls the error from both sides, even if the basis becomes singular upon reduction.

Write column $j$ of $X$ as $s_j x_j$ with $x_j$ integral and containing a unit, by removing a coordinate of least valuation. Choose $i$ minimizing $v(c_i s_i^2)$ and set $\delta=c_i s_i^2$. For $j\ne\ell$ the square of $s_j s_\ell(K_i)_{j\ell}/\delta$ belongs to
\[
\frac{(c_j s_j^2)(c_\ell s_\ell^2)}{\delta^2}\mathfrak m^2
\ \subseteq\ \mathfrak m .
\]

Thus the entry itself has strictly positive valuation. The diagonal coefficients $s_j^2(K_i)_{jj}/\delta$ are integral and reduce to $[i=j]$. It follows that $M_i/\delta=X K_i X^{\mathsf{T}}/\delta$ is integral and reduces to $\bar x_i\bar x_i^{\mathsf{T}}\ne0$. This reduction lies in $W_L$ because the defining linear equations over $k$ persist. If $L=k$ this suffices. If $k$ is algebraically closed, the equations for an outer square in $W$ with one nonzero vector coordinate normalized to one have an $L$-point, hence a $k$-point by the Nullstellensatz. 
\end{proof}

\section{The field and the choice of pencil}

A few details of this argument are worth isolating. The valuation in the geometric proof may have values in an arbitrary ordered abelian group. Only finite minima, addition and strict inequalities occur. Domination means that the maximal ideal of the valuation ring contracts to the maximal ideal of the local ring. Thus all entries of the output are integral and all differences from their prescribed values reduce to zero. The variables used to parametrize the input maps need have neither property. No choice of a rational curve through the limit is required.

In the Laurent case the lifting step is particularly concrete. For a characteristic polynomial $p$ and a root $z_h$ modulo $t^h$, one has
\[
 p(z_h+bt^h)\equiv p(z_h)+bt^hp'(z_h)\pmod{t^{h+1}}.
\]
The derivative is a unit, giving one value of $b$ in the residue field. Iteration for $h=1,2,\ldots$ gives the required power series. The projector formula works because the characteristic equation kills its product with $N-\lambda_i I$, and its reduction is $E_i$.

\begin{corollary}[Small residue fields]\label{bo:small}
The Laurent assertion of Theorem~\ref{bo:obstruction} holds over every field.
\end{corollary}
\begin{proof}
For a finite field $k$ extend the coefficient field to $k(z)$, with $z$ independent of the degeneration parameter. The same matrices now give a degeneration over $k(z)((t))$. The theorem produces a vector $x(z)$ over $k(z)$ whose outer square belongs to $W_{k(z)}$. Clear denominators and remove the largest common power of $z$ from the coordinates. Evaluation at zero gives a nonzero vector over $k$ satisfying all the homogeneous equations. This argument does not require a nonempty open subset of the affine line to contain a $k$-point.
\end{proof}

\begin{example}[A pencil that fails the test of simple roots]
In dimension two the span of $E_1$ and $J=e_1e_2^{\mathsf T}+e_2e_1^{\mathsf T}$ has only one projective square direction. The associated tensor with these two slices is concise. Yet $\det(aE_1+bJ)=-b^2$. Under any two outside maps and any choice of two new slices, the determinant polynomial in the two slice coefficients remains a scalar times a square of a linear form. Such binary quadratics have discriminant zero, a closed condition including in characteristic two. The target polynomial $ab$ has discriminant one. Thus a point of $\mathcal V(W)$, even with conciseness, is only a necessary condition.
\end{example}

\section{Products and descent to a factor}

\begin{proposition}\label{bo:product}
Let $W$ and $V$ be symmetric slice spaces with first dimensions $n$ and $a$. For the grouped tensor product the set of square directions is exactly
\[
 \mathcal V(W\otimes V)=
 \{[x\otimes y]:[x]\in\mathcal V(W),\ [y]\in\mathcal V(V)\}
\]
on points over every field. Consequently emptiness in either factor obstructs full border subrank $na$ over the algebraic closure when tested there, and obstructs full Laurent degeneration when tested over the coefficient field.
\end{proposition}
\begin{proof}
Reshape a vector $z$ into an $n$ by $a$ matrix. Invariance of each slice under transposition in the $n$ indices alone implies
\[
 z_{ip}z_{jq}=z_{jp}z_{iq}
\]
for every $i,j,p,q$ when $zz^{\mathsf T}\in W\otimes V$. These are all the two-rowed minors. If $z$ is nonzero, pivoting on one nonzero entry writes $z=x\otimes y$ over the field in question. Contracting the second matrix factor at a nonzero diagonal entry of $yy^{\mathsf T}$ gives a nonzero multiple of $xx^{\mathsf T}$ in $W$. Interchanging factors supplies the other condition. Conversely the two squares multiply to the desired slice. Apply Theorem~\ref{bo:obstruction} and Corollary~\ref{bo:small}.
\end{proof}

The same argument identifies the equations locally. On the projective chart $z_{ip}=1$ the minors eliminate all entries outside row $i$ and column $p$ by $z_{jq}=z_{jp}z_{iq}$. The two pivot coordinates in the factors equal one. Contracting at those coordinates now gives the defining equations of both square loci over any commutative algebra over the field. Conversely, membership of both outer squares in their respective spaces gives membership of their product. The chart identifications agree on overlaps by the usual projective coordinate changes. Hence the assertion also gives the product scheme in its Segre embedding.

One can also descend along an arbitrary number of symmetric auxiliary factors. This will keep the obstruction alive under every fixed grouped power in the next construction. It says nothing by itself about the exponential rate at which almost full subranks can grow.

\chapter[Colorings and full border subrank]{Three colors and the full diagonal}
\label{bo:graph}

\begin{theorem}\label{bo:hard}
From a nonempty simple graph $G$ on $m$ vertices and $e$ edges one can construct in deterministic polynomial time a binary tensor $T_G$ of format
\[
 n\times n\times M,\qquad n=6m+2,\qquad M=18m^2+m+2-6e,
\]
symmetric in the first two factors and concise over every field.
If $G$ admits a proper three-coloring, there is an exact restriction to $\diagT n$ over the integers. Otherwise the geometric border subrank is strictly smaller than $n$ in every characteristic. For every positive integer $h$ the same alternatives hold for $T_G^{\boxtimes h}$ at threshold $n^h$.
\end{theorem}

The selector idea comes from the construction of Ganz \cite[Chapter 3]{bo:ganz}. There a rank decomposition or its limit was sought for a given tensor. Here the given tensor is the source of a restriction. We can tolerate extra free matrix entries because it suffices to span the vector space by square directions. To rule out a limiting restriction we will exclude every square direction on negative inputs.

\section{Equations on two copies}

Let $G$ be a nonempty simple graph on $m$ vertices. Take $n=6m+2$ coordinates
\[
a,\ b,\ u_{ic},\ v_{ic}\qquad (1\le i\le m,\ 1\le c\le3)
\]
and abbreviate $t=a+b$. For a quadratic monomial $xy$ let $[xy]$ mean the single entry of a symmetric matrix indexed by $x,y$, extended linearly to quadratics. In particular $[xy]$ is never doubled, including in characteristic two. Define $W$ by requiring the following quadratics to give zero under this operation.

\begin{itemize}
\item $ab$, and $y^2-ty$ for each ordinary coordinate $y$ in either copy.
\item $u_{ic}u_{id}$ and $v_{ic}v_{id}$ for different colors $c,d$ at the same vertex.
\item $u_{ic}u_{jc}$ and $v_{ic}v_{jc}$ for each edge $ij$ and color $c$.
\item $a\sum_c u_{ic}-a^2$ and $b\sum_c v_{ic}-b^2$ for each $i$.

\end{itemize}
\subsection{The two implications}
For a nonzero square $xx^{\mathsf{T}}$ in $W$ these are actual quadratic equations in the coordinates of $x$. If both selectors vanish all ordinary coordinates square to zero. Thus precisely one selector is nonzero and we can scale it to one. Every ordinary coordinate is zero or one. In the selected copy each vertex uses at most one color by the same-vertex products and at least one by the sum equation. Adjacent vertices use different colors. Hence a negative instance has no nonzero symmetric rank-one matrix in $W$ over any extension field. Every symmetric rank-one matrix is a scalar times an outer square, so Theorem~\ref{bo:obstruction} applies.

Conversely fix a coloring. Use $a=1,b=0$ with $u$ the coloring indicators. In the inactive copy take either all zeros or any single coordinate equal to one with the rest zero. Every resulting vector gives a square in $W$. Subtracting the baseline vector from the other vectors gives every $v$ coordinate direction in the span of the vectors. Exchanging the copies gives all $u$ directions. The two baselines then give the selector directions as well. These $n$ vectors therefore form a basis, proving exact success over every field.

\section{Producing a binary basis} Take as one parameter block $[a^2]$ and all $[a u_{ic}]$. Their only requirements within the block are equal sums $[a^2]$ at the vertices. A basis is the vector with common sum one and color one chosen at each vertex, together with each single change from color one to color two or three. Subtraction of the baseline gives a basis of the zero-sum subspace over any field. The block $[b^2],[b v_{ic}]$ is identical in form. All $[a v_{ic}]$ and $[b u_{ic}]$ are free, as are all permitted off-diagonal ordinary pairs. Use one coordinate vector for each. Fill the ordinary diagonals by $[y^2]=[ay]+[by]$. No basis vector uses both summands for any $y$, so every resulting slice is binary. The remaining entries are prescribed zeros.

This is a basis in every characteristic. The third flattening has full rank. The common left kernel of the slices is zero because individual cross-copy pairs force all ordinary coordinates of a kernel vector to vanish. Then the individual $[a v_{ic}]$ and $[b u_{ic}]$ directions force the two remaining coordinates to vanish. Symmetry handles the second flattening. There are at most $n(n+1)/2$ slices, all explicitly specified in polynomial time.

\subsection{Dimension and integrality}

There are two equal-sum blocks of dimension $2m+1$ and $6m$ free selector-to-ordinary pairs. Of the $\binom{6m}{2}$ ordinary pairs, $6m$ are excluded at single vertices and $6e$ along edges. Their sum gives
\[
 2(2m+1)+6m+\binom{6m}{2}-6m-6e=18m^2+m+2-6e.
\]
Since $e\le m(m-1)/2$, this exceeds $n$. The binary basis above is also an integral basis of the lattice cut out by the equations in the symmetric integer matrices. To see this, in one equal-sum block take as coordinates the common sum and the entries for colors two and three. In these coordinates the baseline and its single changes give a triangular matrix up to ordering, with all diagonal entries one. The remaining free pairs have unit coordinates, and the diagonals are uniquely determined without division.

The spanning argument for a coloring uses column subtractions and a permutation to give the identity from the $n$ selected vectors. Their matrix is therefore unimodular. Each square is an integral linear combination of our slices. Select those combinations with the third map and apply the inverse unimodular matrix on the first two factors. All three maps are integral and the construction only uses the coloring and the labels of the graph. No field-dependent search for a basis is needed.

\begin{proof}[Completion of Theorem~\ref{bo:hard}]
Take products of the integral maps for the positive case. In the negative case Proposition~\ref{bo:product} leaves the product square locus empty after extension to any algebraic closure. Theorem~\ref{bo:obstruction} excludes the full diagonal. Writing all $n^2M$ entries costs polynomial time, as does writing a power for each fixed $h$.
\end{proof}

By graph three-colorability \cite{bo:gjs}, testing full border subrank is NP-hard under deterministic many-one reductions. In fact any test accepting all exact positive instances and rejecting all geometric negative instances would decide the graph problem. The promise avoids deciding what to do on an input for which there is a limiting diagonal but no exact one.

\section{All solutions and their multiplicities}

Let $C(G)$ be the number of proper colorings by three named colors. Define $P(G)$ by allowing a vertex to be uncolored, with the proper coloring requirement only on edges with two colored endpoints. Thus
\[
 P(G)=\sum_{S\subseteq V(G)} C(G[S]),
\]
where the empty graph has one coloring. The one-coordinate changes in the proof use only a small subset of these partial colorings.

\begin{proposition}\label{bo:count}
Over the integers the projective scheme of square directions is a disjoint union of $2C(G)P(G)$ copies of $\operatorname{Spec}\ZZ$. In particular every geometric point is reduced, including in characteristics two and three. For a product of $h$ copies the corresponding count is $(2C(G)P(G))^h$ over every field.
\end{proposition}
\begin{proof}
The open sets $a\ne0$ and $b\ne0$ are disjoint because $ab=0$. They cover since all homogeneous coordinates vanish at any field-valued representative with both selectors zero. In the first chart $a=1$, $b=0$, every ordinary coordinate satisfies $y^2=y$. The ring $\ZZ[y]/(y^2-y)$ is $\ZZ\times\ZZ$ by evaluation at zero and one. Iteration splits the chart into factors indexed by Boolean assignments before the other constraints are imposed.

Any violation of a forbidden product gives one in that factor, which kills it. On surviving factors each active sum is zero or one. Failure to equal one gives a unit as well, even after base change. Every factor left has one full coloring and one partial coloring. Exchanging the copies doubles the count. Proposition~\ref{bo:product} and its chart calculation prove the power assertion.
\end{proof}

\begin{example}
On one isolated vertex we have $n=8$, $M=21$, $C=3$ and $P=4$. The $24$ square directions contain a basis of eight vectors. For a triangle we get $n=20$, $M=149$, $C=6$ and $P=1+9+18+6=34$. There are $408$ directions. In contrast the complete graph on four vertices gives $n=26$ and $M=258$. Its square locus is empty. The negative conclusion here uses more than a count of the number of independent slices.
\end{example}

\section{Why two copies are useful}

Using just one selector and one active coloring imposes linear relations on the coordinates of all normalized solutions. For instance the sum at each vertex equals the selector. A square locus satisfying these relations cannot supply the required basis. The inactive copy allows empty vertices, so each ordinary direction is the difference of two solutions in a single chart. The two charts then recover the two missing selector directions. This also explains why the proof first takes differences of vectors. A difference of their outer squares need not be the square of the difference.

The finite scheme description makes a second distinction precise. Even when there are enough square directions, the squares themselves need not span the full space of slices. For instance a triangle has all three colors exactly once on the active copy. Thus on every square the sum of the entries $[a u_{i1}]$ over its vertices equals $[a^2]$. This linear equation fails on the slice with all first colors chosen in the $a$ block. No such spanning assertion enters the third map, which only needs access to the selected squares.

\chapter[Distance to a full diagonal]{How close can the output come to a full diagonal?}
\label{bo:metric}

The valuation argument excludes all degenerations at once. For real and complex coefficients it is also possible to give a lower bound on the distance to the target, in terms of the original slice space. The distance is measured in the output coordinates, after all three maps have been chosen. Their operator norms are unrestricted.

\section{A quantitative extraction lemma}

Let $k=\RR$ or $\CC$ and use the Euclidean vector norm, the induced matrix norm $\|\cdot\|$ and the Frobenius norm $\|\cdot\|_{\mathrm F}$. Transpose always means ordinary transpose in the algebraic identities. In particular, $xx^{\mathsf T}$ over $\CC$ has Frobenius norm $\|x\|^2$ even if $x^{\mathsf T}x=0$. Define
\[
 \gamma(W)=\min_{\|x\|=1}\ \min_{Y\in W}\|xx^{\mathsf T}-Y\|_{\mathrm F}.
\]
The inside minimum is distance to a closed linear subspace and the outside minimum exists by compactness. Thus $0\le\gamma(W)\le1$, and it vanishes precisely when the space contains a nonzero rank-one matrix. Write
\[
 \eta(T)=\inf_{\substack{A,B\in k^{n\times n}\\M_1,\ldots,M_n\in W}}
              \max_{1\le i\le n}\|A M_i B^{\mathsf T}-E_i\|,
\]
where both $A$ and $B$ range over all $n$ by $n$ matrices. This is the infimum over all images by local maps, since the coefficients of the $M_i$ can be chosen independently.

\begin{theorem}\label{bo:quant}
For a symmetric slice space in the first two factors,
\[
 \eta(T)\ \ge\ \frac{\gamma(W)}{200 n^5}.
\]
In particular a real Euclidean degeneration to a full diagonal forces a real square in $W$, and a complex one forces a complex square.
\end{theorem}

We keep the constants loose in order to display separately the effects of the pencil, the change of basis, and the final rescaling.

\begin{lemma}\label{bo:near}
Suppose $S_i=A M_i B^{\mathsf T}$ satisfy $\|S_i-E_i\|\le\epsilon$ with $0\le\epsilon\le 1/(200n^5)$. Put
\[
 S=\sum_iS_i,\qquad N_i=S_iS^{-1},\qquad
 N=\sum_i iN_i,\qquad D=\diag(1,\ldots,n).
\]
Then $S$ is invertible. There exists $U$ over $k$ diagonalizing $N$ with distinct eigenvalues, such that
\[
 \|U-I\|\le 8n^3\epsilon,\qquad
 \|U^{-1}N_iU-E_i\|\le 50 n^3\epsilon .
\]
\end{lemma}
\begin{proof}
We have $\|S-I\|\le n\epsilon$, so $\|S^{-1}\|\le2$. It follows that
\[
 \|N_i-E_i\|\le 2(1+n)\epsilon,\qquad
 \|N-D\|=\Big\|\sum_i(iI-D)(S_i-E_i) S^{-1}\Big\|
 \le 2n^2\epsilon.
\]
Set $b=2n^2\epsilon$. For $\epsilon=0$ take $U=I$. Otherwise, every eigenvalue of $D+s(N-D)$, $0\le s\le1$, lies within $b$ of one of the integers $1,\ldots,n$. Indeed outside these disks the diagonal resolvent has norm less than $1/b$, so the geometric series in the perturbation converges. The disks are disjoint. By continuity of roots counted with multiplicities, each contains exactly one root throughout. For a real matrix the root in each disk is real by conjugation.

Choose a unit eigenvector $u$ for the root in disk $j$. In all coordinates except $j$ the equation $(D-\lambda I)u=-(N-D)u$ gives
\[
 \|u-u_je_j\|\le b/(1-b)\le 2b .
\]
In particular $|u_j|\ge1/2$. The column $u/u_j$ differs from $e_j$ by at most $4b$. Collect these columns in $U$. The Frobenius norm estimate gives $\|U-I\|\le4\sqrt n\, b\le8n^3\epsilon$. Hence $\|U\|\le2$ and $\|U^{-1}\|\le2$. Finally
\[
 U^{-1}N_iU-E_i
 =U^{-1}\big((N_i-E_i)U+E_i(U-I)-(U-I)E_i\big).
\]
The norm is at most $8(1+n)\epsilon+32n^3\epsilon\le50n^3\epsilon$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bo:quant}]
Take any image with maximum error $\epsilon$. If it exceeds the cutoff, use $\gamma(W)\le1$. Otherwise apply Lemma~\ref{bo:near}. As in the proof of Theorem~\ref{bo:obstruction}, write
\[
 X=A^{-1}U,\quad M=\sum_iM_i,\quad
 H=X^{-1}MX^{-\mathsf T}=\diag(c_1,\ldots,c_n).
\]
Invertibility of $S$ justifies all inverses and the separated eigenvalues imply diagonality. Put $K_i=X^{-1}M_iX^{-\mathsf T}$ and $R_i=U^{-1}N_iU-E_i$. Then $K_i=(E_i+R_i)H$ is symmetric. Write column $j$ of $X$ as $s_jx_j$ with $s_j>0$ and $\|x_j\|=1$. Choose $i$ maximizing $|c_i|s_i^2$ and put $\rho=c_i s_i^2$. In the expansion
\[
 \rho^{-1}M_i=\sum_{j,\ell}
 \frac{s_js_\ell(K_i)_{j\ell}}{\rho}\ x_jx_\ell^{\mathsf T},
\]
the diagonal coefficients differ from $[j=i]$ by at most $\|R_i\|$. For $j\ne\ell$ the square of the absolute value of the coefficient equals
\[
 \frac{|c_j|s_j^2}{|\rho|}\frac{|c_\ell|s_\ell^2}{|\rho|}
 |(R_i)_{j\ell}|\, |(R_i)_{\ell j}|\le \|R_i\|^2 .
\]
Each matrix $x_jx_\ell^{\mathsf T}$ has unit Frobenius norm. Summing $n^2$ errors gives
$\|\rho^{-1}M_i-x_ix_i^{\mathsf T}\|_{\mathrm F}\le50n^5\epsilon$.
Now take the infimum. In particular neither a lower bound on the smallest singular value of $A$ nor a bound on $\|B\|$ entered the estimate.
\end{proof}

\section{Rounding a near square to a coloring}

\begin{lemma}\label{bo:round}
For the space $W_G$ of Chapter~\ref{bo:graph}, if $\gamma(W_G)\le1/(4000n)$ then $G$ is three-colorable. This holds over both $\RR$ and $\CC$.
\end{lemma}
\begin{proof}
Choose a unit vector and a matrix attaining this distance. Divide the vector by a largest coordinate in absolute value, using the coordinate itself as divisor. Divide the matrix by its square. The resulting vector $x$ has maximum entry magnitude one. The difference between its outer square and the scaled matrix has each entry bounded by $1/4000$, since the original largest magnitude was at least $n^{-1/2}$.

Write the coordinates as in the graph construction. Every quadratic residual has magnitude at most $\tau=1/1000$ since each equation has at most four terms of coefficient magnitude one. At least one selector has magnitude at least $1/3$. Indeed, if both were smaller then some ordinary coordinate would have magnitude one and $|y(y-a-b)|\ge1-|a|-|b|>1/3$. Exchange the copies to make $|a|\ge1/3$. Then $|b|\le3\tau$ by the product equation and $|a+b|\ge1/3-3\tau$.

At each active vertex one ordinary coordinate has magnitude at least $1/10$. In fact
\[
 \left|\sum_c u_{ic}-a\right|\le3\tau,
 \qquad
 \max_c|u_{ic}|\ge (1/3-3\tau)/3>1/10.
\]
There is at most one such coordinate by the forbidden pairs, since $1/100>\tau$. Along an edge the two selected colors must differ for the same reason. These comparisons use only absolute values and the triangle inequality, so phases cannot defeat the rounding.
\end{proof}

\begin{corollary}[Distance promise]\label{bo:distance}
It is NP-hard on binary inputs to distinguish an exact integral restriction to the full diagonal from the condition that every complex image differs from the full diagonal by more than $1/(800000n^6)$ in tensor Frobenius norm. The same holds if only real images are allowed.
\end{corollary}
\begin{proof}
For a noncolorable graph, combine Lemma~\ref{bo:round} and Theorem~\ref{bo:quant}. The tensor Frobenius norm dominates the largest matrix operator norm of a slice. Use the integral maps of Theorem~\ref{bo:hard} for the other side.
\end{proof}

For a relative Frobenius error, divide the displayed threshold by $\sqrt n$, the norm of the target. For maximum entry error one may divide the threshold by $n$ instead, using the operator norm estimate on each slice. These statements refer to the distance between tensors of the same output format. They do not yield a constant relative gap in the integer subrank.

\section{Persistence after adjoining other factors}

The distance from the square locus has a useful compatibility with products. Here the auxiliary space need not be presented by a basis.
\begin{proposition}\label{bo:metricproduct}
Let $V$ be a symmetric matrix space of side $a$. Over $\RR$ or $\CC$ one has
\[
 \gamma(W\otimes V)\ge
 \max\{\gamma(W)/\sqrt a,\ \gamma(V)/\sqrt n\}.
\]
\end{proposition}
\begin{proof}
Write a unit vector $z$ as a tuple $z_1,\ldots,z_a$ of $n$-vectors. Each diagonal block of any $Y\in W\otimes V$ belongs to $W$. Dropping all off-diagonal blocks gives
\[
 \|zz^{\mathsf T}-Y\|_{\mathrm F}^2
 \ge\sum_{p=1}^a \gamma(W)^2\|z_p\|^4
 \ge \gamma(W)^2/a .
\]
The first inequality uses homogeneity, including the case $z_p=0$. Interchange factors and take the infimum.
\end{proof}

In particular for a negative graph and a symmetric auxiliary tensor of first dimension $a$ the minimum output error at size $na$ is greater than
\[
 \frac{1}{800000 n^6 a^{11/2}} .
\]
For the $h$th power one takes $a=n^{h-1}$. The estimate is inverse polynomial in the side of the output even though that side is exponential in $h$ for fixed $n>1$. To obtain hardness under a polynomial-time reduction from the graph, $h$ can be fixed in advance. Allowing an unbounded power written succinctly would change the input model.

\section{What the estimate can certify}

An explicit list of maps with a sufficiently small verified output residual leads to a coloring by the proof. Form the normalized pencil, isolate the eigenvalues in disjoint disks and choose the normalized eigenvectors. Compute the scaled column products $|c_i|s_i^2$ and keep a largest one. It suffices to keep one within a factor of two of the largest, at the cost of doubling the coefficient bound in Theorem~\ref{bo:quant}. With that choice the bound $100n^5\epsilon$ still meets the rounding threshold at the error in Corollary~\ref{bo:distance}. For the selector choose a largest one. A largest coordinate at each active vertex gives the color.

The argument proves an implication from a residual bound. It supplies no bit bound on arbitrary input maps in a limiting family, and numerical inversion of the original maps can still be poorly conditioned. The existence of a short integral witness for the positive graph family follows separately from the basis construction.

\chapter[Real limits and rational series]{Real limits and rational Laurent series}
\label{bo:fields}

A graph instance has the same answer in all characteristics. The next reduction is sensitive even to the difference between $\QQ$ and $\RR$. The idea is to let the inactive copy carry the values of the quadratic equations as additional coordinates. On the active copy those coordinates must vanish. A bound on the total squared norm eliminates spurious solutions with both selectors zero.

In this chapter the coefficient field $k$ is $\mathbb R$ or $\mathbb Q$. All constructed tensors have rational entries. For a Laurent degeneration take linear maps over $k((t))$ whose resulting tensor is integral over $k[[t]]$ and reduces to the target. Keeping rational coefficients throughout is essential for the statement over $\mathbb Q$.

\begin{theorem}\label{bo:local} The problem of deciding whether a family of rational homogeneous quadratics has a common nonzero $k$-point reduces in polynomial time to distinguishing exact subrank $n$ from failure of Laurent degeneration to $\diagT{n}$. Over $\mathbb R$ the negative case also excludes Euclidean degeneration. We obtain two consequences.

\begin{itemize}
\item Real Euclidean border subrank and real Laurent border subrank are each hard for the existential theory of the reals. For the promise of exact success versus failure even in the respective limit, an existential certificate for exact success suffices.
\item Rational Laurent border subrank is at least as hard as Hilbert's tenth problem over $\mathbb Q$ under computable reductions.

\end{itemize}\end{theorem}
\section{The quadratic construction} Discard redundant equations by rational linear algebra, leaving linearly independent quadratics $q_1,\ldots,q_s$ on $k^d$ with $d\ge1$. Use coordinates $a,b$, vectors $X,Y\in k^d$, vectors $w,v\in k^s$ and three vectors $U,V,Z\in k^4$. Set $c=a+b$, $q=(q_1,\ldots,q_s)$ and $\|X\|^2=\sum_i X_i^2$ with the same convention for the other vectors. Specify a symmetric matrix space by applying the bracket operation of Chapter~\ref{bo:graph} to these homogeneous equations below.
\[
ab=0,\qquad q(X)=c w,\qquad q(Y)=c v,\qquad a w=0,\qquad b v=0,
\]
\[
\|X\|^2-a^2=\|U\|^2,\qquad
\|Y\|^2-b^2=\|V\|^2,\]
\[16c^2-\|X\|^2-\|Y\|^2-\|w\|^2-\|v\|^2=\|Z\|^2.
\]

Take a basis as the slices, with $n$ the total number of coordinates. Rational elimination has polynomial bit complexity here by the determinant bounds on minors. If necessary one can pad the list of slices by zeros to have at least $n$ of them.

On a nonzero solution, $c=0$ is impossible by the last equation, $ab=0$ and the other norm equations. Exactly one of $a,b$ is nonzero. If $a\ne0$ then $w=0$ and $q(X)=0$ with $\|X\|^2\ge a^2>0$. The other case gives $Y$. Thus when the input has no nonzero solution, Theorems~\ref{bo:obstruction} and~\ref{bo:quant} rule out full subrank even in the indicated limits.

Conversely scale a nonzero solution by a rational number to obtain a vector $x$ with $1<\|x\|^2<4$. Set $a=1,b=0,X=x,w=0$, take $Y$ in a sufficiently small punctured ball about zero and put $v=q(Y)$. All three required squared norms of $U,V,Z$ are strictly positive. They can be realized over $k$. In the rational case every positive rational $p/q$ with positive integer numerator and denominator is a sum of four rational squares, by applying Lagrange's four-square theorem to $pq$ and dividing the coordinates by $q$.

The span of the solution vectors contains every direction in each slack block $U,V,Z$ by permuting coordinates within that block and changing a single sign. Remove these components from the vectors using linear combinations. We may also take $Y=0$ with $V=0$. Subtracting this baseline shows that the span contains the vectors $(Y,q(Y))$ in the $Y,v$ block for every sufficiently small $Y$. These span the whole block. A linear functional vanishing there gives a polynomial with linear part in $Y$ and quadratic part a linear combination of the $q_j$. It vanishes on a ball of $k$-points, so is identically zero, by density in the real ball for $k=\mathbb Q$. Independence of the quadratics gives the claim. Interchanging the two copies supplies all $X,w$ directions. Both selector directions follow by removing the known components from the two baselines. This proves exact full subrank.

\section{Source problems and the fields of witnesses} Over the reals, nontrivial homogeneous quadratic feasibility is complete for the existential theory of the reals by \cite[entry A6]{ex:etr}. The positive witnesses in the promise problem are the entries of three linear maps satisfying polynomial equations. We make no upper-bound claim for unpromised border subrank. Here the existential theory of the reals can equivalently be expressed in the ordered field language or by polynomial equations with auxiliary real variables, using squares for nonnegativity and inverses for nonvanishing.

Over the rationals use Robinson's reduction to existence of a nontrivial zero of a homogeneous polynomial, as discussed in \cite[Remark 1.2(c)]{bo:poonen}. For clarity, homogeneous feasibility reduces effectively to homogeneous quadratics. For a form of positive degree $D$, introduce coordinates $z_\alpha$ for all degree-$D$ monomials. Impose $z_\alpha z_\beta=z_\gamma z_\eta$ whenever $\alpha+\beta=\gamma+\eta$, and impose the original form as a linear equation in the $z_\alpha$ multiplied by every $z_\beta$. A nonzero solution has some $z_{D e_i}\ne0$ because $z_\alpha^D=\prod_i z_{D e_i}^{\alpha_i}$. This identity follows by exchanging individual labels between pairs of monomials until all equal labels are grouped. Normalize $z_{D e_i}=1$. The same exchanges with pure $i$ monomials give $z_\alpha=\prod_j z_{(D-1)e_i+e_j}^{\alpha_j}$, yielding an actual rational zero. The converse takes all the monomials of any nonzero rational zero. Constant polynomials are handled directly. This last conversion is only asserted to be computable. No assumption on the decidability of Hilbert's tenth problem over $\mathbb Q$ is needed. 

\section{Sizes and a finite spanning set}

We give more details of the positive direction to separate the size of the reduction from the cost of finding witnesses. Here $n=14+2d+2s$. There are $4s+4$ scalar equations before dependent rows are removed, each in $n(n+1)/2$ unordered matrix entries. In particular the dimension of the slice space is at least $n(n+1)/2-4s-4>n$. If all input coefficients after clearing denominators have at most $B$ bits in absolute value, then every $j$ by $j$ minor of the coefficient matrix has absolute value at most $j!\,2^{j(B+6)}$. The extra constant accounts for the norm equations. Clearing denominators one row at a time makes $B$ at most linear in the total input length up to an additive constant. Pivot columns and free columns give a basis with entries ratios of such minors. This bounds the dense output length by a polynomial and gives a polynomial-time exact construction by rational elimination.

The spanning argument can also be made using a prescribed finite list of directions once one input point has been chosen. Pick a small positive rational $h$ so that
\[
 Y=\pm h e_j,\qquad Y=\pm h(e_j+e_\ell)\quad(j<\ell)
\]
lie inside the admissible ball. For example, if $L$ bounds the sum of the absolute values of the coefficients of each $q_i$, then $\|Y\|^2\le2h^2$ and $\|q(Y)\|^2\le s L^2 h^4$. Choosing $h\le 1/(2+2s+2L)$ suffices. The slack $16-\|x\|^2$ is greater than twelve before these terms are subtracted.

After removal of the slack directions, subtract the solution for $Y=0$. For each direction $u$ in the list without the sign and scale, the sum and difference of the two resulting vectors give
\[
 (0,2h^2 q(u)),\qquad (2hu,0)
\]
in the $(Y,v)$ block. The vectors $q(e_j)$ record the diagonal coefficients. The vectors $q(e_j+e_\ell)-q(e_j)-q(e_\ell)$ record the cross coefficients. These coefficient columns span $k^s$ by independence of the rows. This proves the spanning assertion with $O(d^2)$ tests and a constant number of slack variants per test. The construction does not give a polynomial bound for the bit length of the initial rational point.

\section{Why the auxiliary equations are present}

The inhomogeneous chart $a=1$ forces $w=0$, while $v=q(Y)$ may vary freely along a graph. Requiring $v=0$ there too would replace that graph by the zero set of $q$, which may span only a line. Conversely, letting $v$ vary independently of $Y$ would obstruct the direct control of points at infinity unless another bound were imposed. Our equations perform both tasks using a compact real section.

Every positive slack radius has a representative with at least one nonzero coordinate. Permute that coordinate into position $j$ and reverse its sign, keeping all other blocks fixed. The difference is a nonzero multiple of the $j$th unit vector. This operation never needs division by a square root in $\QQ$. Using a single slack coordinate could require such a division already for radius squared two. Four coordinates work uniformly by the four-square theorem. The linear combinations used to establish spanning are taken after finding solutions. They need not be solutions themselves.

The estimate on the active norm is essential even when the input forms have very low degree. For example, with $q(X)=X_1^2+\cdots+X_d^2$, dropping the lower bounds would allow $a=1$, $b=0$, $X=Y=0$ and $w=v=0$. The last norm equation would still be satisfied by a slack vector of length four. With the lower bounds in place this input has no nonzero real solution, and the tensor cannot approach the full real diagonal.

\section{An arithmetic separation}

\begin{example}\label{bo:rational}
Use the single quadratic $q(X)=X_1^2-2X_2^2$. It has a real point $(\sqrt2,1)$ of squared norm three. Thus a rational tensor of first dimension $20$ from this construction has a real exact restriction to the full diagonal. Any rational nonzero zero would give a rational square root of two. Writing such a root in lowest terms makes both numerator and denominator even, a contradiction. Hence there is no rational Laurent degeneration to the full diagonal, including in any positive grouped power.
\end{example}

Nevertheless rational maps can approximate the full diagonal in this example to arbitrary real precision. Approximate each of the finitely many entries of the real maps by rationals and use continuity of tensor contraction. Convergence of a sequence of rational images in a real norm imposes no common series expansion with coefficients in $\QQ$. The distinction between these two tests would disappear from the statement if rational coefficients were allowed to vary with an external accuracy parameter in the Laurent definition.

\begin{corollary}
For every fixed positive power the two hardness assertions of Theorem~\ref{bo:local} persist at the corresponding full threshold. They also persist if a symmetric tensor with a known full exact restriction over the field is adjoined by grouped product, provided its description and dimensions are polynomially bounded and effectively constructed in polynomial time.
\end{corollary}
\begin{proof}
Product maps give exact success. On negative inputs the obstruction is absence of a point of the square locus over $k$ itself. Apply Proposition~\ref{bo:product} followed by the Laurent test or Theorem~\ref{bo:quant} as appropriate.
\end{proof}

\section{Scope of the decision statements}

Three quantifiers deserve attention. First, on the promise that there is an exact restriction or no degeneration, a certificate for the first alternative suffices. This does not decide full degeneration for intermediate cases. Second, Robinson's conversion concerns computability. Even the number $\binom{d+D-1}{D}$ of monomial coordinates in the subsequent construction need not be polynomial in an encoding of the original form. Third, the rational statement concerns a formal series whose entire coefficient field is fixed. An algebraic closure can create new square directions. Example~\ref{bo:rational} exhibits this on an input small enough to write down directly.

In the next chapters the obstruction changes. It will be a polynomial on the output space with a known value on the target. The resulting bounds apply below the full threshold, where the two outside maps in the pencil argument would become rectangular.

\chapter{Common independence and border subrank}
\label{gap:alternating}

How much of the smallest mode can one extract when repeated use of the
tensor has the largest possible exponential rate? We construct tensors for
which a single use amounts to solving an integral matching problem. A
fractional solution already gives the largest rate. This difference lets us
enforce a promise on every output of an approximation hardness reduction.

\begin{theorem}[Constant relative gap]\label{gap:main}
There is an absolute constant \(\delta>0\) with the following properties.
Let \(N\) denote the smallest mode size. All entries of the input tensor
are zero or one. On both sides of each distinction we have
\(\Asub_F(T)=N\).
\begin{enumerate}
\item For every fixed order \(d\ge4\) and every field \(F\), it is
\(\mathrm{NP}\)-hard to distinguish
\[
 \Qsub_F(T)=N \qquad\text{from}\qquad \Bsub(T)\le(1-\delta)N .
\]
On these inputs \(\Qsub_F(T)=\Bsub(T)\).
\item In order three over every field of characteristic two, it is
\(\mathrm{NP}\)-hard to distinguish
\[
 \Bsub(T)=N \qquad\text{from}\qquad \Bsub(T)\le(1-\delta)N .
\]

\end{enumerate}
The reductions are deterministic polynomial-time many-one reductions.
In both parts each fixed coordinate in a given mode belongs to at most
five nonzero entries. Both constructions give tight concise tensors with
all mode sizes at most \(5N\).
\end{theorem}

Here \(\Bsub\) always uses the algebraic closure of the indicated field.
The second completeness assertion gives a degeneration. The first gives
a coordinate restriction. The proof occupies this and the next three
chapters, with the complexity reduction in Chapter~\ref{gap:transfer}.
We first give a reason why changing bases or passing to a limit cannot
circumvent a particular combinatorial obstruction.

\section{A determinant test on the target}

Let \(T\in V_1\otimes\cdots\otimes V_d\) be given with an expression
\begin{equation}\label{gap:list}
 T=\sum_{s\in E}v_{1s}\otimes\cdots\otimes v_{ds}.
\end{equation}
Here \(E\) is a finite index set, so two equal summands may be listed
separately. Let \(\mu\) be the maximum cardinality of a subset \(S\subseteq E\)
for which \((v_{js})_{s\in S}\) is independent for each \(j\).
This is a common independent set problem for the linear matroids whose
column lists occur in~\eqref{gap:list}. The number \(\mu\) may depend on
the expression. It is unchanged by field extension, as witnessed by
nonzero minors.

For an array \(A\) of order \(d\) with all sides equal to \(r\ge1\), set
\begin{equation}\label{gap:D}
 D_{d,r}(A)=\sum_{\sigma_2,\ldots,\sigma_d\in S_r}
 \left(\prod_{j=2}^d\operatorname{sgn}(\sigma_j)\right)
 \prod_{a=1}^r A_{a,\sigma_2(a),\ldots,\sigma_d(a)} .
\end{equation}
Only the identity permutations contribute on \(\diagT{r}\), with
contribution one. For even order this is Cayley's first hyperdeterminant.
We use its combinatorial form, with the first index fixed. No division by
\(r!\) is needed. A useful comparison is the use by Amanov and Yeliussizov
\cite{gap:ay} of nonvanishing to force large slice rank. We evaluate
on an output of an arbitrary tuple of linear maps and prove vanishing
simultaneously for every tuple.

The even-order determinant expansion below is the multidimensional
Cauchy--Binet identity used by Barvinok \cite[Lemma~3.3]{gap:bar} for
linear matroid intersection. We include the calculation because the sign
in one specific step decides which odd orders are available.

\begin{lemma}[Determinant expansion]\label{gap:CB}
Suppose \(d\ge2\) is even or \(\operatorname{char}F=2\). For maps
\(L_j:V_j\to F^r\), let \(M_j(S)\) have columns \(L_jv_{js}\)
for \(s\in S\) in a fixed common order. Then
\begin{equation}\label{gap:CBform}
 D_{d,r}\big((L_1\otimes\cdots\otimes L_d)T\big)
   =\sum_{\substack{S\subseteq E\\ |S|=r}}\prod_{j=1}^d\det M_j(S).
\end{equation}
The same identity holds with entries of the maps in indeterminates.
\end{lemma}

\begin{proof}
Write \(m_j(b,s)=(L_jv_{js})_b\). For each \(a\) in the product
in~\eqref{gap:D}, select a term \(s_a\) from~\eqref{gap:list}.
With this ordered list fixed, the sums over permutations separate.
Their contribution, including the first coordinates, is
\[
 \left(\prod_{a=1}^r m_1(a,s_a)\right)
 \prod_{j=2}^d \det[\,m_j(b,s_a)\,]_{b,a=1}^r .
\]
A repeated index gives repeated columns, hence zero. For the other
lists fix \(S=\{t_1,\ldots,t_r\}\) in its common order. Writing
\(s_a=t_{\tau(a)}\) introduces the factor
\(\operatorname{sgn}(\tau)^{d-1}\) in the last \(d-1\) determinants
taken together. Under the stated hypothesis this equals
\(\operatorname{sgn}(\tau)\) in the field. The sum over \(\tau\) thus
supplies \(\det M_1(S)\). The argument uses polynomial identities only.
\end{proof}

\begin{corollary}\label{gap:ub}
Under the parity or characteristic hypothesis of Lemma~\ref{gap:CB},
\(\Bsub(T)\le\mu\).
\end{corollary}

\begin{proof}
If \(r>\mu\), every summand on the right of~\eqref{gap:CBform} has
a zero determinant, even when the maps have coefficients in \(\overline F\).
Consequently the hypersurface \(D_{d,r}=0\) contains the image of the
map taking \((L_j)_j\) to \((\bigotimes_j L_j)T\), and contains its
Zariski closure. It misses \(\diagT{r}\).
\end{proof}

A convenient specialization takes one summand for each nonzero entry,
putting its coefficient into the first vector. In each mode independent
sublists are exactly lists of distinct coordinate indices. Thus the
ordinary matching number of the support bounds the geometric border
subrank from above under the same hypothesis. A matching means a set of
tuples pairwise disjoint in every coordinate. We will have to work harder
to extract the corresponding unit tensor. In general, projecting onto
the vertices of a matching can retain many other tuples.

\section{Independent labels}

Suppose that the last list \((v_{ds})_{s\in E}\) is independent.
It provides a separate linear control for each summand. This permits
selection of any subset, regardless of the incidences among the other
vectors.

\begin{theorem}[Common independence formula]\label{gap:matroid}
Under the hypothesis of Lemma~\ref{gap:CB}, if one list in
\eqref{gap:list} is independent on all of \(E\), then
\[
 \Qsub_F(T)=\Bsub(T)=\mu .
\]
In every grouped power \(T^{\boxtimes k}\) the two values agree with
the corresponding common independence number on \(E^k\), where the
\(j\)th column at \(s=(s_1,\ldots,s_k)\) is
\(\bigotimes_{i=1}^k v_{j s_i}\).
\end{theorem}

\begin{proof}
Permute the modes to put the independent list last. Enumerate a largest
common independent set as \(s(1),\ldots,s(\mu)\). In every mode use
a linear map sending \(v_{j,s(i)}\) to \(e_i\), defined by extending the
selected vectors to a basis. In the last mode extend first by all
unselected vectors of the list, and send them to zero. The image of
\(T\) is \(\diagT{\mu}\). If \(\mu=0\) every summand is zero.
Corollary~\ref{gap:ub} proves optimality. For a power the last list is a
subset of a tensor product basis. Applying the same argument to the
word expansion proves the result.
\end{proof}

For instance, given three matrices \(M_1,M_2,M_3\) over \(F\) with
columns indexed by \(E\), use the tensor with slices
\[
 M_1(:,s)\otimes M_2(:,s)\otimes M_3(:,s),\qquad s\in E.
\]
It has order four. Its two subranks compute the maximum size of a set of
column positions independent in all three matrices, without assuming
equal row counts or full row rank. The formula allows any odd number
of matrices by adjoining a single label mode. An even number can be
handled by repeating one matrix before adjoining the labels. Repetition
preserves exactly the feasible column sets. In characteristic two, no
such adjustment is needed.

\subsection{Vanishing as an exact test on labelled inputs}

In the setting of Theorem~\ref{gap:matroid} there is a third equivalent
condition for \(\mu\ge r\). The polynomial in the entries of the maps
on the left of~\eqref{gap:CBform} must be nonzero as a formal polynomial.
Indeed, if \(\mu<r\) the expansion is identically zero. If \(\mu\ge r\)
we can extract \(\diagT{r}\) directly using any common independent
\(r\)-set, so the polynomial even takes value one on a tuple over \(F\).
The last implication ordinarily requires care over finite fields.
Here the independent labels produce an explicit evaluation.

There is also a way to keep track of which sets work. Multiply the
summand at \(s\) by an indeterminate \(z_s\). For an \(r\)-set \(S\),
the coefficient of \(\prod_{s\in S}z_s\) in the resulting polynomial is
\(\prod_j\det M_j(S)\). It is nonzero as a polynomial in the maps
precisely when \(S\) is common independent, even without a label mode.
In the reverse direction choose the maps on \(S\) to give identity
matrices, extending arbitrarily. This coefficient calculation explains
why freely varying individual summand weights is a stronger operation
than evaluating at a prescribed tensor.

\begin{example}[Cancellation at fixed coefficients]
The \(2\times 2\) all-ones matrix, expanded in its four entries, has
a common independent pair. It has rank one. The two monomials of
the determinant cancel at these coefficients, in characteristic two as
well. Thus the implication from an independent pair to a nonvanishing
test on the original matrix needs a hypothesis.
\end{example}

\section{A parity obstruction in dimension two}

Consider the order-three tensor \(R\) on the support
\begin{equation}\label{gap:parity}
 H_0=\{000,011,101,110\}
\end{equation}
with coefficient one throughout. A disjoint pair would consist of
complementary triples, which have opposite parity. Consequently
\(\nu(H_0)=1\). When \(2\) is invertible we have
\[
 R=\tfrac12\big((e_0+e_1)^{\otimes3}+(e_0-e_1)^{\otimes3}\big).
\]
The two generating vectors form a basis. Inverting the basis change
and absorbing the nonzero scalar in one mode gives \(\Qsub_F(R)=2\).
In characteristic two Corollary~\ref{gap:ub} gives \(\Bsub(R)\le1\),
and projection to the first entry realizes equality.

The example identifies the problem with applying the upper bound in
odd order over \(\CC\). In the determinant expansion the first factor
would be a permanent, which may survive even if two columns coincide.
The next chapter uses the order-four identity over arbitrary fields.
The order-three construction will use the identity in characteristic
two only.
\section{Recovering the number of independent sets}

For real or complex column lists with orthonormal labels, a second
moment of the determinant test retains the contributions of all common
independent sets. This calculation separates the algebraic test from
a search through the maps. Its conclusion is an exact average over a
finite set of signs, with no efficiency assertion about evaluating the
average.

Equip the spaces \(V_j\) with the standard inner products in fixed
bases, and write \(V_j(S)\) for the matrix of the corresponding
columns in~\eqref{gap:list}. Suppose \(d\) is even and
\(v_{ds}=e_s\). Allow an additional scalar \(w_s\) on each term of
the list, giving the tensor \(T(w)\). Take \(L_j\) to have mutually
independent entries, each uniform on \(\{1,-1\}\), with all \(d\)
matrices independent of one another.

\begin{proposition}\label{gap:moment}
For every \(r\ge1\),
\begin{align*}
 &\frac{1}{(r!)^d}\,
 \mathbb E\left|D_{d,r}\big((\bigotimes_j L_j)T(w)\big)\right|^2\\
 &\hspace{13mm}=
 \sum_{\substack{S\subseteq E\\|S|=r}}
 \left(\prod_{s\in S}|w_s|^2\right)
 \prod_{j=1}^{d-1}\det\!\left(V_j(S)^*V_j(S)\right).
\end{align*}
Thus for coordinate vectors in the first \(d-1\) lists and weights
one, the normalized moment is exactly the number of common independent
\(r\)-sets.
\end{proposition}

\begin{proof}
Consider two fixed matrices \(B,C\) with \(r\) columns in the same
ambient space. Let \(L\) have \(r\) rows of independent signs as
above. For a row index \(a\) and column indices \(i,j\), independence
and zero means give
\[
 \mathbb E\,\overline{(LB)_{a i}}(LC)_{a j}
    = (B^*C)_{ij}.
\]
Expand the two determinants using permutations \(\sigma,\tau\).
The rows of \(L\) are independent, so
\begin{align*}
 \mathbb E\,\overline{\det(LB)}\det(LC)
 &= \sum_{\sigma,\tau\in S_r}
 \operatorname{sgn}(\sigma)\operatorname{sgn}(\tau)
 \prod_{a=1}^r (B^*C)_{\sigma(a),\tau(a)}\\
 &=r!\det(B^*C).
\end{align*}
For fixed \(\sigma\) the inner permutation is
\(\tau\circ\sigma^{-1}\) after reindexing.

Apply Lemma~\ref{gap:CB} and expand the square into ordered pairs
\(S,S'\) of subsets. The expectation factors over modes. In the last
mode the cross Gram matrix has determinant zero unless \(S=S'\),
since a label in \(S\setminus S'\) gives a zero row. On the diagonal
it is the identity. All other modes then give the asserted Gram
determinants. A list of coordinate vectors has Gram determinant one
if distinct and zero otherwise.
\end{proof}

To illustrate, for \(T_4(H)\) the right side at \(r=1\) is the
number of edges, and at \(r=2\) it counts unordered pairs of disjoint
edges. At \(r=n\) for balanced classes of size \(n\) it counts perfect
matchings. For larger \(r\) it vanishes. The identity applies
simultaneously to all weights, so changing the magnitude of a single
weight also distinguishes the contributions from sets containing its
index. In the binary case, setting one weight to zero gives the count
after deleting an edge. The difference from the original count records
exactly the matchings using that edge. Cancellations at fixed maps
need not reflect any of these individual contributions.

\chapter{Two encodings of a tripartite matching}
\label{gap:paths}

Let \(H\subseteq A\times B\times C\) be a nonempty simple tripartite
hypergraph with \(m\) edges. The three vertex classes are disjoint, even
when we use the same numerical names in each class. Write \(\nu(H)\)
for the largest number of disjoint edges. A dedicated coordinate for each
edge gives an exact restriction with an optimality proof over every
field. Replacing each edge by five triples keeps the order at three and
leads to a one-parameter degeneration.

\section{An extra coordinate for each edge}

For \(d\ge4\), use \(F^A,F^B,F^C\) followed by \(d-3\) copies of \(F^H\).
Set
\begin{equation}\label{gap:td}
 T_d(H)=\sum_{s=(a,b,c)\in H}
 e_a\otimes e_b\otimes e_c\otimes e_s^{\otimes(d-3)} .
\end{equation}
Distinct edges have different labels even if they share two original
coordinates. A set of labels is common independent in the first three
modes precisely when the corresponding edges are disjoint.

\begin{proposition}\label{gap:matching}
For every \(F\) and every \(d\ge4\),
\[
 \Qsub_F(T_d(H))=\Bsub(T_d(H))=\nu(H).
\]
If \(H^{\times k}\subset A^k\times B^k\times C^k\) denotes the triples
of words whose coordinate triples belong to \(H\), both subranks of
\(T_d(H)^{\boxtimes k}\) are \(\nu(H^{\times k})\).
\end{proposition}

\begin{proof}
Project onto the labels of a maximum matching in every added mode and
the matched vertices in the original modes, ordering all by the matching.
Each unselected edge disappears already in the fourth mode. At order
four Theorem~\ref{gap:matroid} gives the opposite bound.

For \(d>4\) let \(c_r\) contract modes \(5,\ldots,d\) of an output
tensor of side \(r\) with \(\ell=\sum_{i=1}^r e_i^*\) in each mode.
The image of the unit tensor is the order-four unit tensor of the same
size. For arbitrary local maps \(L_j\) to side \(r\),
\begin{align*}
 c_r\big((\bigotimes_j L_j)T_d(H)\big)
   &=(L_1\otimes L_2\otimes L_3\otimes L'_4)T_4(H),\\
 L'_4e_s&=\left(\prod_{j=5}^d\ell(L_je_s)\right)L_4e_s .
\end{align*}
This prescribes a linear map on a basis, allowing zero scalars. By
continuity, the contraction of every point of the closure lies in the
order-four closure. This gives the upper bound even for odd \(d\).
Finally \(k\) edge labels form a label for exactly one edge of
\(H^{\times k}\). Regrouping and ordering the bases therefore identifies
the two tensors for the claim about powers.
\end{proof}

The contraction is applied to the output. Contracting the input before
choosing the maps would discard possible reweightings. In this family
the fourth mode absorbs every such reweighting.

\begin{example}[Full size recovered after two uses]\label{gap:parpow}
Take \(H=H_0\) of~\eqref{gap:parity}, viewing its labels as bits, so
an edge is \((a,b,a+b)\) with addition in the binary alphabet.
The two-letter words in a class can be identified with the additive
group of \(\FF_4\). For \(\omega\in\FF_4\setminus\{0,1\}\) the four
triples
\[
 (x,\omega x,(1+\omega)x),\qquad x\in\FF_4 ,
\]
are a perfect matching in \(H_0^{\times2}\). Each coordinate is a
bijection. The same construction works for every length \(k\ge2\)
using the additive group of \(\FF_{2^k}\). Thus the one-copy values
of \(T_d(H_0)\) are one, and both values of every higher power are
\(2^k\). Only vertex names use finite-field operations here. The
restrictions are coordinate projections over any \(F\).
\end{example}

\section{A path of five triples}

For a new support \(S(H)\) in three modes, keep the original vertices.
For each edge \(s=(a,b,c)\) introduce eight private vertices
\[
 \underbrace{v_s,h_s,q_s}_{\text{first}},\qquad
 \underbrace{u_s,z_s}_{\text{second}},\qquad
 \underbrace{p_s,g_s,w_s}_{\text{third}} .
\]
Use the following five triples, with subscripts suppressed in the table.
The last two columns record two selections used below.
\begin{center}
\begin{tabular}{cccccc}
\toprule
Position & First & Second & Third & \(s\) selected & \(s\) omitted\\
\midrule
1 & \(a\) & \(u\) & \(p\) & keep & \\
2 & \(v\) & \(u\) & \(g\) & & keep\\
3 & \(v\) & \(b\) & \(w\) & keep & \\
4 & \(h\) & \(z\) & \(w\) & & keep\\
5 & \(q\) & \(z\) & \(c\) & keep & \\
\bottomrule
\end{tabular}
\end{center}
Let \(P(H)\) have ones on \(S(H)\) and zero elsewhere. Its format is
\[
 (|A|+3m)\times(|B|+2m)\times(|C|+3m).
\]
The original triples themselves do not occur. Every new triple contains
at most one original vertex. Within a group, consecutive positions meet
in \(u,v,w,z\) respectively, and all other pairs of positions are
disjoint.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(390,104)
\small
\put(0,88){\makebox(95,12)[l]{\sffamily Position}}
\put(0,55){\makebox(95,12)[l]{\sffamily Selected}}
\put(0,18){\makebox(95,12)[l]{\sffamily Omitted}}
\multiput(116,60)(60,0){4}{\color{ink!55}\line(1,0){60}}
\multiput(116,23)(60,0){4}{\color{ink!55}\line(1,0){60}}
\put(116,94){\makebox(0,0){1}}
\put(176,94){\makebox(0,0){2}}
\put(236,94){\makebox(0,0){3}}
\put(296,94){\makebox(0,0){4}}
\put(356,94){\makebox(0,0){5}}
\multiput(116,60)(60,0){5}{\color{white}\circle*{17}}
\multiput(116,23)(60,0){5}{\color{white}\circle*{17}}
\multiput(116,60)(60,0){5}{\color{sea}\circle{15}}
\multiput(116,23)(60,0){5}{\color{sea}\circle{15}}
\multiput(116,60)(120,0){3}{\color{sea}\circle*{15}}
\multiput(176,23)(120,0){2}{\color{sea}\circle*{15}}
\put(146,70){\makebox(0,0){$u$}}
\put(206,70){\makebox(0,0){$v$}}
\put(266,70){\makebox(0,0){$w$}}
\put(326,70){\makebox(0,0){$z$}}
\put(236,6){\makebox(0,0){\footnotesize $t^2$}}
\end{picture}
\caption{The conflict path for one edge. A link denotes a shared vertex. Filled circles give the matching positions. In the bottom row position 3 may survive projection, but its coefficient then acquires the factor $t^2$.}
\label{bo:pathfig}
\end{figure}
\begin{lemma}\label{gap:matchpath}
The maximum matching size in \(S(H)\) equals \(2m+\nu(H)\).
From any matching of size \(r\) one can read off at least \(r-2m\)
disjoint edges in \(H\).
\end{lemma}
\begin{proof}
At most three positions can be used in a group. If \(i<j<k\) are
used then \(i+2\le j\) and \(j+2\le k\le5\). Equality forces the
positions \(1,3,5\). They use all of \(a,b,c\), so the groups attaining
three correspond to a matching in \(H\). If their number is \(t\),
the matching has size at most \(3t+2(m-t)\).
Conversely, for any matching \(M\) of \(H\), use positions \(1,3,5\)
in each selected group and \(2,4\) in all other groups. The latter
use only private vertices, so no conflicts arise. This gives
\(2m+|M|\) triples.
\end{proof}

\begin{theorem}[Order-three formula]\label{gap:path}
Over every field the geometric border subrank of \(P(H)\) is at least
\(2m+\nu(H)\). In characteristic two,
\[
 \Bsub(P(H))=2m+\nu(H).
\]
For every matching \(M\) of \(H\) there is a degeneration to
\(\diagT{2m+|M|}\) in which the output has only constant and quadratic
terms in the parameter.
\end{theorem}

\begin{proof}
In characteristic two apply Corollary~\ref{gap:ub} to the expansion in
coordinates and use Lemma~\ref{gap:matchpath}. For the lower bound
use the selection of the lemma for \(M\). Project each mode onto the
vertices of the resulting matching. In a selected group positions
\(2,4\) disappear because their private vertices \(g,h\) were omitted.
In an unselected group, \(1,5\) disappear because \(p,q\) were omitted.
Position \(3\) survives precisely when \(b\) is covered by \(M\).

In every unselected group multiply \(v,w\) by \(t\) and \(g,h\) by
\(t^{-1}\). The factors in position \(2\) multiply to
\(t\cdot 1\cdot t^{-1}=1\), and those in position \(4\) multiply to
\(t^{-1}\cdot1\cdot t=1\). Every remaining unwanted term is multiplied
by \(t^2\). All these assignments are to private vertices and are
compatible across groups. After relabelling the matching the output is
\begin{equation}\label{gap:curve}
 \diagT{2m+|M|}+t^2 E_M,
\end{equation}
where \(E_M\) is the sum of the surviving unwanted triples in the
relabelling. For every nonzero \(t\in\overline F\) this is an image
under linear maps. The displayed output extends polynomially across zero.
The punctured line is dense in the affine line over \(\overline F\),
which proves the required closure assertion even when \(F\) is finite.
\end{proof}

\begin{example}[An unwanted term]
Suppose \(H\) consists of \((a_1,b,c_1)\) and \((a_2,b,c_2)\)
with distinct \(a_i\) and distinct \(c_i\). Choose the first edge.
Number the matching positions in the order \(1,3,5\) of the first
group followed by \(2,4\) of the second group. In the second group
\(v_2\) receives label \(4\), \(w_2\) receives label \(5\), and the
shared vertex \(b\) has label \(2\). Thus the projected tensor is
\(\diagT{5}+e_4\otimes e_2\otimes e_5\). The factors on the fourth
and fifth diagonal terms each cancel, leaving precisely
\(t^2e_4\otimes e_2\otimes e_5\) as the error.
\end{example}

\section{Tightness and the size of the slices}

A support in \(d\) classes is \emph{tight} if there are integer-valued
functions on the individual classes, injective within each class,
whose sum on every tuple is zero. These integers describe the support
independently of the ground field.

\begin{lemma}\label{gap:tight}
Both supports in this chapter are tight. If every original vertex is
incident to an edge, both tensors are concise. If the maximum degree
in \(H\) is \(\Delta\), every slice obtained by fixing one coordinate
has at most \(\max(2,\Delta)\) nonzero entries.
\end{lemma}

\begin{proof}
For \(T_d(H)\) give every vertex in the first \(d-1\) classes its own
formal variable. Each final label receives minus the sum on its unique
edge. Distinct last labels have distinct sums because the original
triples are distinct. For \(P(H)\) use separate variables for all
original vertices and for every \(u_s,z_s,v_s\). Denote a vertex weight
temporarily by its vertex symbol. The five equations are solved by
\[
 p=-a-u,\qquad g=-v-u,\qquad w=-v-b,\qquad
 h=-z+v+b,\qquad q=-z-c .
\]
In the first class the new forms are \(v,-z+v+b,-z-c\).
The variable \(z\) identifies the group in the latter two, and \(v\)
distinguishes them. The second class consists solely of distinct free
variables. In the third class the new forms \(-a-u,-v-u,-v-b\)
are distinguished by the appearance of \(u,v\) and their group.
All new forms are distinct from the original variables in their class.
In both constructions, substituting successive powers of ten for the
free variables preserves these distinctions. In any difference the
largest nonzero place dominates the sum of the smaller places, since
the coefficients have absolute value at most two.

In a tight support, agreement in all but one coordinate implies
agreement in the remaining one. Rows of a one-mode flattening thus have
disjoint supports. Here each row is nonzero when all original vertices
are used, proving conciseness. An original vertex occurs once per
incident edge and a private vertex at most twice, proving the last claim.
\end{proof}

Weights constructed by powers of ten have polynomial bit length in
the number of vertices. Their magnitudes play no role in the tensor
entries. A reduction can supply the tightness witness along with the
sparse support.
\section{When can projection replace degeneration?}
\label{gap:indpathsection}

The residual term in~\eqref{gap:curve} depends on the choice of the
two positions in each unselected group. Perhaps other choices remove
the error while preserving the size. To decide this for coordinate
projections, call a matching induced if the only support edges on its
vertices are its own members. Let \(\nu_{\rm ind}\) be the maximum
induced matching size. This is exactly the side obtainable by selecting
coordinate subsets of equal size, permuting within the subsets and
rescaling coordinates to get a diagonal. General local maps allow
linear combinations, so an induced matching upper bound is specific
to this restricted operation.

For a matching \(M\subseteq H\) write \(A_M,B_M,C_M\) for its vertex
sets and put
\[
 J_M=\{s=(a,b,c)\in H\setminus M : b\in B_M\}.
\]
Form a bipartite graph \(G_M\) whose left class is \(J_M\) and
whose right class is \((A\setminus A_M)\sqcup(C\setminus C_M)\).
Connect \(s\) to each of its endpoints belonging to this right class.
Write \(\nu_2(G_M)\) for its bipartite matching number.

\begin{proposition}\label{gap:indpath}
For the five-triple construction,
\begin{equation}\label{gap:indformula}
 \nu_{\rm ind}(S(H))
 =2m+\max_{M\text{ matching in }H}
       \bigl(|M|-|J_M|+\nu_2(G_M)\bigr).
\end{equation}
Thus one can attain \(2m+\nu(H)\) by an induced matching if and only
if some maximum \(M\) in \(H\) has a matching of \(G_M\) covering
all of \(J_M\).
\end{proposition}

\begin{proof}
Take an induced matching in \(S(H)\) and let \(M\) consist of the
groups contributing three triples. By Lemma~\ref{gap:matchpath}
these groups form a matching of \(H\). In a group \(s\in J_M\),
position \(3\) is unavailable since its vertex \(b\) already occurs
in a group contributing three. If the group contributes two positions,
the choice \(2,4\) would keep \(v,w\). Together with \(b\) these
would retain the unwanted position \(3\). Every feasible pair thus
contains position \(1\) or \(5\). This uses at least one of the
endpoints \(a,c\) outside the vertices of \(M\). Choose one used
endpoint per such group. Their distinctness shows that at most
\(\nu_2(G_M)\) groups of \(J_M\) can contribute two. The rest
contribute at most one. Summing gives the upper bound.

Conversely choose any \(M\) and a maximum matching of \(G_M\).
Use \(1,3,5\) on \(M\) and \(2,4\) on groups outside \(M\cup J_M\).
For a group of \(J_M\) use the following rule:
\[
\begin{array}{c|c|c}
 \text{assignment in }G_M&\text{positions}&
 \text{private vertices missing from the selection}\\ \hline
 a & 1,4 & v,g,q\\
 c & 2,5 & p,h,w\\
 \text{unmatched} & 2 & p,h,w,q,z
\end{array}
\]
These choices form a matching because the only additional original
vertices belong to the distinct assigned endpoints. They introduce
no further vertices of \(B\). In every row of the table each
unselected position lacks at least one of the listed private vertices.
For groups outside \(M\cup J_M\) the middle position lacks \(b\),
and the two end positions lack \(p,q\). In \(M\) the two unused
positions lack \(g,h\). This proves inducedness and realizes the
claimed size. Since \(\nu_2(G_M)\le|J_M|\) and
\(|M|\le\nu(H)\), the equality criterion follows as well.
\end{proof}

\begin{corollary}\label{gap:regind}
If the original classes have size \(n\) and every vertex in \(B\)
has degree at least \(D\ge2\), then
\[
 \nu_{\rm ind}(S(H))\le 2m+\left\lfloor\frac{2n}{D+1}\right\rfloor .
\]
In particular, when \(H\) has a perfect matching the border extraction
of side \(2m+n\) cannot be implemented by selecting coordinate subsets.
\end{corollary}
\begin{proof}
For \(|M|=t\) we have \(|J_M|\ge(D-1)t\) and
\(\nu_2(G_M)\le2(n-t)\). The gain over \(2m\) in
\eqref{gap:indformula} is at most \(\min(t,2n-Dt)\), which is at most
\(2n/(D+1)\). The border lower bound uses Theorem~\ref{gap:path}.
\end{proof}

\begin{example}[A complete tripartite support]
For \(H=[n]^3\) with \(n\ge2\), we have \(m=n^3\), \(D=n^2\)
and \(2n/(D+1)<1\). The bound \(2m\) is attained by choosing
positions \(2,4\) in every group. No middle vertex of the original
class \(B\) is then used. In contrast, a perfect matching in the
original support yields a degeneration of side \(2m+n\), which is
the full size over any field. This gives an explicit separation
between coordinate selection and geometric border extraction.
No upper bound on ordinary subrank follows from this separation.
\end{example}

\chapter{Which supports have full asymptotic subrank?}
\label{gap:rates}

There are two different counting problems in the proof of
Theorem~\ref{gap:main}. For \(T_d(H)\), counting disjoint triples in
powers suffices. For \(P(H)\), we need disjoint triples that can be
isolated by coordinate projections. Both problems lead to the same
entropy expression, evaluated on different supports. In this chapter
all logarithms are to base two, except for \(\ln\).

\section{Word counts and matching rates}

For a finite nonempty set \(S\subset X_1\times X_2\times X_3\) and a
probability distribution \(\pi\) on \(S\), write \(\pi_i\) for its
marginal in class \(i\). Define
\begin{equation}\label{gap:ent}
 h(p)=-\sum_x p(x)\log p(x),\qquad
 \rho(S)=\max_{\pi}\min_{1\le i\le3}h(\pi_i),
\end{equation}
with \(0\log0=0\). Compactness of the probability simplex and continuity
give an optimizer even if some vertices never occur. A distribution
supported on at most \(b\) points has entropy at most \(\log b\), with
equality precisely for a uniform distribution on \(b\) points. Indeed,
Jensen's inequality for \(\log\) bounds
\(\sum_{p(x)>0}p(x)\log(1/p(x))\) by the logarithm of the support size,
with equality precisely for constant positive masses on the support.

For an alphabet \(X\), a length-\(k\) word has \emph{type} \(p\) if
the symbol \(x\) occurs \(kp(x)\) times. Write
\[
 L_k(p)=\frac{k!}{\prod_{x\in X}(kp(x))!}
\]
for the number of words of a given type. The following bounds will
also be used when a type has zero coordinates:
\begin{equation}\label{gap:type}
 (k+1)^{-|X|}2^{kh(p)}\ \le\ L_k(p)\ \le\ 2^{kh(p)}.
\end{equation}
To see this, draw \(k\) independent letters with law \(p\). The
probability of the given type is \(L_k(p)2^{-kh(p)}\), at most one.
It is maximal among type probabilities. In fact, in any other
positive-probability count vector \(c\), move one count from an index
\(x\) with \(c_x>kp(x)\) to one with \(c_y<kp(y)\). The probability
is multiplied by
\[
 \frac{c_xp(y)}{(c_y+1)p(x)}\ge1 .
\]
Iteration gives the target counts. There are at most
\((k+1)^{|X|}\) types, proving the lower bound.

\begin{proposition}\label{gap:word}
For \(S\) as above, let \(b=\max_i |X_i|\) and \(s=|S|\). For every
length-\(k\) type \(\pi\) on \(S\),
\[
 \frac{2^{k\min_i h(\pi_i)}}{3(k+1)^b}
 \le \nu(S^{\times k})
 \le (k+1)^s2^{k\rho(S)}.
\]
In particular \(\lim_{k\to\infty}\nu(S^{\times k})^{1/k}=2^{\rho(S)}\).
\end{proposition}

\begin{proof}
The \(L=L_k(\pi)\) edge words of type \(\pi\) project in part \(i\)
onto all \(N_i=L_k(\pi_i)\) vertex words of the marginal type.
Simultaneous permutations of the \(k\) positions act transitively on
each of these vertex classes, so each such vertex has degree \(L/N_i\)
in this set of edge words. Greedily retain one edge and remove all
remaining edges incident to it until no edges remain. Each step removes
at most \(L\sum_i 1/N_i\) edges including the retained one. Thus the
number retained is at least
\[
 \left(\sum_{i=1}^3 N_i^{-1}\right)^{-1}\ge \tfrac13\min_i N_i .
\]
Conversely a matching has at most \(\min_i N_i\) members of this
type. Sum the upper bound over all types, and apply~\eqref{gap:type}
on both sides. For the limit, approximate a maximizing \(\pi\) by
rounding \(k\pi\) down and distributing the missing counts among
coordinates with the largest remainders. Each entry of the resulting
type is within \(1/k\) of the original entry, hence its marginal
entropies converge to the desired values.
\end{proof}

\begin{theorem}[Rate of the labelled tensor]\label{gap:entropy}
For every \(d\ge4\) and every field,
\[
 \Asub_F(T_d(H))=2^{\rho(H)}.
\]
Suppose \(|A|=|B|=|C|=n\). Then the value equals \(n\) if and only if
there exist real numbers \(x_s\) satisfying
\begin{equation}\label{gap:fraction}
 x_s\ge0,\qquad \sum_{s\ni v} x_s=1\quad
                       \text{for every original vertex }v .
\end{equation}
\end{theorem}
\begin{proof}
Combine Propositions~\ref{gap:matching} and~\ref{gap:word}.
To attain \(\log n\) for the minimum entropy, each of the three
marginals must be uniform. In this case \(x_s=n\pi(s)\) satisfies
\eqref{gap:fraction}. Conversely the sum of all \(x_s\) is \(n\)
by adding the equations over any one class. Thus the numbers
\(x_s/n\) give a probability distribution with uniform marginals.
\end{proof}

A solution of~\eqref{gap:fraction} is a fractional perfect matching.
All its entries lie in \([0,1]\), so it requires \(m\ge n\), in which
case \(n\) really is the minimum mode size. When \(m<n\), attaining
the minimum size \(m\) is a different condition. Entropy in any class
cannot exceed the entropy of the edge. Equality at \(\log m\) requires
the uniform distribution on all edges and an injective projection in
every class. Thus in this range full asymptotic subrank occurs exactly
when the edges themselves form a matching.

\section{A quantitative fractional obstruction}

The linear feasibility test has a stable version. For balanced classes
of size \(n\), let \(\nu^*(H)\) be the largest total mass of nonnegative
edge weights with incident mass at most one at each vertex. Write
\(\beta=\nu^*(H)/n\). Then \(0<\beta\le1\), and equality holds exactly
in~\eqref{gap:fraction}. The following estimates express the rate in
terms of how much mass is missing.

\begin{proposition}\label{gap:stability}
For every nonempty balanced \(H\),
\[
 \beta n\ \le\ 2^{\rho(H)}\ \le\
 n\exp\left(-\frac{2(1-\beta)^2}{9}\right).
\]
\end{proposition}
\begin{proof}
Normalize optimal fractional weights by their total mass \(\beta n\).
Each marginal atom is at most \(1/(\beta n)\), hence each marginal
entropy is at least \(\log(\beta n)\).

For the opposite inequality let \(\pi\) attain~\eqref{gap:ent}.
Denote by \(u\) the uniform law on a class of size \(n\). Starting
with \(\pi\), process the classes in order. At any vertex whose
current mass exceeds \(1/n\), decrease its incident weights
proportionally until that mass is \(1/n\). No earlier bound is
violated. At most
\[
 \sum_{i=1}^3 d_i,\qquad
 d_i=\sum_v(\pi_i(v)-1/n)_+
\]
of the initial total mass is removed. Multiplying what remains by
\(n\) gives feasible fractional weights. Hence
\(1-\beta\le\sum_i d_i\).

For completeness, if \(p\) is a distribution and
\(d=\sum_v(p(v)-1/n)_+>0\), let \(B\) contain the entries with
\(p(v)>1/n\), and write \(u(B)=q\), \(p(B)=q+d\).
Applying convexity of \(x\ln x\) separately on \(B\) and its complement
gives
\begin{align*}
 (\log n-h(p))\ln 2
 &= \sum_v p(v)\ln(np(v))\\
 &\ge (q+d)\ln\frac{q+d}{q}
       +(1-q-d)\ln\frac{1-q-d}{1-q}\\
 &\ge 2d^2.
\end{align*}
The function in the second line and its first derivative vanish at
\(d=0\), and its second derivative is
\(1/(q+d)+1/(1-q-d)\ge4\) in the interior. Continuity treats the
endpoint. This is the uniform case of Pinsker's inequality.
Taking \(p=\pi_i\) and using \(h(\pi_i)\ge \rho(H)\) yields
\[
 1-\beta \le 3\sqrt{(\log n-\rho(H))\ln 2/2}.
\]
Rearrangement gives the claimed exponential upper bound.
\end{proof}

For example, if every edge is incident to one of \(a\) fixed vertices
in the first class, then \(\nu^*(H)\le a\). In the special case of a
complete product on those \(a\) vertices and the other two classes,
the rate is exactly \(a\) by the uniform law and the support size in
the first class. Here the lower estimate is exact. For the complexity
reduction, the important regime is \(\beta=1\), where both estimates
give \(n\) even when the integral optimum stays far from it.

\section{Isolating triples in powers}

Recall from Section~\ref{gap:indpathsection} that a matching \(M\) of \(S\) is induced if
\[
 S\cap\big(\operatorname{pr}_1M\times\operatorname{pr}_2M
                       \times\operatorname{pr}_3M\big)=M .
\]
If a tensor \(U\)
has support \(S\), an induced matching gives a restriction over its
ground field. Project onto the matched vertex sets, then rescale one
mode to remove the surviving nonzero coefficients.

For tight triples we use Strassen's theorem
\cite[Lemma~5.1]{gap:strassen}, also stated as
\cite[Theorem~4.4]{gap:cvz}. We give the counting argument to show
exactly what is obtained at a finite length. It uses the
Coppersmith--Winograd selection by arithmetic progressions
\cite{gap:cw}. One subtlety is that deleting all but a single joint
type need not be a coordinate projection. We will keep every edge
compatible with three specified \emph{marginal} types before making any
further selections.

\begin{lemma}[Progression-free residues]\label{gap:behrendlemma}
For every odd prime \(p\) there is a set \(D\subseteq\ZZ/p\ZZ\) with
\[
 |D|\ge p\,2^{-C\sqrt{\log p}}
\]
for an absolute \(C\), such that \(x+y=2z\) with \(x,y,z\in D\)
forces \(x=y=z\).
\end{lemma}

\begin{proof}
We recall Behrend's construction \cite{gap:behrend}. For large \(p\)
put \(L=\lfloor\sqrt{\log p}\rfloor\) and
\(b=\lfloor (p/2)^{1/L}/2\rfloor\). Among the \(b^L\) vectors in
\(\{0,\ldots,b-1\}^L\) take a largest class of constant squared
Euclidean norm. Its size is at least \(b^L/(1+L(b-1)^2)\).
Represent each vector as an integer in base \(2b\). These integers are
less than \((2b)^L\le p/2\), so a progression modulo \(p\) is an integer
progression. There are no carries in either sum, so the corresponding
vectors form a progression as well. The midpoint of two distinct
vectors of equal norm has strictly smaller norm. This excludes all
nonconstant progressions. Finally \(\log(b^L)\ge\log p-1-2L\)
for sufficiently large \(p\), while
\(\log(1+L(b-1)^2)=O(\sqrt{\log p})\).
A singleton and an increased constant suffice for the remaining primes.
\end{proof}
\begin{theorem}[Tight triples]\label{gap:strassentight}
Let \(S\subset X_1\times X_2\times X_3\) be a fixed nonempty tight
support. There exists \(C_S>0\) such that for every type \(\pi\)
of length \(k\) on \(S\),
\begin{equation}\label{gap:indbound}
 \nu_{\rm ind}(S^{\times k})
 \ \ge\ 2^{-C_S\sqrt{k}}\min_i L_k(\pi_i).
\end{equation}
In particular the limit of the \(k\)th roots of these induced matching
numbers equals \(2^{\rho(S)}\).
\end{theorem}

\begin{proof}
Let \(\lambda_i:X_i\to\ZZ\) be injective weights with sum zero on \(S\).
Project each vertex class onto its words of type \(\pi_i\), and keep
the induced support \(G\) on these classes. Let \(L=|G|\),
\(N_i=L_k(\pi_i)\) and \(N_*=\min_i N_i\).
There is at least one edge of joint type \(\pi\). Permuting positions
simultaneously shows that \(G\) has degree \(L/N_i\) at each vertex
of part \(i\), even when several joint types occur. In particular
\(L\ge N_i\).

Choose an odd prime \(p\) exceeding \(6L/N_*\) and exceeding every
absolute difference of weights within a class. Bertrand's postulate
allows \(p\le c_S L/N_*\), since the weights are fixed as \(k\)
varies. The weights within each class remain distinct modulo \(p\).
The following random variables live in the auxiliary field \(\FF_p\)
and are independent of the field in which tensor entries are taken.
Choose independent uniform \(a,b\in\FF_p\) and \(r\in\FF_p^k\).
For a word \(x\) in class \(i\), write \(\lambda_i(x)\) for the
vector of its letter weights reduced modulo \(p\). Define
\begin{align*}
 f_1(x)&=a+r\cdot\lambda_1(x),\\
 f_2(y)&=b+r\cdot\lambda_2(y),\\
 f_3(z)&=(a+b-r\cdot\lambda_3(z))/2 .
\end{align*}
Every edge satisfies \(f_1(x)+f_2(y)=2f_3(z)\).
Retain in each class just the words with value in the set \(D\)
from Lemma~\ref{gap:behrendlemma}. All surviving edges have a common
value in their three coordinates. For a fixed edge the survival
probability, even conditional on \(r\), is \(|D|/p^2\), by the two
independent offsets.

Two distinct edges sharing a vertex must differ in each of their
other two vertices, by tightness. To survive together they must have
the same value on every vertex of both edges. Look at one of the
two differing classes, say \(i\), with words \(w,w'\). This equality
requires
\[
 r\cdot\big(\lambda_i(w)-\lambda_i(w')\big)=0.
\]
The coefficient vector is nonzero by the choice of \(p\), so this
condition has probability \(1/p\). Conditional on any \(r\) the first
edge still survives with probability \(|D|/p^2\). Hence joint survival
has probability at most \(|D|/p^3\).

Count a surviving edge as isolated if it has no surviving neighbor.
There are at most \(3L/N_*\) other edges meeting any fixed one.
Subtracting the number of ordered intersecting pairs of surviving edges
from the number of surviving edges gives a lower bound on the number of
isolated edges. Its expectation is at least
\[
 \frac{L|D|}{p^2}
 \left(1-\frac{3L}{pN_*}\right)
 \ge \frac{L}{2p}\,2^{-C\sqrt{\log p}}.
\]
Isolated edges are an induced matching in the original support power.
Indeed all tests so far have deleted vertices only. Any additional
edge on the vertices of the isolated edges would have survived every
test and would meet one of them. Thus one choice of the random variables
gives the required induced matching. Since \(L\le |S|^k\) and
\(p\le c_SL/N_*\), the last bound proves~\eqref{gap:indbound}.

For the rate use types approaching a maximizing distribution, together
with~\eqref{gap:type}. The reverse inequality follows from
\(\nu_{\rm ind}\le\nu\) and Proposition~\ref{gap:word}.
\end{proof}

The product of separate coordinate projections underlying this proof
has coefficients zero or one. The argument supplies existence. Its
running time as a construction of maps in \(k\) is immaterial for the
reduction, which outputs a single copy. In particular no search through
all choices of the auxiliary random variables is part of that reduction.

\section{From combinatorial rates to tensor rates}

We record the reverse inequality for a general order-three tensor.
It makes clear why the matching calculation controls the entire
exponential rate even if a finite-power determinant obstruction is
unavailable over the given field.

\begin{lemma}\label{gap:slice}
Let \(U\) be any order-three tensor with nonempty support
\(S\subset X_1\times X_2\times X_3\). Then
\[
 \Qsub_F(U^{\boxtimes k})\le (k+1)^{|S|}2^{k\rho(S)} .
\]
\end{lemma}

\begin{proof}
A slice is a product of a vector in one factor and a matrix in the
other two. Any tensor supported on entries with one specified
coordinate fixed is a slice. Group the nonzero entries in the power by
joint type \(\pi\). For each type, choose a class \(i\) of smallest
marginal entropy, and express that part of the tensor as a sum of at
most \(L_k(\pi_i)\) slices by fixing its coordinate in that class.
Summing over types gives a decomposition of length at most the stated
bound. Linear maps in the three factors preserve such decompositions
with at most as many terms.

To see that \(\diagT{r}\) requires at least \(r\) slices, suppose it
has \(a,b,c\) slices distinguished in the respective modes, with
\(a+b+c<r\). The annihilator of the first \(a\) distinguished vectors
has dimension at least \(r-a\). It contains a covector with at least
\(r-a\) nonzero coordinates. In fact, take a row echelon basis for the
annihilator in reduced form and add the rows, obtaining a one in each
pivot column. Contracting with this covector gives a diagonal matrix of
rank at least \(r-a\). The first \(a\) terms vanish and each other term
has matrix rank at most one, contradicting \(b+c<r-a\).
\end{proof}

\begin{corollary}\label{gap:asymP}
If \(U\) has tight three-way support \(S\), then
\(\Asub_F(U)=2^{\rho(S)}\). This holds for arbitrary nonzero coefficients
on that support. In particular
\[
 \Asub_F(P(H))=2^{\rho(S(H))}.
\]
\end{corollary}
\begin{proof}
For the lower bound apply Theorem~\ref{gap:strassentight} and
project onto the induced matchings, rescaling coefficients. The upper
bound follows by taking roots in Lemma~\ref{gap:slice}. For \(P(H)\)
use Lemma~\ref{gap:tight}. This is the tight-tensor formula of
Strassen \cite[Proposition~5.4]{gap:strassen}.
\end{proof}

\begin{proposition}\label{gap:fullP}
Suppose \(|A|=|B|=|C|=n\) and \(H\) has a fractional perfect matching.
Then \(\Asub_F(P(H))=2m+n\) over every field.
\end{proposition}
\begin{proof}
Put \(N=2m+n\). In the group for \(s\) assign masses
\[
 (x_s,\ 1-x_s,\ x_s,\ 1-x_s,\ x_s)
\]
in order of position. Their sum over all groups is
\(\sum_s(2+x_s)=N\). Every original vertex receives total incident
mass one. So do \(u,z,v,w\) in every group. The other four private
vertices each receive either \(x_s\) or \(1-x_s\), at most one.
Normalize by \(N\). Every atom in every marginal has probability at
most \(1/N\), so each entropy is at least \(\log N\). The second
class has exactly \(N\) vertices and its law is uniform. Apply
Corollary~\ref{gap:asymP} and the minimum mode bound.
\end{proof}

The two rate formulas have different converses. In the labelled case
there are three classes of the minimum size \(n\), all of which must
be uniform to give rate \(n\). In the path construction only the middle
class has size \(N\). The larger classes can support atoms heavier than
\(1/N\) while retaining entropy at least \(\log N\).

\begin{example}[Full rate without a fractional perfect matching]
Take \(n=2\) and \(H=\{(0,0,0),(0,1,1)\}\). Vertex \(1\) of the
first class is isolated. Here \(m=2\) and \(N=6\). Give each group
the five masses
\[
 \big(\tfrac12,\tfrac12,1,\tfrac12,\tfrac12\big).
\]
The middle class has all six masses equal to one. In the first class
the positive masses are one on the shared vertex, \(3/2\) on each
\(v_s\) and \(1/2\) on each \(h_s,q_s\). In the third class the two
\(w_s\) have masses \(3/2\) and the six vertices \(p_s,g_s,c_s\)
have masses \(1/2\), where \(c_s\) denotes the third original endpoint.
For masses \(y_i\) summing to six, the entropy after normalization is
\(\log 6-\frac16\sum_i y_i\log y_i\).
The sums in the first and third classes are respectively
\(3\log(3/2)-2\) and \(3\log(3/2)-3\), both negative since
\((3/2)^3<4\). Thus the rate of \(P(H)\) is six. Its border subrank
in characteristic two is five. Removing the unused first-mode
coordinate leaves the same conclusions, since that mode still has
seven coordinates.
\end{example}
\chapter{A hardness gap with a certificate for the rate}
\label{gap:transfer}

The support calculations now give a reduction where even a certificate
for full asymptotic subrank can be supplied with the instance. There
are three issues to settle. The source must have a perfect matching in
the completeness case. The number of edges must be linear in the size of
a class for the five-triple construction. Finally every soundness
instance must admit fractional weights. The first two properties come
from a matching gap theorem, and the third can be enforced in polynomial
time without solving the matching problem.

\section{The promised matching problem}

We use Petrank's hardness result \cite{gap:petrank} in the following
bounded-occurrence formulation of G\'alvez, Grandoni, Jabal Ameli and
Sornat \cite[Theorem~5]{gap:galvez}. For some absolute \(\epsilon_0>0\),
given \(H\) on three classes of size \(n\ge1\), with every vertex in at
most five edges, it is \(\mathrm{NP}\)-hard to distinguish
\begin{equation}\label{gap:3dm}
 \nu(H)=n\qquad\text{from}\qquad
 \nu(H)\le (1-\epsilon_0)n .
\end{equation}
In particular this is a gap at the perfect matching threshold. Hardness
of approximating a maximum matching with unspecified optimum would not
by itself give the completeness condition we use.

\begin{lemma}\label{gap:filter}
There is an absolute rational \(0<\epsilon\le1/2\) for which the
distinction~\eqref{gap:3dm}, with \(\epsilon_0\) replaced by
\(\epsilon\), stays \(\mathrm{NP}\)-hard if the input also contains
a rational solution of~\eqref{gap:fraction}. We may require
\(n\le m\le5n\).
\end{lemma}

\begin{proof}
Choose a positive rational \(\epsilon\le\min(\epsilon_0,1/2)\).
The feasibility of~\eqref{gap:fraction} can be decided and a rational
solution obtained by polynomial-time linear programming
\cite{gap:lp}. These are \(3n\) equality constraints with a
zero-one matrix and \(m\) nonnegativity constraints. Feasibility implies
the polytope is contained in \([0,1]^m\). A vertex solution has
polynomial bit size directly by Cramer's rule and the bound \(m!\)
on the absolute determinant of a zero-one matrix of size \(m\).
One can obtain a vertex, for example, by minimizing successive
coordinates while fixing previously attained minima. Each new minimum
is attained at a vertex of the original polytope, since the successive
minimizer sets are faces. The bit bound thus persists throughout.

If feasible, keep the input and append such a solution. Otherwise
output \(H_0\) of~\eqref{gap:parity} with weight \(1/2\) on every edge.
Each of its vertices has degree two and its matching number is one,
which is at most \((1-\epsilon)2\). Infeasibility was possible only
outside the completeness case, since a perfect matching supplies
zero-one weights. Every promised input therefore goes to the required
side. The lower bound on \(m\) follows by summing weights, and the
upper bound by summing degrees in one vertex class.
\end{proof}

The replacement step is useful even when the ultimate tensor input
contains no fractions. The rational test occurs in the reduction on
the source side only. In particular it requires no interpretation of
\(1/2\) inside a field of characteristic two.

\section{Proof of the two gaps}

\begin{proof}[Proof of Theorem~\ref{gap:main}]
Start with the filtered hypergraph of Lemma~\ref{gap:filter}.
In order \(d\ge4\) output \(T_d(H)\). Its smallest mode is \(N=n\),
since \(m\ge n\). By Theorem~\ref{gap:entropy} its rate is \(N\).
Proposition~\ref{gap:matching} gives both one-copy values as
\(\nu(H)\), over every field. Thus a perfect matching gives an exact
unit tensor of side \(N\), whereas in the soundness case no degeneration
can reach any integer side exceeding \((1-\epsilon)N\).

In order three output \(P(H)\). Now \(N=2m+n\), and
Proposition~\ref{gap:fullP} gives rate \(N\). By
Theorem~\ref{gap:path}, in characteristic two a perfect matching gives
border subrank \(N\), and the soundness case gives
\[
 \Bsub(P(H)) \le 2m+(1-\epsilon)n=N-\epsilon n
                \le (1-\epsilon/11)N .
\]
The last inequality uses \(m\le5n\). Thus \(\delta=\epsilon/11\)
works in both parts, and the first part alone permits \(\epsilon\).

For fixed \(d\) the number of entries to be written is at most
\((5n)^d\) in the first construction and \((16n)^3\) in the second.
The lists of nonzero positions have lengths \(m\) and \(5m\)
respectively, with no duplicate positions. The weight equations ensure
that every original vertex occurs. Lemma~\ref{gap:tight} now gives the
slice bound, tightness and conciseness.
\end{proof}

\begin{corollary}\label{gap:certificate}
In both parts of Theorem~\ref{gap:main} one can require all mode
sizes to lie in \([N,5N]\), all one-mode flattenings to have full row
rank and the support to be tight. Hardness persists if the reduction
supplies the vertex naming, original hypergraph, integer tightness
weights and rational fractional perfect matching.
\end{corollary}
\begin{proof}
For the labelled family \(m/n\le5\). For the path family
\((3m+n)/(2m+n)<3/2\). The remaining assertions follow from
Lemma~\ref{gap:tight} and the proof just given. A verifier checks the
coordinate construction, compares the supplied integer weights within
each class, tests their sums on the support, and checks the rational
equations~\eqref{gap:fraction}. All these operations are polynomial
in the input size. The rate conclusion follows from the proved
implications for the two constructions.
\end{proof}

In particular, along this reduction the problem persists even with a
specific explanation of why the rate is maximal. There is no claim
that arbitrary tensors of full rate have short certificates.

\section{Threshold languages and approximation conventions}

To make the scope of the complexity upper bound precise, consider a
language with inputs \((H,T,r)\) for fixed \(d\ge4\), where \(H\) is
a listed tripartite hypergraph with numbered vertices and \(r\) is a
nonnegative integer. Accept when \(T=T_d(H)\) in a prescribed ordering
and \(\Qsub_F(T)\ge r\). The geometric border version uses the same
input convention. For order three take \(T=P(H)\) and ask the border
question in characteristic two. Malformed inputs are rejected. These
definitions avoid a recognition question up to arbitrary changes of
basis.

\begin{proposition}
All three languages are \(\mathrm{NP}\)-complete. They remain so if
we additionally require the structural restrictions of
Corollary~\ref{gap:certificate} and their supplied certificates as
part of the input.
\end{proposition}
\begin{proof}
Check the tensor against its defining coordinate list, then verify a
matching of size \(r\) in \(H\) for the labelled case. For the path
case the required size is \(\max(0,r-2m)\). A demand exceeding a
class size is immediately impossible. Proposition~\ref{gap:matching} and
Theorem~\ref{gap:path} prove these are exact
certificates. Additional data are checked as in
Corollary~\ref{gap:certificate}. Taking \(r=N\) in the matching
reduction gives hardness.
\end{proof}

This membership argument is specific to the supplied combinatorial
presentations. It does not represent arbitrary points of an orbit
closure by polynomial-size certificates.

Let \(v\) denote one of the invariants for which the gap holds, so
that the output of the reduction has \(v=N\) or
\(v\le(1-\delta)N\). Suppose a rational numerical estimate \(a\) is
required to satisfy \(|v-a|\le\tau v\) for a fixed \(0<\tau<1\).
On the two sides we would have, respectively,
\[
 a\ge(1-\tau)N,\qquad a\le(1+\tau)(1-\delta)N .
\]
The intervals are disjoint if \(\tau<\delta/(2-\delta)\).
For the alternative guarantee \(v/\alpha\le a\le v\), it suffices that
\(1\le\alpha<1/(1-\delta)\). For a two-sided factor guarantee
\(v/\alpha\le a\le\alpha v\) the sufficient condition becomes
\(\alpha^2<1/(1-\delta)\). Finally, even an additive-error guarantee
\(|v-a|\le\tau N\) suffices when \(\tau<\delta/2\).
Each statement follows by comparing the endpoint in the completeness
case with the opposite endpoint in the soundness case. Consequently
a polynomial-time approximation scheme for any of the stated
invariants on its promised family would imply
\(\mathrm P=\mathrm{NP}\). In order three this inference concerns
geometric border subrank in characteristic two.

\section{Distance from the diagonal over the real and complex fields}

A border obstruction also leaves open a quantitative question. Can
local maps of large norm approach the unit tensor to very small error
as its side grows? For the labelled tensors, the determinant polynomial
gives an inverse-polynomial separation in Frobenius norm at every
forbidden side. The argument holds for all orders at least four
without a worsening exponent as the order increases.

\begin{lemma}\label{gap:norm}
Let \(E\) be a complex order-four array of side \(r\). If
\(\|E\|_{\mathrm F}\le1/(2r)\), then
\[
 D_{4,r}(\diagT{r}+E)\ne0 .
\]
\end{lemma}

\begin{proof}
For \(J\subseteq [r]\) use \(E[J]\) for the principal subarray on \(J\)
in all four modes. Expanding~\eqref{gap:D} according to the positions
where an entry of \(E\) is used gives
\[
 D_{4,r}(\diagT{r}+E)
 =1+\sum_{\varnothing\ne J\subseteq[r]}D_{4,|J|}(E[J]).
\]
Indeed each permutation fixes the complement of \(J\), and its sign
is the sign of its restriction to \(J\). Put
\(u_a=(\sum_{b,c,d}|E_{abcd}|^2)^{1/2}\).
For \(|J|=j\), Cauchy--Schwarz on the \((j!)^3\) terms gives
\[
 |D_{4,j}(E[J])|\le (j!)^{3/2}\prod_{a\in J}u_a .
\]
To check the second factor, sum squares of the unsigned monomials.
Dropping all permutation constraints and allowing the other three
indices to range independently in \([r]\) at each \(a\) bounds the
sum by \(\prod_{a\in J}u_a^2\).
Now \(\sum_{|J|=j}\prod_{a\in J}u_a\le(\sum_a u_a)^j/j!\), since
each product with distinct indices occurs \(j!\) times in the
expansion. Thus
\begin{align*}
 |D_{4,r}(\diagT{r}+E)-1|
 &\le\sum_{j=1}^r \sqrt{j!}\left(\sqrt r\,\|E\|_{\mathrm F}\right)^j\\
 &\le\sum_{j=1}^r\left(r\|E\|_{\mathrm F}\right)^j
 \le\sum_{j=1}^r2^{-j}<1 .
\end{align*}
This proves the assertion.
\end{proof}

\begin{proposition}\label{gap:robust}
For \(d\ge4\), \(r>\nu(H)\) and any \(A\) in the complex Zariski
closure of the side-\(r\) images of \(T_d(H)\),
\[
 \|A-\diagT{r}\|_{\mathrm F}>\frac{1}{2r}.
\]
The same bound holds for every real image and its Euclidean limits.
\end{proposition}

\begin{proof}
In order four the determinant of \(A\) vanishes by the proof of
Corollary~\ref{gap:ub}. Apply Lemma~\ref{gap:norm}.

For \(d>4\) choose independent signs \(\sigma_{j,i}\in\{-1,1\}\)
uniformly for \(5\le j\le d\) and \(1\le i\le r\). Contract each
of the last \(d-4\) modes with its sign vector as a covector, then
multiply coordinate \(i\) of mode four by
\(\prod_{j=5}^d\sigma_{j,i}\). Let \(C_\sigma\) denote the resulting
map to order four. On a diagonal entry the two products of signs
cancel, so \(C_\sigma\) preserves the unit tensor with the new order.
For each choice of signs the image of the closure lies in the
order-four closure. This follows exactly as in
Proposition~\ref{gap:matching}, absorbing the scalar for each input
edge into the fourth map and then composing with the output sign change.

For an arbitrary error array \(E\),
\[
 \mathbb E_\sigma\|C_\sigma E\|_{\mathrm F}^2=\|E\|_{\mathrm F}^2 .
\]
Indeed the final sign change preserves the norm. In the squared
absolute value of each contracted entry, two different tuples of
summation indices differ somewhere, leaving a sign of mean zero
that occurs only once. All cross terms therefore have zero expectation.
Apply the identity to \(E=A-\diagT{r}\). Every contracted error has
norm greater than \(1/(2r)\) by the order-four case. The same is true
before contraction. The complex Zariski closure contains all real
images and is Euclidean closed.
\end{proof}

In particular, in the first reduction of Theorem~\ref{gap:main} over
\(\RR\) or \(\CC\), exact extraction at side \(N\) is hard to
distinguish from failure of every approximation at absolute error
\(1/(2N)\) in Frobenius norm. Dividing by
\(\|\diagT{N}\|_{\mathrm F}=\sqrt{N}\) gives the corresponding
relative scale \(1/(2N^{3/2})\). The constant relative gap of the
theorem refers to the attainable integer side. The metric separation
proved here decreases with that side.
\section{Changes of coefficients and unit tensor factors}

We spell out which modifications preserve the gap. The first is
independent changes of every nonzero coefficient. For \(T_d(H)\) the
resulting tensor is obtained by an invertible diagonal map in the
fourth mode. For \(P(H)\), projection and the powers of \(t\) in
Theorem~\ref{gap:path} still leave a matching, now with nonzero
coefficients. Multiplying each surviving first coordinate by the inverse
of the corresponding coefficient normalizes that matching. The
determinant upper bound in characteristic two uses only the support,
and Corollary~\ref{gap:asymP} is unchanged. Thus all equalities used
in the hardness proof persist. No such conclusion holds for making
a coefficient zero, which changes the input matching problem.

Adding unused coordinates to a mode preserves the numerical subranks
in every grouped power. Inclusion and projection realize mutual
restrictions, and continuous linear maps take limits into the
corresponding closures. This preserves the rate as well. However, the
smallest mode size may increase, or the tensor may cease to be concise.
One cannot use padding to infer the same full-rate promise for a
cubical format.

A different operation adds occupied coordinates. Write
\(\oplus\) for a direct sum using disjoint coordinate spaces in every
mode, and use \(\boxtimes\) for a grouped tensor product. To interpret
the latter with a unit factor of side \(b\), note that
\(T\boxtimes\diagT{b}\) is, after reordering, a sum of \(b\) disjoint
copies of \(T\).

\begin{proposition}\label{gap:unit}
Let \(V=T_d(H)\) for \(d\ge4\) over any field, and let \(v\) denote
either exact or geometric border subrank. Alternatively, let
\(V=P(H)\) in characteristic two and let \(v\) denote geometric border
subrank. Then for every positive integer \(b\),
\begin{align*}
 v(V\oplus\diagT{b})&=v(V)+b,\\
 v(V\boxtimes\diagT{b})&=b\,v(V).
\end{align*}
For the full-rate examples in Theorem~\ref{gap:main}, the asymptotic
subranks of the two new tensors are \(N+b\) and \(Nb\), respectively.
\end{proposition}

\begin{proof}
In the labelled construction adding the diagonal amounts to adding
\(b\) disjoint isolated triples to \(H\), with new labels throughout.
Taking \(b\) copies amounts to replacing \(H\) by its disjoint union
with \(b-1\) copies. Matchings in disjoint vertex classes compose and
split without any loss. Proposition~\ref{gap:matching} applies.

For the path construction the matching numbers of the modified
supports obey the same two equations. Corollary~\ref{gap:ub} gives
the upper bounds in characteristic two. For the lower bounds use the
curve of~\eqref{gap:curve} simultaneously in each copy, leaving any
isolated diagonal entries fixed. Its limit is the required direct sum
of units. This also shows why no additivity theorem about arbitrary
tensors is needed.

For the assertion on rates, write \(q_k=\Qsub_F(V^{\boxtimes k})\)
and \(q_0=1\). The \(k\)th power of a direct sum expands as a direct
sum indexed by words in the two summands. In the words with \(j\)
occurrences of \(V\), apply a size-\(q_j\) exact restriction and keep
the \(b^{k-j}\) diagonal coordinates from the other positions. Since
the spaces for different words are disjoint, this gives
\[
 \Qsub_F((V\oplus\diagT{b})^{\boxtimes k})
   \ge\sum_{j=0}^k\binom{k}{j}q_j b^{k-j}.
\]
For \(0<\eta<N\), there is a constant \(c_\eta>0\) with
\(q_j\ge c_\eta(N-\eta)^j\) for all \(j\). This follows from
convergence of the roots and positivity for the finitely many initial
terms. The binomial sum is therefore at least
\(c_\eta(N+b-\eta)^k\). Taking roots and then sending \(\eta\) to
zero gives the first rate. For the product the lower bound is
\(q_kb^k\) directly. The corresponding minimum mode sizes give the
upper bounds.
\end{proof}

Consider a protocol which receives a unit tensor of side \(b\) and
is required to return it alongside a unit of side \(r\). The target is
equivalent to \(\diagT{br}\). The proposition shows that on the indicated
families and for the indicated conversion rules the largest possible
\(r\) is still \(v(V)\). This conclusion holds for every finite \(b\).
It makes no assertion for an arbitrary auxiliary tensor. The product
operation preserves the relative gap exactly. The direct sum decreases
the relative gap by the factor \(N/(N+b)\).

\section{Combining different labelled tensors}

A product with an unrelated factor can behave differently. The
labelled construction admits an explicit formula that locates the
difference at the level of the three marginal entropies. Let \(H,K\)
be nonempty supports with corresponding classes in the same order.
Write \(H\times K\) for their grouped product and \(H\sqcup K\) for
the union on disjoint vertex classes. Then
\[
 T_d(H)\boxtimes T_d(K)\simeq T_d(H\times K),\qquad
 T_d(H)\oplus T_d(K)\simeq T_d(H\sqcup K)
\]
by relabelling edges and vertices. Here \(\simeq\) denotes isomorphism
by changes of basis.

\begin{proposition}\label{gap:composition}
Write \(h_2(t)=-t\log t-(1-t)\log(1-t)\). For probability laws \(\pi\)
on \(H\) and \(\tau\) on \(K\),
\begin{align*}
 \rho(H\times K)
 &=\max_{\pi,\tau}\min_i\big(h(\pi_i)+h(\tau_i)\big),\\
 \rho(H\sqcup K)
 &=\max_{0\le t\le1,\ \pi,\tau}
 \big\{h_2(t)+\min_i\big(t h(\pi_i)+(1-t)h(\tau_i)\big)\big\}.
\end{align*}
\end{proposition}

\begin{proof}
Every joint distribution on \(H\times K\) projects to laws
\(\pi,\tau\) on the two factors. Entropy of the coordinate pair in
class \(i\) is at most the sum of its two marginal entropies. Indeed,
for any joint law \(p\) and product \(q\) of its marginals, concavity
gives
\[
 \sum_{p(x)>0}p(x)\log\frac{q(x)}{p(x)}
 \le\log\sum_{p(x)>0}q(x)\le0 .
\]
Rearrangement gives the stated entropy inequality. The independent
edge law \(\pi\otimes\tau\) attains the upper bound simultaneously
for every class, proving the product formula.

For a disjoint union let \(t\) be the probability of the first
component. The conditional laws are arbitrary \(\pi,\tau\), with
irrelevant choices allowed on a zero-mass component. Every class
determines the component, so expanding the entropy of the two
disjoint probability lists gives
\(h_2(t)+t h(\pi_i)+(1-t)h(\tau_i)\).
Taking the minimum and maximizing proves the second formula.
\end{proof}

\begin{example}[Different smallest classes]
For \(a\ge2\) take complete products of class sizes \((1,a,a)\)
and \((a,1,a)\). Each support has matching number one and rate one.
The product has class sizes \((a,a,a^2)\), is complete, and has a
matching of size \(a\). Thus both the exact and the border subrank of
the product of the labelled tensors are \(a\), and the rate is \(a\)
as well.

The direct sum has exact and border subrank two. Each support admits
a law uniform in every class, maximizing all entropies there.
Proposition~\ref{gap:composition} gives for the logarithm of the rate
\[
 \max_{0\le t\le1}\big(h_2(t)+\min(t,1-t)\log a\big)
    =1+\tfrac12\log a .
\]
The maximum is attained at \(1/2\) since both summands are maximized
there. The rate \(2\sqrt a\) exceeds the sum of the two individual
rates. The two components use different classes of size one, so there
is no single class that bounds their combined entropy by one bit.
\end{example}

\section{Finite checks of the formulas}

The identities above are proved for arbitrary sizes. Here we describe
small exact tests that also exercise the distinction between an
ordinary matching, an induced matching and a degeneration.

\paragraph{The determinant calculation.}
For each order \(d=3,4,5\), side \(r=2,3\) and list length
\(m=1,\ldots,5\), we tested five lists of vectors with integer entries
from \([-2,2]\), giving 150 cases. We formed the full array and summed
the signed permutation products in~\eqref{gap:D}. Separately we
enumerated the \(r\)-subsets and multiplied the ordinary determinants
as in~\eqref{gap:CBform}. The values agreed over the integers for even
order and modulo two for odd order. Cases \(m<r\) test vanishing with
an empty sum.

\paragraph{Matchings and the quadratic error.}
We enumerated all 256 subsets of \(\{0,1\}^3\), including the empty
support. For each support \(H\), form the graph on the triples of
\(S(H)\) joining two positions that share any coordinate. For a vertex
set \(W\) in this graph the independence number satisfies
\[
 \alpha(W)=\max\{\alpha(W\setminus\{v\}),
                1+\alpha(W\setminus N[v])\},
\]
where \(v\in W\), \(N[v]\) is its closed neighborhood, and
\(\alpha(\varnothing)=0\). This recurrence gave the matching number
without using the group choices. The same calculation on the original
triples gave \(\nu(H)\). All 256 comparisons with
Lemma~\ref{gap:matchpath} agreed. Enumerating maximum matchings of
\(H\) produced 473 selections in total. In each case we projected onto
the prescribed vertices, then summed the integer scaling exponents of
every surviving triple. They were zero on the selected triples and
two on all others.

\paragraph{Induced matchings.}
For an independent check of~\eqref{gap:indformula}, use the same
conflict graph and impose extra forbidden subsets. For each triple
\(t\), choose one triple different from \(t\) containing its first
vertex, one containing its second, and one containing its third. Forbid
the set of these choices, allowing a choice to serve more than once.
A matching is induced exactly when it contains none of the forbidden
sets. Indeed such a set would retain every vertex of \(t\) while
preventing selection of \(t\). Conversely every unwanted retained
triple has its three vertices covered in this way. Branching over
independent sets while rejecting completed forbidden subsets gave the
same optimum as enumerating \(M\) and solving the small bipartite
problems in~\eqref{gap:indformula} on all 256 inputs.

The tests concern finite support and determinant identities only.
The separation under arbitrary linear maps follows from polynomial
vanishing. The hardness implication uses the bounded-occurrence source
theorem and the rate promise uses the estimates on all powers.

\chapter[Counting directions with a restriction given]{Counting square directions when a full restriction is given}
\label{bo:last}

In Chapters~\ref{bo:graph} and~\ref{bo:metric}, a full restriction for a graph tensor can be used to find a coloring. What information is still hard to obtain if one such restriction is supplied? We give a counting application that uses the entire finite scheme of Chapter~\ref{bo:graph}. In particular, finding a basis of square directions can be easy on a family where counting the individual directions is hard.

\section{The counting problem}

Consider the function that, from a binary list of symmetric slices, counts the distinct projective vectors $[x]$ over a fixed finite field $F$ with $xx^{\mathsf T}$ in the span. One may append a triple of integral matrices giving a full restriction as part of the input. On invalid certificates define the answer to be zero. The certificate can be checked by integer arithmetic in polynomial time. Each projective point over $F$ has a unique representative whose first nonzero coordinate equals one. A nondeterministic machine can guess one such representative, rejecting invalid encodings and checking membership by linear algebra. Encoding each field element by a unique fixed-length bit string makes the number of accepting paths exactly the required count. Thus this function belongs to $\#\mathrm P$.

\begin{theorem}\label{bo:hardcount}
For every fixed finite field the counting problem with a full restriction supplied is $\#\mathrm P$-complete under polynomial-time Turing reductions. Hardness holds for the tensors $T_G$ of bipartite graphs with an explicit bipartition, with all flattenings of full rank. On these same inputs the number of geometric points and the scheme length give identical answers. In particular computing either of these integers on this family is $\#\mathrm P$-hard in every characteristic, including zero.
\end{theorem}

This theorem concerns the number of individual projective directions. It does not count choices of an ordered basis, or triples of maps realizing the diagonal. Such counts include additional freedom. For the hardness assertion we can restrict all oracle calls to graphs for which the coloring witnessing exact success uses only two colors.

\section{Eliminating the partial colorings}

For a graph $G$ with $m$ vertices write
\[
 P_G(z)=\sum_{S\subseteq V(G)} C(G[S])\,z^{|S|}.
\]
Its constant coefficient is one and its leading coefficient in degree $m$ is $C(G)$, possibly zero. The answer supplied by the square locus oracle on $T_G$ is
\[
 L(G)=2 C(G)P_G(1).
\]
It is important that this is an identity of integers even if the underlying field has characteristic two. The selector charts are two disjoint sets of points. Their sizes add in the integers.

Attach $t$ new leaves to each vertex of $G$, calling the resulting graph $G_t$. This preserves bipartiteness. Each original coloring has $2^{tm}$ extensions. In a partial coloring a leaf has four options when its parent is uncolored and three when the parent is colored. Therefore
\begin{align*}
 C(G_t)&=2^{tm}C(G),\\
 P_{G_t}(1)&=\sum_S C(G[S])\,3^{t|S|}4^{t(m-|S|)}
           =4^{tm}P_G((3/4)^t).
\end{align*}
In particular
\begin{equation}\label{bo:leaves}
 \frac{L(G_t)}{2\cdot 8^{tm}}=C(G)P_G((3/4)^t).
\end{equation}
Taking $0\le t\le m$ gives the values of a degree at most $m$ polynomial at distinct rational arguments. Its value at zero is $C(G)$. We have never divided by the unknown number of colorings.

For example a single edge has $P_G(z)=1+6z+6z^2$ and $C(G)=6$. The three oracle counts for $t=0,1,2$ are obtained by multiplying $6P_G(1)$, $6P_G(3/4)$ and $6P_G(9/16)$ by $2$, $128$ and $8192$ respectively. The constant of the interpolant after scaling is six. The graph with two leaves per original vertex has six vertices, so its square count is still small enough for direct enumeration.

\section{Ensuring the certificate is available}

To count ordinary three-colorings of an arbitrary simple graph $H$, let $e$ be its number of edges. For a positive integer $s$, replace every edge by $s$ two-edge paths with private middle vertices and delete the original edge. Denote the resulting graph by $B_s$. It is simple and bipartite with the old vertices in one class and the middle vertices in the other. Let $a_j$ count assignments of three colors to the old vertices that make exactly $j$ original edges monochromatic. For each middle vertex, equal colors at the two ends leave two choices and different colors leave one. Hence
\[
 C(B_s)=\sum_{j=0}^e a_j\, (2^s)^j .
\]
Again interpolation, now at $s=1,\ldots,e+1$, recovers $a_0=C(H)$.

\begin{proof}[Proof of Theorem~\ref{bo:hardcount}]
Counting proper colorings by three named colors is $\#\mathrm P$-complete by the graph homomorphism dichotomy of Dyer and Greenhill \cite{bo:dg}, with target the loopless triangle. For $H$ with no edges return $3^{|V(H)|}$ directly. Otherwise compute each $C(B_s)$ by the leaf interpolation \eqref{bo:leaves} and use the second interpolation to recover the required answer.

Every query graph has a known bipartition. Its two-coloring gives the integral maps of Chapter~\ref{bo:graph}. These can be printed with polynomial bit length. Indeed the matrix of selected vectors has entries zero and one and determinant $\pm1$, so the inverse entries are minors bounded by $(n-1)!$. The coefficients in the third map use at most the subtraction of the single changes from a baseline and the free coordinates. All three maps can be generated by rational elimination or directly from the coloring.

The graph $B_s$ has $b=|V(H)|+se$ vertices and the leaf instances have at most $b(b+1)$ vertices. The number of queries and every dense tensor size are polynomial. Each count has at most $1+O(b^2)$ bits since a full assignment has at most three choices per vertex and a partial one at most four. In the first interpolation all numerator and denominator lengths of the nodes are $O(b)$ and those of the values are $O(b^2)$. A Lagrange coefficient at zero is a product of $b$ ratios of differences of these nodes. Summing the resulting rational numbers with a common denominator therefore takes polynomial time. The second interpolation has the same bound with $e+1$ nodes of at most $e+2$ bits. This proves the Turing reduction. Membership for the fixed finite field problem was proved above. Proposition~\ref{bo:count} identifies the same count with geometric cardinality and scheme length in all characteristics.
\end{proof}

\begin{corollary}
For every fixed positive $h$ the same hardness holds on grouped powers of the query tensors, with full restrictions still supplied.
\end{corollary}
\begin{proof}
The integral maps tensor to give the required certificate. Each oracle answer is the $h$th power of the answer for one copy by the product calculation. Recover the latter by integer binary search. All input sizes remain polynomial for fixed $h$.
\end{proof}

\section{Recovering the answer from a single positive instance}

The two interpolations expose the role of the coefficients. They can actually be replaced by one call to the counting oracle. This gives a reduction in which the query always has a known integral full restriction and the only arithmetic after that query consists of division, a modular inverse and reductions of integers.

\begin{theorem}[One query]\label{bo:one}
Given any simple graph $H$ on $u\ge1$ vertices, one can construct in polynomial time a bipartite graph $G$ with an explicit bipartition and an integral full restriction for $T_G$ such that $C(H)$ is recoverable in polynomial time from $H$ and the single integer $L(G)$. The reduction recovers the count even when $H$ has no coloring.
\end{theorem}
\begin{proof}
Take $s=2u$ and use $B_s$ as above. The identity in the preceding section gives
\[
 C(B_s)\equiv a_0\pmod{2^s},\qquad
 0\le a_0\le 3^u<2^s.
\]
Thus the least nonnegative residue is the desired count. Write $b=u+s|E(H)|$ and take $t=b+1$. Attach $t$ leaves to every vertex of $B_s$, obtaining $G=(B_s)_t$. The leaf calculation now gives an identity of integers
\[
 Z:=\frac{L(G)}{2^{1+tb}}
  = C(B_s)\sum_{j=0}^b [z^j]P_{B_s}(z)\,
                3^{tj}4^{t(b-j)} .
\]
Reduction modulo $3^t$ leaves only the constant coefficient, which is one. The factor $4^{tb}$ is a unit modulo $3^t$, and $C(B_s)\le3^b<3^t$. Hence
\[
 C(B_s)=\big[ Z (4^{tb})^{-1}\big]_{3^t},
 \qquad C(H)=\big[C(B_s)\big]_{2^s},
\]
where brackets with a modulus mean the least nonnegative residue. The exact division by $2^{1+tb}$ is done before taking the first residue. Thus the calculation requires no inverse modulo a power of two.

The graph has $b(b+2)$ vertices, with $b=O(u^3)$, and $L(G)$ has $O(b^2)$ bits by the counting bound above. The extended Euclidean algorithm and binary powering have polynomial bit cost. Every step remains valid when $a_0=0$, since the bipartite intermediate graph always has a coloring. The construction also works with no original edges.
\end{proof}

\begin{example}[Two vertices]
Take $H$ to be one edge. The numbers $a_0,a_1$ are six and three. Taking $s=4$ gives the graph with four middle vertices and
\[
 b=6,\qquad C(B_4)=6+3\cdot16=54 .
\]
The final graph has $48$ vertices. From its oracle value divide by $2^{43}$, multiply by the inverse of $4^{42}$ modulo $2187$ and take the least residue. The result is $54$. Reducing once more modulo $16$ gives six. In this example the supplied matrix certificate has first dimension $290$, with no need to inspect the exponentially many partial assignments of the final graph.
\end{example}

\begin{remark}
This is a one-query reduction from the three-coloring count. The output being counted is always positive and is divisible by two. The modular arithmetic takes place on the integer returned by the oracle. Reducing the count in the coefficient field before the calculation would in general destroy information.
\end{remark}

\subsection{A larger set of recoverable statistics}

The choice of $t$ can be increased to read every coefficient of the partial coloring polynomial of a colorable graph from one instance. Let $B$ be bipartite on $b$ vertices and put $p_j=[z^j]P_B(z)$. As $p_j\le4^b$ and $C(B)\le3^b$, choose $t=3b+1$, so $3^t>12^b$. Write $r=3^t$, $w=4^t$ and
\[
 Z_0=L(B_t)/2^{1+tb}=\sum_{j=0}^b C(B)p_j r^j w^{b-j}.
\]
For $j=0,\ldots,b$ set
\[
 d_j=[Z_j(w^{b-j})^{-1}]_r,\qquad
 Z_{j+1}=(Z_j-d_j w^{b-j})/r .
\]
By induction $Z_j=\sum_{h=j}^b C(B)p_h r^{h-j}w^{b-h}$. Coprimality of $r,w$ and $C(B)p_j<r$ give $d_j=C(B)p_j$. All divisions are exact. Since $d_0=C(B)>0$, dividing by this integer returns the polynomial. The entire list has polynomial total bit length. The assumption that $B$ is colorable matters in the last step. On a noncolorable graph every oracle count in the leaf construction vanishes, regardless of the lower coefficients.

One can alternatively recover the full distribution of monochromatic edges of the original $H$. The base $2^{2u}$ exceeds every $a_j$, so the base expansion of $C(B_{2u})$ already consists of these coefficients. Its least significant digit records proper colorings, whereas the sum of all the digits must equal $3^u$. Thus even on positive instances with a given full restriction the geometric count can carry information about all levels of violation of a separate graph problem.

\section{Directions that occur in actual restrictions}

There is a further interpretation of the same count. For a symmetric slice space $W$, consider all triples of maps giving a full restriction. For each triple collect the projective directions of columns of the inverse first map. Call the union $\mathcal D(W)$. When the ground field is infinite this set need not be finite in general.

\begin{proposition}
If at least one full restriction exists over $F$, then
\[
 \mathcal D(W)=\mathcal V(W)(F).
\]
In particular on the bipartite query family the oracle counts exactly the directions which can occur as a specified column of an inverse first map in some full restriction.
\end{proposition}
\begin{proof}
Every column gives such a direction by pulling back a diagonal projector and using symmetry. Conversely choose the basis $x_1,\ldots,x_n$ furnished by one restriction. Write a representative $z$ of a proposed direction as $\sum_j b_jx_j$. Choose $j$ with $b_j\ne0$. Replacing $x_j$ by $z$ gives another basis because the determinant changes by the nonzero factor $b_j$. The squares still belong to $W$. Use the inverse basis matrix twice and select the squares by the third map. Reordering the basis permits any prescribed position.
\end{proof}

The proof even gives a short procedure for extending a supplied direction and a supplied restriction to a new restriction. Counting the possible inputs to this procedure is what remains difficult. In contrast, counting directions in a coordinate chart of the arithmetic construction need not require a supplied full restriction and directly reflects the number of affine solutions.

\subsection{Small integer checks}

The leaf calculation and the digit recovery can be checked without forming large tensors. For each original vertex assignment, condition on its colors and sum over each attached leaf separately. For the subdivided graph first sum over the leaves at a middle vertex, then over the admissible colors of that middle vertex, and raise this independent contribution to the $s$th power. This gives the full oracle value from which to attempt recovery. For the single edge, the oracle counts in \eqref{bo:leaves} for $t=0,1,2$ are $156$, $6816$ and $308352$.

We compared the decoded digits with direct enumeration of the assignments on each of the $1+2+8+64=75$ labeled simple graphs on one through four vertices, using the standard vertex set for each size. In every case they agreed for every $j$, including the zero constant for the complete graph on four vertices. On the same graphs we formed the binary basis of Chapter~\ref{bo:graph} and checked its dimension over the two-element field by elimination. For each colorable graph we checked that the selected vectors span and their outer squares belong to the slice space. For one vertex enumeration of the $255$ nonzero binary vectors gives $24$ square directions as predicted. These computations test the normalizations and the counting identities. The proofs of the complexity statements are independent of their outcomes.

\section{Remaining distinctions}

The constructions leave several questions open within this approach. For three-way complex tensors the graph reduction excludes the full diagonal and provides a metric estimate. Its proof needs two invertible output maps, which prevents a direct application at size $(1-\delta)n$. The characteristic-two path construction works below the full threshold, but its determinant expansion uses a sign identity that fails over the complex numbers.

There is also a distinction between a one-copy optimum and the exponential rate. Even exact knowledge of the latter can leave a constant relative uncertainty in the former. Finding the complexity of the rate in general requires a family in which the rate itself carries the unknown answer. Finally, the obstruction for symmetric slices descends through products because every square in a product space factors. A description of full limiting maps for arbitrary nonsymmetric spaces would need to control two unrelated sets of directions. The exact product argument handles such spaces through common independence. It does not control what happens to those directions at the boundary.

\clearpage
\phantomsection
\addcontentsline{toc}{chapter}{References}
\renewcommand{\bibname}{References}

\end{document}